\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[textwidth=138mm,textheight=215mm]{geometry}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\setlist[enumerate]{leftmargin=2.2em}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\newtheorem{introthm}{Theorem}

\newtheorem*{introcor}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{setting}[theorem]{Setting}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\CP}{\mathbb{CP}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\p}{\mathfrak{p}}
\newcommand{\q}{\mathfrak{q}}

\newcommand{\BL}{\mathrm{BL}}
\newcommand{\HTP}{\mathrm{H10}}
\newcommand{\QBLIN}{\mathrm{Q\text{-}BLIN}}
\newcommand{\EXT}{\mathrm{EXT}}
\newcommand{\FW}{\mathrm{FW}}
\newcommand{\Ev}{\mathrm{Ev}}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\pw}{pw}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Imm}{Im}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\cd}{cd}
\DeclareMathOperator{\tors}{tors}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Ex}{Ex}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\colim}{colim}
\DeclareMathOperator{\cosk}{cosk}
\DeclareMathOperator{\sk}{sk}
\DeclareMathOperator{\hAut}{hAut}

\title[Manin's bilinear conjecture and map extension]{Manin's bilinear conjecture and the decidability of map extension}
\hypersetup{pdftitle={Manin's bilinear conjecture and the decidability of map extension},pdfauthor={David Ganz}}
\author{David Ganz}
\date{December 2026}

\begin{document}
\begin{abstract}
For every nonzero bilinear map $B: \Z^m\times\Z^n\to\Z^p$, deciding whether
a system of integer linear combinations of values $B(u_i,v_j)$ attains
specified output vectors is complete among computably enumerable problems
under many-one reductions. This proves
Manin's Conjecture~7.2. Two terms per equation, coefficients $\pm1$, a fixed
finite set of output values and bounded pathwidth suffice. Frames make
the arithmetic of the adjoint centre expressible without named input
vectors. Over a finitely generated commutative ring, finiteness of the
subgroup generated by the image gives the exact decidability criterion.
For scalar-valued integer forms of sufficiently large rank $k$, exactly
$k+1$ pairs of unknowns are needed for undecidability.

For a simply connected finite target, the first undecidable dimension of
the extension problem is the degree of the first relation in its rational
cohomology algebra, presented on indecomposable generators. If there is no
relation, extension is decidable in every dimension. At a finite cutoff,
one fixed source pair realizes every computably enumerable set as a family
of extendable boundary maps, even though every member extends after
inverting $2$ and after inverting $3$. Below the cutoff every failure of extension can be witnessed by a target
with finitely many nonzero homotopy groups, each finite. We also give threshold theorems for nilpotent
targets, finite fundamental groups and free finite-group actions.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\enlargethispage{3pt}

\section{Introduction}\label{intro:sec}

Let $Y$ be a finite simplicial complex. The \emph{extension problem}
$\EXT(Y)$ asks, for a finite simplicial pair $(X,A)$ and a simplicial map
$f\colon A\to Y$, whether $f$ extends to a continuous map $X\to Y$. \v{C}adek,
Kr\v{c}\'al, Matou\v{s}ek, Vok\v{r}\'{\i}nek and Wagner showed that
$\EXT(S^2)$ is undecidable, already for four-dimensional $X$, and more
generally that $\EXT(S^{2k})$ is undecidable \cite{CKMVW-undec}; by contrast,
extension into odd-dimensional spheres is decidable \cite{Vok-odd}. Manin
\cite{Man23} explained this contrast by rational homotopy theory. For simply
connected $Y$ he proved that $\EXT(Y)$ is decidable when $Y$ is a rational
H-space, that is, when $Y$ is rationally a product of Eilenberg--MacLane
spaces, and he showed that the converse would follow from a conjecture on
integral bilinear equations \cite[Conjecture~7.2 and \S8]{Man23}. For a
bilinear map $B\colon\Z^m\times\Z^n\to\Z^p$ let $\QBLIN(B)$ be the problem of
deciding whether a system
\begin{equation}\label{intro:eq:qblin}
\sum_{i,j=1}^ra^{(q)}_{ij}B(u_i,v_j)=c_q\qquad(1\le q\le s),\qquad
a^{(q)}_{ij}\in\Z,\ c_q\in\Z^p,
\end{equation}
has a solution $u_1,\dots,u_r\in\Z^m$, $v_1,\dots,v_r\in\Z^n$. Manin
conjectured that $\QBLIN(B)$ is undecidable for every nonzero $B$. The
special case of the multiplication $\Z\times\Z\to\Z$ follows from the negative
solution of Hilbert's tenth problem by the argument of
\cite[Lemma~2.1]{CKMVW-undec} (see \cite[Lemma~7.4]{Man23}), and it is
the source of the undecidability for $S^2$. Throughout, $\Sigma^0_1$-complete
means computably enumerable and many-one hard for computably enumerable sets.

\subsection{Bilinear equations}\label{intro:ssec:bilinear}

Our first result proves Manin's conjecture in a strong form. The \emph{shape}
of a system is described in Definitions~\ref{bil:def:raw}
and~\ref{bil:def:shape}.

\begin{introthm}[Theorem~\ref{bil:thm:A}]\label{intro:thmA}
For every nonzero bilinear map $B\colon\Z^m\times\Z^n\to\Z^p$ the problem
$\QBLIN(B)$ is $\Sigma^0_1$-complete. More precisely, there is a finite set
$F_B\subset\Z^p$ such that $\QBLIN(B)$ remains $\Sigma^0_1$-complete when
restricted to systems in which every equation has at most two terms
$\pm B(u_i,v_j)$ and right-hand side in $F_B$, every unknown occurs in a
bounded number of equations, and the primal graph has bounded pathwidth; a
$\Sigma^0_1$-complete set $K$ reduces to these systems with $O(\log n)$
unknowns for the input $n$.
\end{introthm}

The proof has three ingredients. The first is a normal form for
\emph{frames}, unknown tuples that reproduce the values of $B$ on fixed
generators (Proposition~\ref{bil:prop:rigid}); frames are what allow the
language~\eqref{intro:eq:qblin}, which has no constants in $\Z^m$ or $\Z^n$, to name fixed
vectors. The second is the centre $\cZ(B)$ of the ring of adjoint pairs
$(P,Q)$, $B(Pu,v)=B(u,Qv)$, which is a commutative ring whose arithmetic we
compile into two-term equations (Theorem~\ref{bil:thm:compile}). The third is
the theorem of Koymans and Pagano \cite{KP} that $\Z$ is Diophantine over the
ring of integers of every number field.

The same method gives a dichotomy over arbitrary finitely generated
commutative rings. For an $R$-bilinear map $B\colon U\times V\to W$ let
$I_B\subseteq W$ be the subgroup generated by its values, and let $\BL_R(B)$
be the set of solvable systems $\sum_ka_kB(x_{\alpha(k)},y_{\beta(k)})=c$ with
$a_k\in R$ and $c\in W$.

\begin{introthm}[Theorem~\ref{bil:thm:B}]\label{intro:thmB}
Let $R$ be a finitely generated commutative ring and $B\colon U\times V\to W$
an $R$-bilinear map of finitely generated $R$-modules. Then $\BL_R(B)$ is
decidable if and only if $I_B$ is finite. If $I_B$ is infinite, $\BL_R(B)$ is
undecidable already for systems with at most two terms per equation,
coefficients $\pm1$ and right-hand sides in a fixed finite subset of $W$.
In fact these systems are $\Sigma^0_1$-complete with bounded occurrences
and bounded primal pathwidth, using a number of unknowns and rows linear
in the bit length of the natural-number input.
\end{introthm}

With constants in $U$, $V$ and $W$ and linear equations in each sort, this
dichotomy follows from the interpretation theorems of Garreta, Miasnikov and
Ovchinnikov \cite{GMO-rings} together with \cite{KP}; the content of
Theorem~\ref{intro:thmB} is the constant-free language with coefficients
$\pm1$, in which the frames have to be controlled locally at a minimal prime
of the support of $I_B$ (Remark~\ref{bil:rem:Bnew}).

\subsection{The arithmetic profile}\label{intro:ssec:arith}

Which arithmetic does $\QBLIN(B)$ need? Let $\cZ(B)_\Q=\cZ(B)\otimes\Q$; it is
a finite product of local Artinian $\Q$-algebras, whose residue fields are
number fields. For a number field $K$ let $B_K$ be the multiplication of its
ring of integers $\cO_K$ in a $\Z$-basis, and let $\HTP_\Z(\cO_K)$ denote
Hilbert's tenth problem over $\cO_K$ for polynomials with integer
coefficients.

\begin{introthm}[Theorem~\ref{thm:C}]\label{intro:thmC}
Let $B\colon\Z^m\times\Z^n\to\Z^p$ be nonzero.
\begin{enumerate}
\item For every residue field $F$ of $\cZ(B)_\Q$, $\HTP_\Z(\cO_F)$ reduces to
$\QBLIN(B)$, and the sum of the degrees of the residue fields is at most
$\min(m,n)$.
\item For every number field $K$ one has $\cZ(B_K)=\cO_K$, and the problem
$\QBLIN(B_K)$ is many-one equivalent to $\HTP_\Z(\cO_K)$. Hence Manin's conjecture is
equivalent, by reductions that do not use \cite{KP,ABHS}, to the
undecidability of $\HTP_\Z(\cO_K)$ for every number field $K$.
\item The theorem of Matiyasevich, Davis, Putnam and Robinson alone shows
that $\QBLIN(B)$ is $\Sigma^0_1$-complete whenever there is a ring
homomorphism $\cZ(B)\to\Z$, a condition decidable from $B$; otherwise every
residue field has degree at least $2$.
\item If $\min(m,n)\le3$, then $\QBLIN(B)$ is $\Sigma^0_1$-complete by results
on Hilbert's tenth problem published by 1989; the same holds for
$\min(m,n)=4$ unless every residue field of $\cZ(B)_\Q$ is a totally
imaginary quartic field without a quadratic subfield.
\end{enumerate}
\end{introthm}

Part~(2) shows that Theorem~\ref{intro:thmA} contains the undecidability of
Hilbert's tenth problem over every ring of integers, which was established only
recently, through the solution of the Denef--Lipshitz problem by Koymans and
Pagano \cite{KP} and, independently, by Alp\"oge, Bhargava, Ho and Shnidman
\cite{ABHS}; see also \cite{Zyw25,Poo25}. Part~(3) bears on \cite[Remark~7.11]{Man23}, which suggests that
maps with full rank in every direction, a class containing the $B_K$, may be
the most difficult case: the multiplication maps of a quaternion order and of
the ring of integers of a quartic field have the same shape and full rank in
every direction, but the first admits the scalar-retraction proof from MRDP, and the second
is many-one equivalent to Hilbert's tenth problem over $\cO_K$ (Example~\ref{ex:quaternion} and
Remark~\ref{rem:711}).

We also measure how many unknowns are needed. Let $\rho(B)$ be the least $r$
for which the restriction of $\QBLIN(B)$ to systems~\eqref{intro:eq:qblin}
with $r$ pairs of unknowns is undecidable, and let $I_k$ be the dot product on
$\Z^k$.

\begin{introthm}[Theorem~\ref{thm:D}]\label{intro:thmD}
Let $B\colon\Z^m\times\Z^n\to\Z^p$ be nonzero.
\begin{enumerate}
\item There is one system~\eqref{intro:eq:qblin} whose right-hand sides
depend affinely on an integer parameter $t$ such that the set of $t$ for
which it is solvable is $\Sigma^0_1$-complete. In particular $\rho(B)<\infty$.
\item $\rho(B)=1$ if and only if the image of $B$ is not recursive; this
happens for some $B$, but not when $p=1$ or $\min(m,n)\le2$.
\item If $p=1$ and $B$ has rank $k$, then $\max(3,k+1)\le\rho(B)\le k+\rho(I_1)-1$,
and $\rho(B)=k+1$ for every such form of sufficiently large rank.
\item For $k\ge s$ the restriction of $\QBLIN(I_k)$ to $s$ equations is
decidable.
\item If $\QBLIN(I_4)$ restricted to $5$ pairs of unknowns were decidable,
there would be an algorithm deciding which integers are sums of three cubes.
\end{enumerate}
\end{introthm}

\subsection{Extension problems}\label{intro:ssec:ext}

Let $(\Lambda V,\partial)$ be the minimal Sullivan model of a simply
connected finite complex $Y$ and let $d_0(Y)$ be the least $n$ with
$\partial|_{V^n}\neq0$, so that $d_0(Y)=\infty$ exactly when $Y$ is a rational
H-space. Write $\cd(X,A)$ for the cohomological dimension of a pair.

\begin{introthm}[Theorem~\ref{top:thm:E}]\label{intro:thmE}
Let $Y$ be a simply connected finite simplicial complex. Then $\EXT(Y)$ is
decidable if and only if $Y$ is a rational H-space. If $Y$ is not a rational
H-space, then $3\le d_0(Y)<\infty$, $\EXT(Y)$ is decidable on pairs with
$\cd(X,A)\le d_0(Y)$, and there are a finite wedge of spheres $A_Y$ and a map
$f_Y\colon A_Y\to Y$ such that extendability of $f_Y$ to simply connected
complexes $X\supseteq A_Y$ with $\dim X=\cd(X,A_Y)=d_0(Y)+1$ is
$\Sigma^0_1$-complete. Whether $Y$ is a rational H-space, and $d_0(Y)$, are
computable from $Y$.
\end{introthm}

The decidable half is Manin's decision theorem \cite[Theorem~A]{Man23}. The
hard half follows the construction of \cite[Theorem~8.1]{Man23}, with a
uniform scaling lemma (Lemma~\ref{top:lem:uniform}) and a self-contained
formula for the obstruction on the top cell of a fat wedge
(Proposition~\ref{top:prop:R0}), combined with Theorem~\ref{intro:thmA}. In every degree the threshold can be read from the rational cohomology
ring, without computing the homotopy groups. Present that ring on a
basis of its indecomposables. The first relation occurs precisely in
degree $d_0(Y)+1$; checking through twice the top nonzero cohomology
degree suffices (Proposition~\ref{top:prop:firstrelation}). At that
degree, Theorem~\ref{top:thm:local} fixes the source pair as well as the
target and varies the boundary map. Every prime-local extension test
then succeeds on every input, although integral extension is
$\Sigma^0_1$-complete.

\begin{introcor}[Corollary~\ref{top:cor:four}]\label{intro:cor:four}
For a simply connected finite complex $Y$, the extension problem on pairs
with $\dim X=\cd(X,A)=4$ is $\Sigma^0_1$-complete, with a fixed boundary map,
if the cup-product map $\Sym^2H^2(Y;\Q)\to H^4(Y;\Q)$ is not injective, and
$\EXT(Y)$ is decidable on pairs with $\cd(X,A)\le4$ if it is injective.
\end{introcor}

Thus $S^2$, $S^2\vee S^2$ and $S^2\times S^2$ have threshold four, while
$\CP^2$ has threshold six (Example~\ref{top:ex:spheres}). Beyond simply
connected targets, the minimal model of a nilpotent space defines $d_0(Y)$ in
the same way.

\begin{introthm}[Theorem~\ref{bey:thm:F}]\label{intro:thmF}
Let $Y$ be a connected finite simplicial complex.
\begin{enumerate}
\item If $Y$ is nilpotent and $d_0(Y)<\infty$, extension is decidable
for $\cd(X,A)\le d_0(Y)$ and is $\Sigma^0_1$-complete with a fixed
boundary map at $\dim X=\cd(X,A)=d_0(Y)+1$. If $d_0(Y)=\infty$, one
algorithm decides extension in all dimensions.
\item If $\pi_1(Y)$ is finite, the same dimension cutoff is given by the
universal cover, with the decidable side measured using local coefficients.
\item For a free simplicial action of a finite group $G$ on a simply
connected finite target $\tilde Y$, equivariant extension has the cutoff
of $\tilde Y$. On the decidable side the bound is on the cohomological
dimension of $(X/G,A/G)$ with local coefficients; at a finite cutoff
there is a fixed equivariant boundary map.
\end{enumerate}
\end{introthm}

The decidable side of Theorem~\ref{intro:thmF} rests on a finite congruence
model (Theorem~\ref{bey:thm:fcm}) and does not use effective homology. The
theorem does not extend to all targets with virtually abelian fundamental
group: in dimension three, extension problems into suitable targets contain
the Diophantine problem of $\cO^+\rtimes\cO^\times$ for real quadratic $\cO$,
asked about by Garreta, Miasnikov and Ovchinnikov
\cite[Problem~1.11]{GMO-solv}, and equations in a Sol lattice, a case left
open by Gray and Levine \cite{GL25} (\S\ref{bey:ssec:remarks}).

\subsection{History of Conjecture 7.2}\label{intro:ssec:history}

In the first two arXiv versions of \cite{Man23} the statement of Conjecture~7.2
appeared as Lemma~7.2, with a proof that normalises unknown frames $Z,W$
satisfying $Z^{T}BW=B$ and then embeds Manin's problem (Q-DIFF), which is
$\QBLIN$ of the multiplication $\Z\times\Z\to\Z$, along a fixed basis
line.\footnote{With the frames normalised, the line embedding $u_i=x_ie_1$,
$v_j=y_je_1$ requires the first row and the first column of $B$ to vanish off
the corner entry, and for a map with $p>1$ coordinates it requires a common
rank-one corner for all of them (compare \cite[Remark~7.10(2)]{Man23}). This
fails, for instance, for the multiplication map of $\Z[i]$, for which
$B(\ell,\cdot)$ is injective for every $\ell\ne0$; see
Remark~\ref{bil:rem:line}.} The comment on the third arXiv version, which is
the published one, states: ``The former Lemma 7.2 had been proven incorrectly
and is now a conjecture''. There the frame device is kept for the case $p=1$
\cite[(7.15) and Theorem~7.9]{Man23}.

We keep Manin's frame idea, extend the normalisation of frames to arbitrary
nonzero $B$ (Proposition~\ref{bil:prop:rigid}), which requires passing to the
quotient by the radicals (Remark~\ref{bil:rem:radical}), and replace the line
embedding by an interpretation of the centre $\cZ(B)$ of the adjoint ring. A
solution over $\cZ(B)$ is encoded by the action of its elements on all fixed
generators, so no condition on the rows or columns of $B$ arises. The
arithmetic then enters through $\cZ(B)$, and by Theorem~\ref{intro:thmC}(2)
the number-field dependence is exact: Conjecture~7.2 for the map $B_K$ is the undecidability
of $\HTP_\Z(\cO_K)$. Denef and Lipshitz conjectured the stronger Diophantine definability
of the embedded $\Z$. We use \cite[Theorem~1.2]{KP} for this assertion;
see also the rank-stability approaches in \cite{ABHS,Zyw25,Poo25}.

Lemma~\ref{top:lem:uniform} gives explicit integral scalings for the
higher Whitehead products in \cite[\S8]{Man23}. Their independence from
the input classes is what allows a single choice of attaching spaces.
Remark~\ref{top:rem:34} checks the power-map hypothesis in the cases
needed for the decision theorem.

\subsection{Related work}\label{intro:ssec:prior}

The interpretation of a ring of scalars in a bilinear map goes back to
Myasnikov \cite{Mya90}. Garreta, Miasnikov and Ovchinnikov developed it into
a general method for the Diophantine problem in finitely generated rings and
algebras \cite{GMO-rings} and in solvable groups \cite{GMO-solv}; combined with \cite{KP}, this gives undecidability of
equations with constants for bilinear maps with infinite image, as noted for
nilpotent groups by Catli and Myasnikov \cite{CM}. Our centre $\cZ(B)$ is the
ring interpreted in \cite{GMO-rings} (Remark~\ref{bil:rem:GMO}); the new
point is the language without constants. Duchin, Liang and Shapiro
\cite{DLS} studied equations in free nilpotent groups and used frame-like
equations with group constants. On the topological side, \v{C}adek,
Kr\v{c}\'al, Matou\v{s}ek, Vok\v{r}\'{\i}nek and Wagner proved undecidability
of extension into even spheres \cite{CKMVW-undec} and computed homotopy groups
and Postnikov systems of simply connected complexes in polynomial time in
fixed dimension \cite{CKMVW-poly}. \v{C}adek, Kr\v{c}\'al and
Vok\v{r}\'{\i}nek solved the lifting-extension problem in the stable range
\cite{CKV}, Vok\v{r}\'{\i}nek proved decidability of extension into
odd-dimensional spheres \cite{Vok-odd}, and Filakovsk\'y and
Vok\v{r}\'{\i}nek gave algorithms deciding whether two maps into a simply
connected complex are homotopic \cite{FV}.

Earlier project manuscripts give the integral bilinear reduction and
threshold calculations \cite{ProjectManin}, finite probes for extension
\cite{ProjectProbes} and particular fixed targets admitting two local
extensions \cite{ProjectLocal}. Theorem~\ref{top:thm:local} applies at the
individual cutoff of every simply connected finite target with a finite
cutoff. In the other direction Theorem~\ref{top:thm:finitewitness}
extracts a single finite-target search from the comparison theorem.
Theorem~\ref{top:thm:hopfcell} illustrates the distinction between
decidability and polynomial time on targets with the same rational ring.

\subsection{Organisation}\label{intro:ssec:org}

Section~\ref{bil:sec} introduces frames, the adjoint ring and its centre, and
the compiler of central arithmetic into two-term systems, and proves
Theorems~\ref{intro:thmA} and~\ref{intro:thmB}. Section~\ref{sec:arith}
determines the residue fields that enter, proves Theorem~\ref{intro:thmC}, and
studies the number of unknowns and equations (Theorem~\ref{intro:thmD}).
Section~\ref{top:sec} treats simply connected targets: rational homotopy
preliminaries, fat wedges, the top-cell formula, uniform scaling, and the
reduction with a fixed pair, which prove Theorem~\ref{intro:thmE}.
Section~\ref{bey:sec} proves Theorem~\ref{intro:thmF} and discusses the
virtually abelian case. Section~\ref{top:sec:finitewitness} constructs
finite witnesses to nonextension and distinguishes polynomial time from
$\mathrm{NP}$-completeness for targets with the same rational cohomology.

\section{Bilinear systems: Theorems A and B}\label{bil:sec}

This section proves Manin's Conjecture~7.2 (Theorem~A) and the finite-image
dichotomy over finitely generated commutative rings (Theorem~B). The proofs
have three ingredients. The first is a normal form for \emph{frames}, that is,
for unknown tuples that reproduce the values of $B$ on fixed generators
(Proposition~\ref{bil:prop:rigid}); it is what allows the coefficient-only
language of Manin to name constants. The second is the interpretation of the
centre $\cZ(B)$ of the adjoint ring of $B$, which is due to Myasnikov and to
Garreta, Miasnikov and Ovchinnikov; we recompile it into rows with two
terms and coefficients $\pm1$ (Theorem~\ref{bil:thm:compile}). The third is
interpreted arithmetic, using Koymans--Pagano and DPRM in characteristic
zero and Demeyer's theorem for polynomial rings over finite fields in
positive characteristic.

\subsection{Conventions}\label{bil:ssec:conv}

Base rings and scalar rings are commutative with $1$. Adjoint rings, defined
below, may be noncommutative. A ring is \emph{of finite type} if it is
finitely generated as a $\Z$-algebra; such rings are Noetherian. A ring of
finite type is given by a presentation $\Z[t_1,\dots,t_k]/J$, and a finitely
generated module over it by a presentation $R^\ell/N$; elements are
represented by (tuples of) integer polynomials. Equality of represented
elements is decidable, because membership in a finitely generated submodule
of a free module over $\Z[t_1,\dots,t_k]$ is decidable by Gr\"obner bases over
$\Z$ \cite[Chapter~4]{AL94}. In every problem below the bilinear map is fixed,
so finitely many data depending only on it may be built into an algorithm;
``computable'' refers to the dependence on the varying input.

\begin{definition}[Raw systems]\label{bil:def:raw}
Let $B\colon U\times V\to W$ be an $R$-bilinear map of finitely generated
$R$-modules. A \emph{raw system} for $B$ is a finite list of \emph{rows}
\begin{equation}\label{bil:eq:raw}
\sum_{k=1}^{t_q}a_{q,k}\,B\bigl(x_{\alpha(q,k)},y_{\beta(q,k)}\bigr)=c_q
\qquad(1\le q\le s),
\end{equation}
with coefficients $a_{q,k}\in R$, right-hand sides $c_q\in W$, left unknowns
$x_1,\dots,x_N\in U$ and right unknowns $y_1,\dots,y_{N'}\in V$. The summands
are the \emph{terms} of the row. We write $\BL_R(B)$ for the set of solvable
raw systems. For $B\colon\Z^m\times\Z^n\to\Z^p$ we write
$\QBLIN(B)=\BL_\Z(B)$; collecting terms, its instances are exactly the systems
$\sum_{i,j}a^{(q)}_{ij}B(u_i,v_j)=c_q$, $a^{(q)}_{ij}\in\Z$, $c_q\in\Z^p$, of
\cite[Conjecture~7.2]{Man23}. If needed, add unused unknowns to make the
two tuple lengths equal. Each row is an equation in $W$; for
$W=\Z^p$ it consists of $p$ integer equations.
\end{definition}

\begin{definition}[Shape]\label{bil:def:shape}
A raw system has \emph{shape $(2,\pm1)$} if every row has at most two terms and
every coefficient is $1$ or $-1$. For a finite set $F\subset W$ we write
$\BL_R^{2}(B;F)\subseteq\BL_R(B)$ for the solvable systems of shape $(2,\pm1)$
whose right-hand sides lie in $F$. The \emph{primal graph} of a raw system has
the unknowns as vertices, two unknowns being adjacent when they occur in a
common row. A \emph{path decomposition} of a graph is a sequence of vertex sets
(bags) $\beta_1,\dots,\beta_H$ such that every vertex and edge lies in some bag and the
bags containing any given vertex are consecutive; its width is
$\max_h|\beta_h|-1$, and the \emph{pathwidth} $\pw$ of the graph is the least
width of a path decomposition \cite{RS83}.
\end{definition}

For $B$ as above put
\[
I_B=\Bigl\{\textstyle\sum_kB(x_k,y_k)\Bigr\}\subseteq W,
\]
the subgroup generated by the values of $B$. It is an $R$-submodule, since
$rB(x,y)=B(rx,y)$.

A set of integers is \emph{$\Sigma^0_1$-complete} if it is computably
enumerable and every computably enumerable subset of $\N$ is many-one
reducible to it. For every $B$ the set $\BL_R(B)$ is computably enumerable:
enumerate assignments of the unknowns and test the rows, which is possible
because equality in $W$ is decidable.

\subsubsection*{Hilbert's tenth problem and gate systems}
Let $C$ be a ring of finite type and $G\subset C$ a finite set generating $C$
as a ring, with $1\in G$. An instance of $\HTP(C;G)$ is a finite set of
polynomials in $\Z[T_g:g\in G][X_1,\dots,X_n]$; it is a yes-instance if, after
substituting $T_g\mapsto g$, the polynomials have a common zero in $C^n$.
Polynomial systems with coefficients in $C$, in any of the usual encodings,
translate effectively into instances of $\HTP(C;G)$ with the same solutions.

\begin{theorem}[{Koymans--Pagano \cite[Theorems~1.1 and~1.2]{KP}}]\label{bil:thm:KP}
\textup{(1)} If $C$ is an infinite ring of finite type, then Hilbert's tenth
problem over $C$, with coefficients in $C$, is undecidable; in particular $\HTP(C;G)$ is undecidable for every $G$. \textup{(2)} If $K$ is a number field, then
$\Z$ is Diophantine over $\cO_K$: there are polynomials
$\varphi_1,\dots,\varphi_t\in\cO_K[x,z_1,\dots,z_\ell]$ such that $x\in\cO_K$
lies in $\Z$ if and only if $\varphi_1(x,z)=\dots=\varphi_t(x,z)=0$ for some
$z\in\cO_K^\ell$.
\end{theorem}

Part~(2) is the conjecture of Denef and Lipshitz; part~(1) follows from it by
work of Eisentr\"ager, as explained in \cite[\S1.2]{KP}. We also use the
theorem of Matiyasevich, Davis, Putnam and Robinson \cite{Mat70,Dav73}: every
computably enumerable set $K\subseteq\N$ has the form
$\{n: \exists y\in\N^k,\ P_0(n,y)=0\}$ for a polynomial $P_0$ with integer
coefficients.

\begin{definition}[Basic gate systems]\label{bil:def:gates}
A \emph{basic gate system} over $(C,G)$ is a finite list of \emph{gates} in
variables $X_1,\dots,X_N$, each of one of the forms
\[
X_c=X_aX_b,\qquad X_c=X_a+1,\qquad X_a=X_b,\qquad X_a=0,\qquad X_a=g\ (g\in G).
\]
A \emph{layering} of such a system is a map
$\lambda\colon\{1,\dots,N\}\to\{1,\dots,H\}$ such that the variables of every
gate lie in a single layer $\lambda^{-1}(h)$, except that the two variables of
an equality gate $X_a=X_b$ may lie in consecutive layers,
$|\lambda(a)-\lambda(b)|=1$. The \emph{width} of a layered system is the least $w$
such that every layer contains at most $w$ variables and every variable occurs
in at most $w$ gates. Every system has the trivial layering with $H=1$.
\end{definition}

\begin{lemma}[Addition from products and successors]\label{bil:lem:add}
For $x,y,z$ in a commutative ring put $x'=x+1$, $z'=z+1$, and let
$\Delta(x,y,z)=(zx+1)(zy+1)-\bigl(z^2(xy+1)+1\bigr)$. Then
$\Delta(x,y,z)=z(x+y-z)$, and
\[
x+y=z\iff\Delta(x,y,z)=0\ \text{and}\ \Delta(x',y,z')=0.
\]
Consequently there is a fixed basic gate system $\mathrm{Add}(X,Y,Z)$, using
only product, successor and equality gates and twenty-two auxiliary
variables, such that for $x,y,z$ in any commutative ring the system
$\mathrm{Add}(x,y,z)$ is solvable if and only if $x+y=z$, and then its
auxiliary variables are uniquely determined.
\end{lemma}

\begin{proof}
Expanding, $(zx+1)(zy+1)-z^2xy-z^2-1=zx+zy-z^2$. Since
$x'+y-z'=x+y-z$, the two conditions say $z(x+y-z)=0$ and $(z+1)(x+y-z)=0$,
and their difference is $x+y-z$. For the gate system, introduce wires
$p_1=zx$, $p_2=p_1+1$, $p_3=zy$, $p_4=p_3+1$, $p_5=p_2p_4$, $p_6=xy$,
$p_7=p_6+1$, $p_8=zz$, $p_9=p_8p_7$, $p_{10}=p_9+1$ and the equality gate
$p_5=p_{10}$, which expresses $\Delta(x,y,z)=0$; add $x'=x+1$, $z'=z+1$ and the
same ten wires and one equality for $(x',y,z')$.
\end{proof}

\begin{lemma}\label{bil:lem:gates}
There is a computable map sending each instance of $\HTP(C;G)$ to a basic gate
system over $(C,G)$ with the same answer.
\end{lemma}

\begin{proof}
Introduce a variable $O$ with the gate $O=0$ and a variable $M$ with the gate
$O=M+1$, so that $M=-1$. Write each polynomial as an arithmetic circuit built
from the $X_k$, the $T_g$ and $-1$ by binary sums and products. Introduce a
variable for each node and impose $Y=g$ for a node $T_g$, $Y=M$ for a node
$-1$, a product gate for each product node, and the system $\mathrm{Add}$ of
Lemma~\ref{bil:lem:add} for each sum node. For the output $Y_\ell$ of each
polynomial impose $Y_\ell=O$. Common zeros extend uniquely to solutions, and
solutions restrict to common zeros.
\end{proof}

\subsection{Statements}\label{bil:ssec:statements}

\begin{theorem}[Theorem~A; Manin's Conjecture~7.2]\label{bil:thm:A}
Let $B\colon\Z^m\times\Z^n\to\Z^p$ be a nonzero bilinear map. Then
$\QBLIN(B)$ is $\Sigma^0_1$-complete. More precisely, let $K\subseteq\N$ be
a $\Sigma^0_1$-complete set. There are a finite set $F_B\subset\Z^p$, a
constant $c_{B,K}$, and a computable map $n\mapsto S_n$ from $\N$ to raw systems
for $B$ such that:
\begin{enumerate}
\item $n\in K$ if and only if $S_n$ has an integral solution;
\item every $S_n$ has shape $(2,\pm1)$ and right-hand sides in $F_B$;
\item in every $S_n$ each unknown occurs in at most $c_{B,K}$ rows, and the
primal graph has pathwidth at most $c_{B,K}$;
\item $S_n$ has at most $c_B(1+\log_2(n+1))$ unknowns and rows, and is
computed in time polynomial in $1+\log_2(n+1)$.
\end{enumerate}
\end{theorem}

Over $\Z$ the restriction to coefficients $\pm1$ is by itself harmless, since
$aB(x,y)$ is a sum of $|a|$ copies of $\pm B(x,y)$; the content of
items~(2)--(3) is the simultaneous bound on the number of terms per row, the
number of occurrences of each unknown, and the pathwidth. Two terms cannot be
replaced by one for every $B$ (Remark~\ref{bil:rem:oneterm}).

\begin{theorem}[Theorem~B; the finite-image dichotomy]\label{bil:thm:B}
Let $R$ be a ring of finite type, $U,V,W$ finitely generated $R$-modules and
$B\colon U\times V\to W$ an $R$-bilinear map.
\begin{enumerate}
\item If $I_B$ is finite, then $\BL_R(B)$ is decidable.
\item If $I_B$ is infinite, there are an infinite ring $\cZ$ of finite type, a
finite generating set $G\ni1$ of $\cZ$, a finite set $F\subset I_B$ and a
computable many-one reduction from $\HTP(\cZ;G)$ to $\BL^2_R(B;F)$.
\item If $I_B$ is infinite, $\BL^2_R(B;F)$ and $\BL_R(B)$ are
$\Sigma^0_1$-complete. For every computably enumerable $K\subseteq\N$ there
is a reduction $n\mapsto S_n$ from $K$ to $\BL^2_R(B;F)$ whose outputs have
bounded occurrences per unknown and bounded primal pathwidth, and
$O(1+\log_2(n+1))$ unknowns and rows. The reduction runs in time polynomial
in $1+\log_2(n+1)$. The bounds may depend on the fixed map $B$ and on $K$.
\end{enumerate}
Thus solvability of raw systems for $B$ is decidable if and only if $I_B$ is
finite, and this remains true when the coefficients are restricted to
$\{0,\pm1\}$, the right-hand sides still ranging over $W$.
\end{theorem}

\begin{remark}[Attribution]\label{bil:rem:credit}
The interpretation of a ring of scalars in a bilinear map goes back to
Myasnikov \cite{Mya90}. Garreta, Miasnikov and Ovchinnikov
\cite[Theorems~3.6 and~3.10, Lemma~4.1]{GMO-rings} show that for every
bilinear map $f$ of finitely generated modules over a Noetherian ring the
commutant within the set of symmetric endomorphisms of an associated map is
a ring existentially interpretable in the multi-sorted structure of $f$
\emph{with constants}. It is infinite exactly when $\langle f(A,B)\rangle$
and the product of the radical quotients are infinite \cite[Theorem~3.10(2)]{GMO-rings}. Combined
with Theorem~\ref{bil:thm:KP} this gives undecidability of the Diophantine
problem, with constants and with linear equations in each sort, for every
bilinear map with infinite image; this corollary is stated for nilpotent
groups by Catli and Myasnikov \cite{CM}. The centre used below is the ring obtained from the doubled map (Remark~\ref{bil:rem:GMO}). What is new here is the language: in
$\QBLIN(B)$ and in $\BL_R(B)$ there are no constants in $U$ or $V$ and no
linear equations, only combinations of values of $B$, which is the form in
which such systems arise from extension problems \cite[\S8]{Man23}. The device
that recovers constants is the frame. For square nonsingular integral $B$ it
is the system $Z^{T}BW=B$ in Manin's proof of the case $p=1$
\cite[(7.15) and Theorem~7.9]{Man23}; frame-like equations with group
constants occur in the work of Duchin, Liang and Shapiro on equations in
free nilpotent groups \cite[Theorem~4]{DLS}. The case of the multiplication
map $\Z\times\Z\to\Z$ is a consequence of the negative solution of Hilbert's
tenth problem by the reduction of \cite[Lemma~2.1]{CKMVW-undec}, see
\cite[Lemma~7.4]{Man23}.
\end{remark}

\subsection{Radicals}\label{bil:ssec:radicals}
For an $R$-bilinear map $B\colon U\times V\to W$ put
$U_0=\{u:B(u,v)=0\ \forall v\}$ and $V_0=\{v:B(u,v)=0\ \forall u\}$. Then $B$
induces $\bar B\colon\bar U\times\bar V\to W$, $\bar U=U/U_0$,
$\bar V=V/V_0$, with zero left and right radicals, and $I_{\bar B}=I_B$.

\begin{lemma}\label{bil:lem:radical}
A raw system is solvable for $B$ if and only if it is solvable for $\bar B$.
\end{lemma}

\begin{proof}
The left-hand side of a row at $(x,y)$ for $B$ equals the left-hand side at the
classes $(\bar x,\bar y)$ for $\bar B$. Solutions project, and solutions for
$\bar B$ lift by choosing representatives.
\end{proof}

\begin{lemma}\label{bil:lem:freequot}
If $R$ is a domain and $W$ is torsion-free, then $\bar U$ and $\bar V$ are
torsion-free. If $R=\Z$, the modules $U,V,W$ are free of finite rank and
$B\neq0$, then $\bar U$ and $\bar V$ are free of finite positive rank.
\end{lemma}

\begin{proof}
If $r\neq0$ and $ru\in U_0$, then $rB(u,v)=0$, hence $B(u,v)=0$, for all $v$;
so $u\in U_0$. A finitely generated torsion-free abelian group is free, and
$\bar U=0$ would force $B=0$.
\end{proof}

\begin{remark}[The radical quotient is needed]\label{bil:rem:radical}
Frames (Definition~\ref{bil:def:frame}) are only rigid after passing to
$\bar B$. For $B\colon\Z\times\Z^2\to\Z$, $B(u,v)=uv_1$, with standard bases
the frame equations read $ab_{1,1}=1$, $ab_{2,1}=0$, and $b_2=(0,1)$,
$b_2=0$ are both allowed; the second frame does not generate $\Z^2$. Here
$V_0=0\times\Z\neq0$.
\end{remark}

\subsection{Frames}\label{bil:ssec:frames}

\begin{setting}\label{bil:set:basic}
$R$ is a Noetherian ring, $U,V,W$ are finitely generated $R$-modules, and
$B\colon U\times V\to W$ is $R$-bilinear with zero radicals. We fix generating
tuples $e=(e_1,\dots,e_r)$ of $U$ and $f=(f_1,\dots,f_s)$ of $V$ (relations
among them are allowed) and put $c_{ij}=B(e_i,f_j)$.
\end{setting}

Zero radicals give
\begin{equation}\label{bil:eq:nondeg}
\bigl(B(u,f_j)=0\ \forall j\bigr)\Rightarrow u=0,\qquad
\bigl(B(e_i,v)=0\ \forall i\bigr)\Rightarrow v=0.
\end{equation}

\begin{definition}\label{bil:def:frame}
A \emph{frame} is a pair of tuples $a\in U^r$, $b\in V^s$ with
\begin{equation}\label{bil:eq:frame}
B(a_i,b_j)=c_{ij}\qquad(1\le i\le r,\ 1\le j\le s).
\end{equation}
\end{definition}

\begin{proposition}[Frame rigidity]\label{bil:prop:rigid}
In Setting~\ref{bil:set:basic} assume that $R$ is a domain and $W$ is
torsion-free. For every frame $(a,b)$ there are automorphisms $A$ of $U$ and
$D$ of $V$ with $Ae_i=a_i$, $Df_j=b_j$ and $B(Au,Dv)=B(u,v)$ for all $u,v$. In
particular $a$ generates $U$ and $b$ generates $V$.
\end{proposition}

\begin{proof}
Let $K=\Frac(R)$ and $M_K=M\otimes_RK$. By Lemma~\ref{bil:lem:freequot} (with
zero radicals) $U$ and $V$ are torsion-free, so $U\subseteq U_K$,
$V\subseteq V_K$, $W\subseteq W_K$, and $B$ extends to a $K$-bilinear map
$B_K$.

\emph{Step 1: $B_K$ has zero radicals.} If $B_K(x,y)=0$ for all $y$, write
$x=u/d$ with $u\in U$, $0\neq d\in R$; then $B(u,v)=0$ for all $v\in V$, so
$u=0$. Symmetrically on the right.

\emph{Step 2: the $a_i$ span $U_K$ and the $b_j$ span $V_K$.} Let
$\Psi_f,\Psi_b\colon U_K\to W_K^s$ be $x\mapsto(B_K(x,f_j))_j$ and
$x\mapsto(B_K(x,b_j))_j$. Since the $f_j$ span $V_K$, Step~1 shows that
$\Psi_f$ is injective, so the vectors $\Psi_f(e_i)$ span a space of dimension
$\dim_KU_K$. By \eqref{bil:eq:frame}, $\Psi_b(a_i)=\Psi_f(e_i)$, so the span
of the $a_i$ has dimension at least $\dim_KU_K$. Symmetrically for the $b_j$.

\emph{Step 3: a $B$-preserving endomorphism.} If $\sum_i\lambda_ie_i=0$ with
$\lambda_i\in R$, then
$B(\sum_i\lambda_ia_i,b_j)=\sum_i\lambda_ic_{ij}=B(\sum_i\lambda_ie_i,f_j)=0$
for all $j$, so $\sum_i\lambda_ia_i=0$ by Steps~1 and~2. Hence there is an
$R$-linear $A\colon U\to U$ with $Ae_i=a_i$, and likewise $D\colon V\to V$
with $Df_j=b_j$. By bilinearity $B(Au,Dv)=B(u,v)$. By Step~2, $A_K$ and
$D_K$ are surjective, hence invertible, and
$B_K(A_K^kx,D_K^ky)=B_K(x,y)$ for all $k\in\Z$.

\emph{Step 4: $AU=U$.} The map $\Psi\colon U\to W^s$,
$u\mapsto(B(u,f_j))_j$, is injective and $\Psi_K=\Psi_f$. Choose a
$K$-linear $L\colon W_K^s\to U_K$ with $L\circ\Psi_K=\mathrm{id}$; since $W^s$
is finitely generated there is $0\neq c\in R$ with $cL(W^s)\subseteq U$. For
$u\in U$ and $k\ge0$,
\[
\Psi_K(A_K^{-k}u)=\bigl(B_K(A_K^{-k}u,f_j)\bigr)_j
=\bigl(B(u,D^kf_j)\bigr)_j\in W^s,
\]
so $A_K^{-k}U\subseteq L(W^s)\subseteq c^{-1}U$. Since $AU\subseteq U$, the
modules $A_K^{-k}U$ form an ascending chain in $c^{-1}U\cong U$, which is
Noetherian; so $A_K^{-k}U=A_K^{-k-1}U$ for some $k$, and applying $A_K^{k+1}$
gives $AU=U$. As $A_K$ is injective, $A$ is an automorphism. Symmetrically
$D$ is an automorphism of $V$.
\end{proof}

\begin{remark}\label{bil:rem:rigidZ}
For $R=\Z$ and bases $e,f$, Step~4 is the statement that the integral
matrices $cA^{-k}$ force $|\det A|=1$, which is the determinant argument of
\cite[proof of Theorem~7.9]{Man23} for square nonsingular $B$. The proof
above uses no determinant, no squareness and no assumption on the image of
$B$; only the zero radicals of Lemma~\ref{bil:lem:radical} are needed, and
they are needed (Remark~\ref{bil:rem:radical}).
\end{remark}

\subsection{The adjoint ring and its centre}\label{bil:ssec:adjoint}

\begin{definition}\label{bil:def:adjoint}
In Setting~\ref{bil:set:basic} the \emph{adjoint ring} of $B$ is
\[
\cA(B)=\bigl\{(P,Q)\in\End_R(U)\times\End_R(V):\ B(Pu,v)=B(u,Qv)\ \forall u,v\bigr\},
\]
with componentwise addition and product $(P,Q)(P',Q')=(PP',Q'Q)$. Its centre is
denoted $\cZ(B)$. For an arbitrary bilinear map $B$ we put
$\cA(B)=\cA(\bar B)$ and $\cZ(B)=\cZ(\bar B)$.
\end{definition}

\begin{lemma}\label{bil:lem:adjoint}
In Setting~\ref{bil:set:basic}:
\begin{enumerate}
\item $\cA(B)$ is an associative $R$-algebra with identity $(1,1)$, and both
projections $(P,Q)\mapsto P$ and $(P,Q)\mapsto Q$ are injective.
\item $\cA(B)$ and $\cZ(B)$ are finitely generated $R$-modules; $\cZ(B)$ is a
commutative $R$-algebra, of finite type if $R$ is.
\item The kernel of $R\to\cZ(B)$, $\rho\mapsto(\rho,\rho)$, is $\Ann_R(U)$.
If $R$ is a domain and $U\neq0$ is torsion-free, $R\to\cZ(B)$ is injective.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $B(PP'u,v)=B(P'u,Qv)=B(u,Q'Qv)$. If $P=0$ then $B(u,Qv)=0$ for all $u$, so
$Q=0$; symmetrically. (2) $\End_R(U)$ embeds in $U^r$ by $P\mapsto(Pe_i)_i$,
and similarly for $V$, so $\cA(B)$ and $\cZ(B)$ are submodules of a finitely
generated module over a Noetherian ring; $\cZ(B)$ is generated as a ring by
ring generators of the image of $R$ and finitely many module generators.
(3) If $\rho U=0$ then $B(u,\rho v)=B(\rho u,v)=0$ for all $u$, so $\rho V=0$;
the rest is clear.
\end{proof}

\begin{remark}[Relation to \cite{GMO-rings}]\label{bil:rem:GMO}
After quotienting by the radicals, let
$f_2\colon(U\times V)\times(U\times V)\to I_B\times I_B$ be
$f_2((u,v),(u',v'))=(B(u,v'),B(u',v))$, let $\operatorname{Sym}(f_2)$ be the
set of endomorphisms $\alpha$ of $U\times V$ with $f_2(\alpha x,y)=f_2(x,\alpha
y)$, and let $Z(\operatorname{Sym}f_2)$ be the set of $\alpha\in\operatorname{Sym}(f_2)$
commuting with every element of $\operatorname{Sym}(f_2)$
\cite[Definition~3.3]{GMO-rings}. Zero radicals force such $\alpha$ to be
diagonal, $\alpha=\mathrm{diag}(P,Q)$ with $(P,Q)\in\cA(B)$, and
$\mathrm{diag}(P,Q)$ commutes with all of $\operatorname{Sym}(f_2)$ exactly when
$(P,Q)$ is central in $\cA(B)$. Hence
$\cZ(B)\cong Z(\operatorname{Sym}f_2)$: the opposite multiplication on the
second factor of $\cA(B)$ agrees with ordinary multiplication on the centre.
This is the ring obtained by applying \cite[Theorem~3.6]{GMO-rings} to the
doubled map in the proof of \cite[Theorem~3.10]{GMO-rings}; see also
\cite[Lemma~3.11]{GMO-rings} (numbering of the second arXiv version).
\end{remark}

\begin{lemma}[Encoding adjoint pairs]\label{bil:lem:encode}
In Setting~\ref{bil:set:basic} let $l\in U^r$ and $\rho\in V^s$ satisfy
$B(l_i,f_j)=B(e_i,\rho_j)$ for all $i,j$. Then there is a unique
$(P,Q)\in\cA(B)$ with $Pe_i=l_i$ and $Qf_j=\rho_j$. Conversely every
$(P,Q)\in\cA(B)$ gives such tuples.
\end{lemma}

\begin{proof}
If $\sum_i\lambda_ie_i=0$ then
$B(\sum_i\lambda_il_i,f_j)=B(\sum_i\lambda_ie_i,\rho_j)=0$ for all $j$, so
$\sum_i\lambda_il_i=0$ by \eqref{bil:eq:nondeg}; hence $P$ exists, and
likewise $Q$. The hypothesis says $B(Pe_i,f_j)=B(e_i,Qf_j)$, and bilinearity
gives $(P,Q)\in\cA(B)$. Uniqueness holds because $e$ and $f$ generate.
\end{proof}

\subsection{The compiler}\label{bil:ssec:compiler}

In this subsection we are in Setting~\ref{bil:set:basic} with $R$ a domain of
finite type and $W$ torsion-free, and we write $\cA=\cA(B)$,
$\cZ=\cZ(B)$; for $X\in\cA$ we write $X=(P_X,Q_X)$. We fix a finite set
$\cE\subset\cA$ generating $\cA$ as an $R$-module and a finite set
$G\subset\cZ$ generating $\cZ$ as a ring, with $1\in G$. Put
\[
N_U=\{P_Ee_i:E\in\cE,\ 1\le i\le r\}\subset U,\qquad
N_V=\{Q_Ef_j:E\in\cE,\ 1\le j\le s\}\subset V,
\]
and let $F\subset W$ be the finite set consisting of $0$, the $c_{ij}$, the
elements $B(x,f_j)$ for $x\in N_U$, the elements $B(e_i,y)$ for $y\in N_V$,
and the elements $B(P_ge_i,f_j)$ for $g\in G$.

\begin{definition}[The compiled system]\label{bil:def:compiled}
Let $(\Gamma,\lambda)$ be a layered basic gate system over $(\cZ,G)$ with
variables $X_1,\dots,X_N$ and layers $1,\dots,H$. The raw system
$\Gamma^\flat$ has the following unknowns: for each layer $h$, a
\emph{frame} $a^h\in U^r$, $b^h\in V^s$ and \emph{named vectors}
$\hat x^h\in U$ $(x\in N_U)$ and $\hat y^h\in V$ $(y\in N_V)$; for each
variable $X_k$, \emph{columns} $l^k\in U^r$ and $\rho^k\in V^s$. Its rows are
the following, for all $i\le r$, $j\le s$, where $h$ denotes the layer of
the variable or gate concerned:
\begin{enumerate}
\item[(F)] $B(a^h_i,b^h_j)=c_{ij}$ for every layer $h$;
\item[(L)] $B(a^h_i,b^{h+1}_j)=c_{ij}$ for $1\le h<H$;
\item[(N)] $B(\hat x^h,b^h_j)=B(x,f_j)$ for $x\in N_U$, and
$B(a^h_i,\hat y^h)=B(e_i,y)$ for $y\in N_V$;
\item[(A)] $B(l^k_i,b^h_j)-B(a^h_i,\rho^k_j)=0$ for every variable $X_k$,
$h=\lambda(k)$;
\item[(C)] $B(\hat x^h,\rho^k_j)-B(l^k_i,\hat y^h)=0$ for every variable
$X_k$, $h=\lambda(k)$, every $E\in\cE$, with $x=P_Ee_i$ and $y=Q_Ef_j$;
\item[($\times$)] $B(l^b_i,\rho^a_j)-B(l^c_i,b^h_j)=0$ for a gate $X_c=X_aX_b$;
\item[($+1$)] $B(l^c_i,b^h_j)-B(l^a_i,b^h_j)=c_{ij}$ for a gate $X_c=X_a+1$;
\item[($=$)] $B(l^a_i,b^{h}_j)-B(l^b_i,b^{h'}_j)=0$ for a gate $X_a=X_b$, where
$h=\lambda(a)$, $h'=\lambda(b)$;
\item[($0$)] $B(l^a_i,b^h_j)=0$ for a gate $X_a=0$;
\item[($g$)] $B(l^a_i,b^h_j)=B(P_ge_i,f_j)$ for a gate $X_a=g$.
\end{enumerate}
\end{definition}

The rows (A) are imposed on every variable, in particular on every variable
whose right columns $\rho$ are read in a row ($\times$); without them those
columns would be unconstrained. The rows (C) are written with two terms; the
named vectors $\hat x^h,\hat y^h$ stand for the fixed elements $P_Ee_i$ and
$Q_Ef_j$, which may not occur in a raw system.

\begin{theorem}[Compiling central arithmetic]\label{bil:thm:compile}
In the situation above:
\begin{enumerate}
\item $\Gamma$ is solvable in $\cZ$ if and only if $\Gamma^\flat$ is
solvable;
\item $\Gamma^\flat$ has shape $(2,\pm1)$ and right-hand sides in $F$, and
$(\Gamma,\lambda)\mapsto\Gamma^\flat$ is computable;
\item there is a constant $c$ depending only on $B,e,f,\cE,G$ such that, if
$(\Gamma,\lambda)$ has width $w$ and $H$ layers, then $\Gamma^\flat$ has at
most $c(1+w)H$ unknowns and $c(1+w)^3H$ rows, every unknown occurs in at most
$c(1+w)^2$ rows, and the primal graph of $\Gamma^\flat$ has pathwidth at most
$c(1+w)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(2) is clear from Definition~\ref{bil:def:compiled}.

(1), \emph{completeness.} Let $(X_k)\in\cZ^N$ solve $\Gamma$. Put $a^h=e$,
$b^h=f$, $\hat x^h=x$, $\hat y^h=y$, $l^k_i=P_{X_k}e_i$ and
$\rho^k_j=Q_{X_k}f_j$. Rows (F), (L), (N) hold trivially and (A) holds by
Lemma~\ref{bil:lem:encode}. For (C) note that, for $X,E\in\cA$,
\begin{equation}\label{bil:eq:comm}
B(P_Ee_i,Q_Xf_j)=B(P_XP_Ee_i,f_j),\qquad B(P_Xe_i,Q_Ef_j)=B(P_EP_Xe_i,f_j),
\end{equation}
and $P_XP_E=P_EP_X$ when $X$ is central. For ($\times$),
\[
 B(P_{X_b}e_i,Q_{X_a}f_j)=B(P_{X_a}P_{X_b}e_i,f_j)=B(P_{X_c}e_i,f_j),
\]
since
the first component of $X_aX_b$ is $P_{X_a}P_{X_b}$. Rows ($+1$), ($=$),
($0$), ($g$) hold because $P_{X+1}=P_X+1$.

(1), \emph{soundness.} Let a solution of $\Gamma^\flat$ be given.

\emph{All frames coincide.} By (F) and Proposition~\ref{bil:prop:rigid}
each $a^h$ generates $U$ and each $b^h$ generates $V$. Subtracting (F) at $h$
from (L) gives $B(a^h_i,b^{h+1}_j-b^h_j)=0$ for all $i$, so
$b^{h+1}=b^h$ by the zero right radical. Then (F) at $h+1$ and (L) give
$B(a^{h+1}_i-a^h_i,b^{h+1}_j)=0$ for all $j$, so $a^{h+1}=a^h$. Thus all
frames equal one frame $(a,b)$.

\emph{Normalisation.} Let $A,D$ be the automorphisms of
Proposition~\ref{bil:prop:rigid} for $(a,b)$. Replacing every unknown $u\in U$
by $A^{-1}u$ and every unknown $v\in V$ by $D^{-1}v$ preserves each value
$B(u,v)$, hence every row, and turns the frames into $(e,f)$. We may therefore
assume $a^h=e$ and $b^h=f$ for all $h$.

\emph{Named vectors.} Rows (N) now read $B(\hat x^h-x,f_j)=0$ and
$B(e_i,\hat y^h-y)=0$, so $\hat x^h=x$ and $\hat y^h=y$ by
\eqref{bil:eq:nondeg}.

\emph{Decoding.} By (A) and Lemma~\ref{bil:lem:encode} there are unique
$X_k=(P_k,Q_k)\in\cA$ with $P_ke_i=l^k_i$ and $Q_kf_j=\rho^k_j$. By
\eqref{bil:eq:comm}, row (C) says $B((P_kP_E-P_EP_k)e_i,f_j)=0$ for all $i,j$,
so $P_kP_E=P_EP_k$. Both $X_kE$ and $EX_k$ lie in $\cA$ and have the same first
component, so $X_kE=EX_k$ by Lemma~\ref{bil:lem:adjoint}(1). As $\cE$ generates
$\cA$ as an $R$-module and $R$ acts centrally, $X_k\in\cZ$.

\emph{Gates.} For a gate $X_c=X_aX_b$, row ($\times$) and the adjointness of
$X_a$ give $B(P_aP_be_i,f_j)=B(P_ce_i,f_j)$, so $P_c=P_aP_b$, which is the first
component of $X_aX_b$; hence $X_c=X_aX_b$ by Lemma~\ref{bil:lem:adjoint}(1). In
the same way ($+1$) gives $P_ce_i=P_ae_i+e_i$, so $X_c=X_a+1$; ($=$) gives
$X_a=X_b$; ($0$) gives $X_a=0$; and ($g$) gives $P_a=P_g$, so $X_a=g$.

(3) Assign to layer $h$ its frame and named vectors and the columns of the
variables $X_k$ with $\lambda(k)=h$. Layer $h$ then carries at most
$(r+s)(1+w)+|N_U|+|N_V|$ unknowns. Every row involves unknowns of a single
layer, except rows (L) and rows ($=$) across layers, which involve two
consecutive layers. Hence the bags $\beta_h=(\text{layer }h)\cup(\text{layer
}h+1)$, $1\le h<H$ (or $\beta_1=$ layer $1$ if $H=1$), form a path
decomposition, which gives the pathwidth bound. A layer contains at most $w$
variables, each in at most $w$ gates, so at most $w^2$ gates; counting the rows
of each type in which a given unknown can occur gives the bound $c(1+w)^2$ on
occurrences, and the remaining bounds follow.
\end{proof}

When the shape $(2,\pm1)$ is not needed, the named vectors can be dropped, and
addition gates and constants from all of $\cZ$ can be compiled directly. Fix
$\lambda^E_{ik},\mu^E_{jl}\in R$ with $P_Ee_i=\sum_k\lambda^E_{ik}e_k$ and
$Q_Ef_j=\sum_l\mu^E_{jl}f_l$ for $E\in\cE$.

\begin{lemma}[Additions and arbitrary constants]\label{bil:lem:constgates}
In the situation of Definition~\ref{bil:def:compiled}, let $\Gamma$ be a finite
system of gates $X_c=X_aX_b$, $X_c=X_a+X_b$ and $X_a=\gamma$, with
$\gamma\in\cZ$ arbitrary, in variables $X_1,\dots,X_N$. Let $\Gamma^\natural$
be the raw system with unknowns $a\in U^r$, $b\in V^s$ and, for each variable
$X_k$, $l^k\in U^r$, $\rho^k\in V^s$, and with the rows \textup{(F)} and
\textup{(A)} of Definition~\ref{bil:def:compiled} for a single layer, the rows
\textup{($\times$)} for product gates, and
\begin{enumerate}
\item[(C$'$)] $\sum_k\lambda^E_{ik}B(a_k,\rho^\kappa_j)-\sum_l\mu^E_{jl}B(l^\kappa_i,b_l)=0$
for every variable $X_\kappa$ and every $E\in\cE$;
\item[($+$)] $B(l^a_i,b_j)+B(l^b_i,b_j)-B(l^c_i,b_j)=0$ for a gate
$X_c=X_a+X_b$;
\item[($\gamma$)] $B(l^a_i,b_j)=B(P_\gamma e_i,f_j)$ for a gate $X_a=\gamma$.
\end{enumerate}
Then $\Gamma$ is solvable in $\cZ$ if and only if $\Gamma^\natural$ is solvable.
The system $\Gamma^\natural$ has $r(N+1)$ left and $s(N+1)$ right unknowns, it is
computable from $\Gamma$ when each $\gamma$ is given by its coordinates in a
fixed finite generating set of the $R$-module $\cZ$, and all its right-hand
sides other than those of the rows \textup{($\gamma$)} lie in
$\{0\}\cup\{c_{ij}\}$. For $\gamma=t\cdot1$, $t\in R$, the right-hand sides of
\textup{($\gamma$)} are $tc_{ij}$.
\end{lemma}

\begin{proof}
If $(X_k)$ solves $\Gamma$, put $a=e$, $b=f$, $l^k_i=P_{X_k}e_i$,
$\rho^k_j=Q_{X_k}f_j$. Rows (F), (A), ($\times$) hold as in the proof of
Theorem~\ref{bil:thm:compile}; ($+$) and ($\gamma$) hold because
$P_{X_a+X_b}=P_{X_a}+P_{X_b}$; and (C$'$) reads
$B(P_Ee_i,Q_Xf_j)=B(P_Xe_i,Q_Ef_j)$, which holds by \eqref{bil:eq:comm}, as $X$
is central. Conversely, given a solution, Proposition~\ref{bil:prop:rigid}
applied to (F) and the normalisation in the proof of
Theorem~\ref{bil:thm:compile} let us assume $a=e$ and $b=f$, since every row is
an $R$-linear combination of values of $B$. Then (C$'$) is the row (C) of
Definition~\ref{bil:def:compiled} with $\hat x=P_Ee_i$ and $\hat y=Q_Ef_j$, and
the decoding step of that proof gives $X_k=(P_k,Q_k)\in\cZ$ with
$P_ke_i=l^k_i$; product gates are decoded as there. Row ($+$) gives
$B((P_c-P_a-P_b)e_i,f_j)=0$ for all $i,j$, so $P_c=P_a+P_b$ by
\eqref{bil:eq:nondeg} and $X_c=X_a+X_b$ by Lemma~\ref{bil:lem:adjoint}(1); in the
same way ($\gamma$) gives $X_a=\gamma$. The count of unknowns is clear. The
right-hand side $B(P_\gamma e_i,f_j)$ is $R$-linear in $\gamma$, hence computable
from the coordinates of $\gamma$, and equals $tc_{ij}$ for $\gamma=t\cdot1$.
\end{proof}

\subsection{Fixed arithmetic predicates with sparse input}\label{bil:ssec:predicate}

\begin{lemma}[Layered arithmetic predicates]\label{bil:lem:predicate}
Let $C$ be an infinite ring of finite type and $G\ni1$ a finite set generating
$C$ as a ring. For every computably enumerable $K\subseteq\N$ there is a
polynomial-time map sending the binary input $n$ to a basic gate system over
$(C,G)$, solvable if and only if $n\in K$, with
$O(1+\log_2(n+1))$ layers of bounded width.
In particular $\HTP(C;G)$ is $\Sigma^0_1$-complete.
\end{lemma}

\begin{proof}
We use a ring $S$ interpretable by equations in $C$, in the sense of
\cite[Definition~2.5]{GMO-rings}: a surjection $\pi\colon D\to S$ from a
Diophantine domain $D\subseteq C^\mu$, with Diophantine pullbacks of
equality and of the graphs of ring operations. A fixed constant of $S$
can be named by choosing a tuple representing it and imposing interpreted
equality with that tuple.

We first choose a domain quotient $A$ of $C$. If $C$ has positive
characteristic, there is an infinite domain quotient $C/\mathfrak r$:
otherwise a prime filtration of $C$ as a $C$-module would have only finite
factors, forcing $C$ to be finite. This quotient has prime characteristic
$p$ and is finite over a polynomial subring $\F_p[t_1,\dots,t_d]$ by
Noether normalization, with $d\ge1$. A prime above $(t_2,\dots,t_d)$ gives
a further quotient $A$ containing $\F_p[t_1]$ and finite over it. Thus
$\Frac(A)$ is a global function field. Set $S=\F_p[t_1]$, writing
$t=t_1$ below. This is the positive-characteristic construction of
\cite[Theorem~2.17 and its proof in \S5]{GMO-rings}, with the prime
characteristic obtained by taking a domain quotient.

If $C$ has characteristic zero, take a maximal ideal of the nonzero
finite-type $\Q$-algebra $C\otimes_{\Z}\Q$; its residue field $L$ is a
number field by Zariski's lemma. The image $A$ of $C$ in $L$ is a domain of
finite type with fraction field $L$. In this case set $S=\cO_L$.

For either choice, the Diophantine generation theorem of Shlapentokh
\cite[Definition~5.3 and Theorem~5.4]{GMO-rings} interprets $S$ in $A$.
Represent elements by tuples of numerators and a common denominator in
$A$, in a fixed basis of a finite extension of $\Frac(A)$. The defining
polynomial of Diophantine generation supplies the domain condition and
ensures that the denominator is nonzero. The pullbacks of the operation
graphs and of equality are given by clearing denominators, including
the fixed denominators of the multiplication structure constants.
Finally $A$ is a quotient of $C$ by a finitely generated ideal; lift
coefficients and replace each equation $\theta=0$ by
$\theta=\sum_j q_j z_j$ with fixed ideal generators $q_j$ and fresh
unknowns $z_j$. This interprets $S$ by equations in $C$.

In the positive-characteristic case Demeyer's theorem \cite[\S5]{Dem07}
gives a fixed Diophantine definition of the recursively enumerable set
$\{t^n:n\in K\}$ over $S$. In characteristic zero, DPRM and Lagrange's
four-square theorem give $P\in\Z[x,w_1,\dots,w_k]$ such that $n\in K$ exactly
when $P(n,w)=0$ for some $w\in\Z^k$. Restricting each $w_j$ to $\Z$ by
Theorem~\ref{bil:thm:KP}(2) gives a fixed Diophantine predicate over $S$
on the parameter $n\cdot 1$.

In either case, write the bits of $n$ most significant first as
$\beta_1,\dots,\beta_L$, taking one zero bit for $n=0$. Over the interpreted
ring $S$, use a first layer defining $s_0$, one step for each bit, and a
last layer testing the fixed predicate on $s_L$. The rules in characteristic
zero are $s_0=0$ and $s_h=2s_{h-1}+\beta_h$. The rules in positive
characteristic are $s_0=1$ and $s_h=s_{h-1}^2t^{\beta_h}$. Thus the final
state is $n\cdot1$ or $t^n$, respectively. Each step uses one of two fixed
systems of equations over $S$.

Replace each layer by its interpretation over $C$: assign a tuple in $D$
to each source unknown, impose its domain condition, and use the interpreted
graphs of operations and equality to express the finitely many equations
of the layer. All interpreting witnesses in different layers are fresh.
For a state shared across two layers, put a separate tuple in each layer
and impose ordinary coordinate equality across the boundary. This is sound
because coordinate equality implies equality under $\pi$. It is complete
because one may choose a single representative for each state in a solution
over $S$ and use it in both layers; the graph pullbacks hold for every
choice of representatives of elements satisfying the given source equation.
There are only four types of layers (initial, bit $0$, bit $1$, and final),
each of fixed size independent of $n$. Write all their coefficients as
fixed integer polynomials in $G$ and apply Lemma~\ref{bil:lem:gates}
separately within each layer, retaining ordinary equalities for the
coordinate wires between adjacent layers. Every variable occurs only
within its own fixed-size layer and in at most two neighboring links.
The resulting gates have the required width and number of layers, and their
list with variable indices can be written in polynomial time in the input
length.

The gate systems are polynomial systems over $C$, so the same construction
reduces $K$ to $\HTP(C;G)$. The latter is computably enumerable by enumerating
tuples in the presented ring $C$ and testing the equations.
\end{proof}

\subsection{Proof of Theorem A}\label{bil:ssec:proofA}

Let $B\colon\Z^m\times\Z^n\to\Z^p$ be nonzero, and let $\bar B\colon\bar
U\times\bar V\to\Z^p$ be its nondegenerate quotient. By
Lemma~\ref{bil:lem:freequot}, $\bar U$ and $\bar V$ are free of positive rank;
fix bases $e$ of $\bar U$ and $f$ of $\bar V$, and lifts $\tilde e_i\in\Z^m$,
$\tilde f_j\in\Z^n$. We are in Setting~\ref{bil:set:basic} with $R=\Z$, and the
hypotheses of \S\ref{bil:ssec:compiler} hold. The ring $\cZ=\cZ(B)$ is a
subgroup of $\End(\bar U)\times\End(\bar V)$, hence free of finite rank, and
$\Z\to\cZ$ is injective by Lemma~\ref{bil:lem:adjoint}(3). Fix $\cE$, $G$ and
let $F$ be as in \S\ref{bil:ssec:compiler}; since $\bar B(\bar x,\bar y)=B(x,y)$
for lifts, $F\subset\Z^p$ consists of values of $B$ and $0$.

Apply Lemma~\ref{bil:lem:predicate} to $C=\cZ$ and $G$ to obtain a layered
basic gate system $\Gamma_n$ of bounded width and $O(1+\log_2(n+1))$ layers,
solvable if and only if $n\in K$.

Let $S_n=\Gamma_n^\flat$ be the compiled system of
Theorem~\ref{bil:thm:compile} for $\bar B$, read as a raw system for $B$ (the
same rows, unknowns in $\Z^m$ and $\Z^n$). By Theorem~\ref{bil:thm:compile}(1)
and Lemma~\ref{bil:lem:radical}, $S_n$ is solvable if and only if $n\in K$.
Items (2)--(4) of Theorem~\ref{bil:thm:A} follow from
Theorem~\ref{bil:thm:compile}(2),(3), with $F_B=F$. Finally $\QBLIN(B)$ is computably enumerable
(\S\ref{bil:ssec:conv}). \qed

\begin{remark}[Right-hand sides $0$ and $c_{ij}$]\label{bil:rem:rhs}
The set $F_B$ can be reduced to $\{0\}\cup\{B(\tilde e_i,\tilde f_j)\}$. Every
fixed vector $x=\sum_ik_ie_i$ (with $k\in\Z^r$) is named by a chain
$\hat x_0,\dots,\hat x_\ell=\hat x$, $\ell=\sum|k_i|$, with rows
$B(\hat x_0,b_j)=0$, and $B(\hat x_{t+1},b_j)-B(\hat x_t,b_j)=c_{ij}$ for a
step $+e_i$, respectively $B(\hat x_t,b_j)-B(\hat x_{t+1},b_j)=c_{ij}$ for a
step $-e_i$. After normalisation these force $\hat x_0=0$ and
$\hat x_{t+1}-\hat x_t=\pm e_i$; similarly in $V$, testing against $a$. Using
such chains for the named vectors in (N), and a named vector for $P_ge_i$
together with the row $B(l^a_i,b^h_j)-B(\widehat{P_ge_i},b^h_j)=0$ in place
of ($g$), keeps the shape $(2,\pm1)$ and bounded occurrence and
pathwidth, since all chains have fixed length.
\end{remark}

\begin{remark}[One term does not suffice in general]\label{bil:rem:oneterm}
For $B(x,y)=xy$ on $\Z\times\Z$, systems all of whose rows have one term,
$\epsilon B(x_\alpha,y_\beta)=c$ with $\epsilon=\pm1$, are decidable. Call an
unknown \emph{forced} if it occurs in a row with $c\neq0$; such an unknown is
nonzero and divides $c$, so it ranges over a finite set. Setting all unforced
unknowns to $0$ satisfies every row in which one of them occurs, since those
rows have $c=0$. So the system is solvable if and only if some assignment of the
forced unknowns from these finite sets satisfies the rows among them.
\end{remark}

\begin{remark}[Uniformity]\label{bil:rem:uniform}
The nondegenerate quotient, the lattices $\cA(B)$ and $\cZ(B)$, the sets $\cE$,
$G$ and the finite set $F_B$ are computable from the matrix of $B$ by integer
linear algebra. The proof of Theorem~\ref{bil:thm:A} uses fixed arithmetic
predicates whose defining equations may be built into the reduction for
each $B$ and $K$. No uniformity in these definitions is needed.
\end{remark}

\begin{remark}[Comparison with the line embedding]\label{bil:rem:line}
The forward direction of the reduction (completeness in
Theorem~\ref{bil:thm:compile}) holds for every $B$ with no condition on its
rows or columns, because a solution over $\cZ(B)$ is encoded by the action of
its elements on all of the fixed generators. Manin's sufficient
line-splitting condition \cite[Remark~7.10(2)]{Man23} asks for rational direct
sum decompositions with one-dimensional summands in both input spaces, a
nonzero pairing of those lines, and zero mixed pairings with their
complements. Multiplication in $\Q(i)$ fails that condition, since every
nonzero element is invertible. The integral example $\Z[i]$ is already
covered by Manin's change-of-base-ring remark \cite[Remark~7.10(1)]{Man23}.
\end{remark}

\subsection{The finite-image dichotomy: proof of Theorem B}\label{bil:ssec:proofB}

In this subsection $R$ is a ring of finite type, $U,V,W$ are finitely
generated $R$-modules, $B\colon U\times V\to W$ is $R$-bilinear, and $I=I_B$.

\begin{proposition}\label{bil:prop:finite}
If $I$ is finite, then $\BL_R(B)$ is decidable.
\end{proposition}

\begin{proof}
If $g_1,\dots,g_t$ generate $V$, the map $U\to I^t$, $u\mapsto(B(u,g_\ell))_\ell$,
has kernel $U_0$, so $\bar U$ is finite, and so is $\bar V$. Fix
representatives $\tilde U\subset U$, $\tilde V\subset V$ of these classes and
the table of values $B(x,y)$, $x\in\tilde U$, $y\in\tilde V$, as elements of
$W$. By Lemma~\ref{bil:lem:radical} a raw system is solvable if and only if it
has a solution in $\tilde U$ and $\tilde V$. For each of the finitely many
assignments compute the left-hand sides of all rows in $W$ from the table and
the given coefficients, and compare with the right-hand sides; equality in
$W$ is decidable. Compare the coset-representative argument of
\cite[Theorem~4.2(2)]{GMO-rings}.
\end{proof}

\begin{proposition}[The domain case]\label{bil:prop:domain}
Suppose $R$ is an infinite domain, $W$ is torsion-free and $B\neq0$. Let
$\cZ=\cZ(B)$ and fix a finite generating set $G\ni1$ of $\cZ$. Then $\cZ$ is an
infinite ring of finite type, and there are a finite set $F\subset I$ and a
computable many-one reduction from $\HTP(\cZ;G)$ to $\BL^2_R(B;F)$.
\end{proposition}

\begin{proof}
By Lemmas~\ref{bil:lem:radical} and~\ref{bil:lem:freequot} we may replace $B$
by $\bar B$, whose modules are nonzero and torsion-free, so that
Setting~\ref{bil:set:basic} holds with any generating tuples $e,f$. By
Lemma~\ref{bil:lem:adjoint}, $\cZ$ is of finite type and contains a copy of
$R$, so it is infinite. Compose Lemma~\ref{bil:lem:gates} with
Theorem~\ref{bil:thm:compile} for the trivial layering; the right-hand sides
lie in the set $F$ of \S\ref{bil:ssec:compiler}, which is contained in $I$.
\end{proof}

\begin{lemma}\label{bil:lem:support}
Let $M$ be a finitely generated $R$-module. If $R/\p$ is finite for every
minimal prime $\p$ of $\Supp M$, then $M$ is finite.
\end{lemma}

\begin{proof}
A finite domain is a field, so every minimal prime of $\Supp M$ is maximal.
Take a filtration of $M$ with successive quotients $R/\q_k$, $\q_k\in\Supp M$
\cite[Theorems~6.4 and~6.5]{Mat86}. Each $\q_k$ contains a minimal prime of the
support, which is maximal, so $\q_k$ equals it and $R/\q_k$ is finite.
\end{proof}

\begin{lemma}[Slicing]\label{bil:lem:slice}
Suppose $I$ is infinite. Then there are a minimal prime $\p$ of $\Supp I$ with
$R/\p$ infinite and an element $t\in R$ such that $tI\neq0$, $\p\cdot tI=0$,
and $tI$ is a torsion-free $R/\p$-module.
\end{lemma}

\begin{proof}
By Lemma~\ref{bil:lem:support} there is a minimal prime $\p$ of $\Supp I$ with
$R/\p$ infinite. The $R_\p$-module $I_\p$ is nonzero of finite length, so
there is a largest $k\ge0$ with $(\p R_\p)^kI_\p\neq0$, and, as $\p^k$ is
finitely generated, some $u\in\p^k$ with $(uI)_\p\neq0$. Since
$(\p uI)_\p\subseteq(\p R_\p)^{k+1}I_\p=0$ and $\p uI$ is finitely generated,
some $s\notin\p$ has $s\p uI=0$. Put $M=suI$; then $\p M=0$ and
$M_\p=(uI)_\p\neq0$. The $R/\p$-torsion submodule $T\subseteq M$ is finitely
generated, so some $s'\notin\p$ kills it. Put $t=s's u$. Then
$(tI)_\p=M_\p\neq0$ and $\p\cdot tI=0$. If $\rho\notin\p$ and
$\rho s'm=0$ with $m\in M$, then $m\in T$, so $s'm=0$; hence $tI=s'M$ is
torsion-free over $R/\p$.
\end{proof}

In the rest of this subsection fix $\p$ and $t$ as in Lemma~\ref{bil:lem:slice}
and put $D=R/\p$, $M=tI$, $\bar U=U/\p U$, $\bar V=V/\p V$ (here the bar
denotes reduction modulo $\p$). Since $\p M=0$, the map
\[
B_t\colon\bar U\times\bar V\to M,\qquad B_t(\bar u,\bar v)=tB(u,v),
\]
is well defined and $D$-bilinear, $D$ is an infinite domain of finite type,
$M$ is torsion-free, and $B_t\neq0$ because $M\neq0$ is generated by the values
$tB(u,v)$. Let $U'=U/U_0$ and $V'=V/V_0$ be the radical quotients of $B$
itself, and put
\[
\tilde N_U=\ker(U\to U'_\p),\qquad\tilde N_V=\ker(V\to V'_\p),\qquad
I_\tau=\ker(I\to I_\p).
\]
Fix generating tuples $e=(e_1,\dots,e_r)$ of $U$ and $f=(f_1,\dots,f_s)$ of
$V$ and put $c_{ij}=B(e_i,f_j)$.

\begin{lemma}\label{bil:lem:tau}
\textup{(a)} $B(u,y)\in I_\tau$ whenever $u\in\tilde N_U$ or $y\in\tilde N_V$.
\textup{(b)} $M\cap I_\tau=0$.
\end{lemma}

\begin{proof}
(a) If $y\in\tilde N_V$ then $\sigma y\in V_0$ for some $\sigma\notin\p$, so
$\sigma B(u,y)=0$. Symmetrically for $u$. (b) If $m\in M$ and $\sigma m=0$
with $\sigma\notin\p$, then $m=0$, because the image of $\sigma$ in $D$ is
nonzero and $M$ is torsion-free over $D$.
\end{proof}

\begin{lemma}[Local frames]\label{bil:lem:localframe}
Let $a\in U^r$, $b\in V^s$ satisfy $B(a_i,b_j)=c_{ij}$ for all $i,j$. Then the
maps
\[
\psi_b\colon U'_\p\to I_\p^s,\ u\mapsto(B(u,b_j))_j,\qquad
\varphi_a\colon V'_\p\to I_\p^r,\ v\mapsto(B(a_i,v))_i,
\]
are injective.
\end{lemma}

\begin{proof}
The map $U'\to I^s$, $u\mapsto(B(u,f_j))_j$, is injective because $f$
generates $V$ and $U'$ is the radical quotient; localisation is exact, so
$\psi_f\colon U'_\p\to I_\p^s$ is injective. Since $\p$ is minimal in $\Supp I$,
the module $I_\p$ has finite length, hence so does $U'_\p$; call it $\ell$.
Let $N\subseteq U'_\p$ be the $R_\p$-span of the images of the $a_i$. For
$\xi_i\in R_\p$ the frame equations give
$\psi_b(\sum_i\xi_ia_i)=\psi_f(\sum_i\xi_ie_i)$, so
$\psi_b(N)=\psi_f(U'_\p)$, which has length $\ell$. Therefore
$\ell=\operatorname{length}\psi_b(N)\le\operatorname{length}N\le\ell$, so
$N=U'_\p$ and $\psi_b$ is injective on $N=U'_\p$. In particular every $e_i$ is
an $R_\p$-combination of the $a_i$ in $U'_\p$. If $\varphi_a(v)=0$, then
$B(e_i,v)=0$ in $I_\p$ for all $i$; as $V'\to I^r$,
$v\mapsto(B(e_i,v))_i$, is injective and localisation is exact, $v=0$ in
$V'_\p$.
\end{proof}

\begin{proposition}[Descent with coefficients $\pm1$]\label{bil:prop:descent}
Let $F_t\subset M$ be finite and put
$F=F_t\cup\{0\}\cup\{c_{ij}\}\cup\{tc_{ij}\}$. There is a computable many-one
reduction from $\BL^2_D(B_t;F_t)$ to $\BL^2_R(B;F)$. Suppose the input system
is equipped with a placement of its unknowns in $H$ layers, with at most
$w$ unknowns per layer, at most $w$ rows per unknown, and rows supported on
one or two consecutive layers. With this placement the output has
$O((1+w)^2H)$ unknowns and rows, at most $O(1+w)$ rows per unknown, and
primal pathwidth $O(1+w)$.
\end{proposition}

\begin{proof}
Let $S$ be a system of shape $(2,\pm1)$ for $B_t$. Regard it as a one-layer
system if no placement is supplied. In the output put one frame
$a^h\in U^r$, $b^h\in V^s$ and auxiliary tuple $b^{\prime h}\in V^s$
in each layer $h$. Replace each left unknown by $x_\alpha,x'_\alpha\in U$
in its layer and each right unknown by $y_\beta\in V$ in its layer.
Impose the following rows:
\begin{enumerate}
\item $B(a^h_i,b^h_j)=c_{ij}$ in each layer $h$;
\item $B(a^h_i,b^{\prime h}_j)=tc_{ij}$ in each layer $h$;
\item $B(x'_\alpha,b^h_j)-B(x_\alpha,b^{\prime h}_j)=0$ for every $\alpha$
and $j$, with $h$ the layer of $x_\alpha$;
\item $\sum_k\epsilon_kB(x'_{\alpha(k)},y_{\beta(k)})=c$ for every row
$\sum_k\epsilon_kB_t(x_{\alpha(k)},y_{\beta(k)})=c$ of $S$.
\end{enumerate}
The shape and right-hand side restriction are immediate.

If $(\bar x_\alpha,\bar y_\beta)$ solves $S$, choose lifts $x_\alpha,y_\beta$ and
put $(a^h,b^h,b^{\prime h})=(e,f,tf)$ in every layer and
$x'_\alpha=tx_\alpha$. Rows (1)--(3) hold, and (4) holds by the definition of
$B_t$.

Conversely, in any solution, (1), (2), and Lemma~\ref{bil:lem:localframe}
imply $b^{\prime h}_j-tb^h_j\in\tilde N_V$ in each layer. Then (3) and
Lemma~\ref{bil:lem:tau}(a) imply that
$\psi_{b^h}(x'_\alpha-tx_\alpha)$ vanishes in $I_\p^s$, so
$x'_\alpha-tx_\alpha\in\tilde N_U$. Each row (4), including a row across
two layers, therefore reads
\[
\sum_k\epsilon_k\,tB(x_{\alpha(k)},y_{\beta(k)})+\tau=c
\quad\text{with }\tau\in I_\tau.
\]
Both $c$ and the sum lie in $M$, so $\tau\in M\cap I_\tau=0$ by
Lemma~\ref{bil:lem:tau}(b). Hence the reductions of $x_\alpha,y_\beta$
modulo $\p$ solve $S$. The argument uses each frame only in its own layer
and uses the same $x'_\alpha$ in every occurrence of $x_\alpha$.

There are $O(1+w)$ unknowns in each output layer. The rows (1)--(3)
number $O((1+w)H)$ and involve only one layer at a time. Discard empty
zero rows before counting (4). If any empty nonzero row remains,
return the single inconsistent row $B(x,y)-B(x,y)=c$ with that nonzero
right-hand side. Otherwise the number of payload rows (4) is at most $w^2H$ by
counting variable incidences. The occurrences of a frame unknown are
bounded by $O(1+w)$ because its only uses are in (1)--(3) in one layer.
Each original unknown contributes at most $w$ payload occurrences and
$O(1)$ rows of type (3). Unions of consecutive layers give bags of size
$O(1+w)$ for the primal graph, including a single bag when $H=1$. The
construction is polynomial time in the size of the system and its placement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bil:thm:B}]
(1) is Proposition~\ref{bil:prop:finite}. For (2), assume $I$ is infinite and
take $\p,t$ as in Lemma~\ref{bil:lem:slice}. Proposition~\ref{bil:prop:domain}
applied to $B_t$ over $D$ gives an infinite ring $\cZ=\cZ(B_t)$ of finite type,
a finite $F_t\subset M$ and a reduction from $\HTP(\cZ;G)$ to
$\BL^2_D(B_t;F_t)$; compose it with Proposition~\ref{bil:prop:descent}.

(3) Apply Lemma~\ref{bil:lem:predicate} to the infinite ring $\cZ$ of finite
type from (2) and a computably enumerable set $K$. Compile its layered
gate systems using Theorem~\ref{bil:thm:compile} for $B_t$, via its
radical quotient as in Proposition~\ref{bil:prop:domain}. That theorem
supplies the layer placement, with bounded size and occurrence and every
row in one or two consecutive layers. Radical quotients keep the shape
and placement (Lemma~\ref{bil:lem:radical}).
Proposition~\ref{bil:prop:descent} now preserves the stated bounds, and
its right-hand-side set $F$ is the same as in (2). Both target sets are
computably enumerable (\S\ref{bil:ssec:conv}); taking a
$\Sigma^0_1$-complete $K$ proves completeness.

The final sentence of the theorem follows from (1) and (3), since the systems
in $\BL^2_R(B;F)$ have coefficients $\pm1$.
\end{proof}

\begin{remark}[What is new in Theorem B]\label{bil:rem:Bnew}
With constants in every sort, the dichotomy of Theorem~\ref{bil:thm:B} is
\cite[Theorem~3.10 and Lemma~4.1]{GMO-rings} combined with
Theorem~\ref{bil:thm:KP}. Here the input names no vectors of $U$ or $V$
and supplies only output constants. Two ingredients for this language are frames,
which over a general ring of finite type have to be controlled locally at a
minimal prime of $\Supp I$ (Lemma~\ref{bil:lem:localframe}), and the descent
with coefficients $\pm1$ (Proposition~\ref{bil:prop:descent}), in which the
multiplier $t$ enters only through the right-hand sides $tc_{ij}$. Over $R=\Z$
the restriction to coefficients $\pm1$ is harmless (see after
Theorem~\ref{bil:thm:A}); for other rings it is not, because a coefficient
$t\in R\setminus\Z$ cannot be written as a sum of units $\pm1$.
\end{remark}

\begin{remark}[Right-hand sides must range over $W$]\label{bil:rem:literal}
If both the coefficients and the right-hand sides are restricted to the image
of $\Z$ in $R$, the dichotomy fails. Let $R=\F_p[x]$ and let $B$ be the
multiplication $R\times R\to R$, so that $I=R$ is infinite. The retraction
$R\to\F_p$, $x\mapsto0$, fixes all such coefficients and right-hand sides, so
a solution over $R$ maps to a solution over $\F_p\subset R$; solvability is
therefore decided by a finite search.
\end{remark}

\begin{remark}[Torsion values]\label{bil:rem:torsion}
The torsion-free hypothesis of Proposition~\ref{bil:prop:domain} cannot be
obtained by passing to $W/W_{\mathrm{tors}}$, since the values of $B$ may lie
in the torsion. For example, multiplication $R/(x)\times R/(x)\to R/(x)$ over
$R=\F_p[x,y]$ has only torsion values, while $\p=(x)$ and $t=1$ exhibit
$I=R/(x)$ as a torsion-free module over the infinite domain $\F_p[y]$.
\end{remark}

\begin{remark}[Scope]\label{bil:rem:scopeB}
All reductions are many-one. Theorem~\ref{bil:thm:B} is for each fixed $B$.
Its algorithms may use the fixed choices of $\p$, $t$, the table in
Proposition~\ref{bil:prop:finite} in the finite case, and the fixed
interpreting equations in the infinite case.
\end{remark}

\section{The arithmetic profile and quantitative forms}\label{sec:arith}

Throughout, $B\colon\Z^m\times\Z^n\to\Z^p$ is a nonzero bilinear map and
$\bar B\colon\bar U\times\bar V\to\Z^p$ its nondegenerate quotient, with $\bar U$,
$\bar V$ free of ranks $\bar m\le m$, $\bar n\le n$. We write $\cA(B)$ for the
adjoint ring of $\bar B$ and $\cZ=\cZ(B)$ for its centre, as in
Section~\ref{bil:sec}, and $\cZ_\Q=\cZ\otimes\Q$. For a ring $R$ whose
additive group is free of finite rank, $\HTP(R)$ denotes the solvability over $R$
of finite polynomial systems with coefficients in $R$ (written in a fixed
$\Z$-basis), and $\HTP_\Z(R)$ the same problem with integer coefficients. All
reductions are many-one reductions, written $\le_m$.

\subsection{What we use from Section~\ref{bil:sec}}

\begin{fact}\label{fact:sec2}
\begin{enumerate}
\item[(F1)] An instance of $\QBLIN(B)$ is solvable if and only if the same
instance is solvable for $\bar B$ (Lemma~\ref{bil:lem:radical}).
\item[(F2)] $\cZ$ is a commutative ring with $1$, its additive group is free of
finite rank $\nu\ge1$, $\Z\cdot1\subseteq\cZ$ with $\Z\to\cZ$ injective, and the
projections $\cZ\to\End\bar U$, $(P,Q)\mapsto P$, and $\cZ\to\End\bar V$,
$(P,Q)\mapsto Q$, are injective ring homomorphisms (the second one
anti-multiplicative, which is irrelevant on the commutative ring $\cZ$).
\item[(F3)] (Lemma~\ref{bil:lem:constgates}, a variant of
Theorem~\ref{bil:thm:compile}.) Fix bases $\bar e_1,\dots,\bar e_{\bar m}$
of $\bar U$ and $\bar f_1,\dots,\bar f_{\bar n}$ of $\bar V$. There is a
computable map sending each finite system $\Gamma$ of gates $X_a+X_b=X_c$,
$X_aX_b=X_c$, $X_a=\gamma$ (with $\gamma\in\cZ$ given in coordinates) to an
instance $\Gamma^\flat$ of $\QBLIN(\bar B)$ such that $\Gamma$ is solvable in
$\cZ$ if and only if $\Gamma^\flat$ is solvable. Each variable of $\Gamma$ costs
$\bar m$ left and $\bar n$ right unknowns, and one further block of $\bar m$ left
and $\bar n$ right unknowns (the frame $a_i,b_j$) is added. A gate
$X=\gamma$ is compiled to the rows $\bar B(x_i,b_j)=\bar B(P_\gamma\bar
e_i,\bar f_j)$; every other row of $\Gamma^\flat$ has its right-hand side in a
finite set depending only on $\bar B$ and the bases.
\end{enumerate}
\end{fact}

For (F3) we note that the compilation of Section~\ref{bil:sec}
(Lemma~\ref{bil:lem:constgates}, with $\Gamma^\flat=\Gamma^\natural$) treats a
constant gate $X=\gamma$ for an arbitrary $\gamma\in\cZ$ exactly as a gate with a
generator: the encoded element $X=(P,Q)$ satisfies $P=P_\gamma$ if and only if
$\bar B(P\bar e_i,\bar f_j)=\bar B(P_\gamma\bar e_i,\bar f_j)$ for all $i,j$, by
nondegeneracy, and the frame lemma allows $\bar f_j$ to be replaced by the frame
unknown $b_j$. In particular the gate $X=t\cdot1$, $t\in\Z$, becomes the rows
$\bar B(x_i,b_j)=t\,\bar B(\bar e_i,\bar f_j)$, whose right-hand sides are linear
in $t$. A polynomial system over a ring $R$ is converted into a gate system with
the same solutions in the usual way (one variable per subterm; $0$ and $-1$ are
named by $Z+Z=Z$, $E=1$, $N+E=Z$), so (F3) gives
$\HTP(\cZ)\le_m\QBLIN(B)$.

Since $\cZ_\Q$ is a finite-dimensional commutative $\Q$-algebra, it is Artinian:
$\cZ_\Q=\prod_{s=1}^hA_s$ with $A_s$ local with nilpotent maximal ideal
$\mathfrak m_s$ and primitive idempotent $\varepsilon_s$. The number fields
$F_s=A_s/\mathfrak m_s$ are the \emph{residue fields of $\cZ_\Q$}. A residue field
always exists, since $\cZ_\Q\ne0$.

\subsection{Theorem C: the arithmetic profile}

For a number field $K$ with ring of integers $\cO_K$, let
$B_K\colon\Z^d\times\Z^d\to\Z^d$, $d=[K: \Q]$, be the multiplication of $\cO_K$
written in a $\Z$-basis. Manin \cite[Conjecture~7.2]{Man23} conjectured that
$\QBLIN(B)$ is undecidable for every nonzero $B$ and observed that this would
imply the undecidability of $\HTP(\cO_K)$ for every $K$, the statement
conjectured by Denef and Lipshitz \cite{DL78} in the stronger form ``$\Z$ is
Diophantine over $\cO_K$''. In \cite[Remark~7.11]{Man23} he singled out maps
$\Z^n\times\Z^n\to\Z^n$ with full rank in every direction, a class containing the
$B_K$, as possibly the most difficult case. The next theorem describes exactly
which arithmetic enters.

\begin{theorem}[Arithmetic profile]\label{thm:C}
Let $B\colon\Z^m\times\Z^n\to\Z^p$ be nonzero, with residue fields
$F_1,\dots,F_h$ of $\cZ(B)_\Q$.
\begin{enumerate}
\item \emph{(Every residue field.)} $\HTP_\Z(\cO_{F_s})\le_m\QBLIN(B)$ for each
$s$, by a reduction computable from $B$.
\item \emph{(Degree bound.)} $\sum_{s=1}^h[F_s: \Q]\le\min(\bar m,\bar n)\le\min(m,n)$.
\item \emph{(Rings of integers.)} For every number field $K$ we
have $\cZ(B_K)=\cO_K$, and the problems $\QBLIN(B_K)$ and $\HTP_\Z(\cO_K)$ are
many-one equivalent. Consequently, by
reductions that do not use \cite{KP,ABHS}, the statement ``$\QBLIN(B)$ is
undecidable for every nonzero $B$'' is equivalent to the statement
``$\HTP_\Z(\cO_K)$ is undecidable for every number field $K$'', and the
Denef--Lipshitz conjecture implies that $\QBLIN(B)$ is $\Sigma^0_1$-complete for
every nonzero $B$.
\item \emph{(When the MRDP theorem suffices.)} The following are equivalent:
\textup{(i)} there is a ring homomorphism $\cZ(B)\to\Z$; \textup{(ii)} $\Q$ is a
residue field of $\cZ(B)_\Q$. They are decidable from $B$. If they hold, then
$\HTP_\Z(\Z)\le_m\QBLIN(B)$ through the inclusion $\Z\subseteq\cZ(B)$, so the
MRDP theorem alone shows that $\QBLIN(B)$ is $\Sigma^0_1$-complete. If they fail,
every residue field of $\cZ(B)_\Q$ has degree at least $2$.
\item \emph{(Small dimension.)} If $\min(m,n)\le3$, or more generally if some
residue field of $\cZ(B)_\Q$ has degree at most $3$, or has degree $4$ and either
a real place or a quadratic subfield, then $\Z$ is Diophantine over the ring of
integers of that residue field by results published by 1989, and $\QBLIN(B)$ is $\Sigma^0_1$-complete without
\cite{KP,ABHS}.
\end{enumerate}
\end{theorem}

Part~(3) shows that Theorem~\ref{bil:thm:A} contains the undecidability of
Hilbert's tenth problem over every ring of integers $\cO_K$, recently proved in
\cite{KP,ABHS}: the special case $B=B_K$ is that problem.
Part~(4) is the exact criterion for the scalar-inclusion reduction with a
retraction to $\Z$. Example~\ref{ex:quaternion} shows that the rank profile
considered in \cite[Remark~7.11]{Man23} does not determine this criterion.

\subsubsection{Every residue field}

\begin{lemma}\label{lem:interp}
Let $\cZ$ be a commutative ring whose additive group is free of finite rank
$\nu$, and let $F$ be a residue field of $\cZ_\Q$. There is a computable map
$\Gamma\mapsto\Gamma^\sharp$ from gate systems over $\cO_F$ (gates $X_a+X_b=X_c$,
$X_aX_b=X_c$, $X_a=1$, and $X_a=t$ with $t\in\Z$) to polynomial systems over
$\cZ$ with coefficients in $\cZ$ such that $\Gamma$ is solvable in $\cO_F$ if and
only if $\Gamma^\sharp$ is solvable in $\cZ$. Moreover $\Gamma^\sharp$ consists
of polynomial equations with coefficients depending only on $\cZ$ and $F$,
together with one gate $w=t\cdot1$ for each gate $X_a=t$ of $\Gamma$.
\end{lemma}

\begin{proof}
Let $F=A_s/\mathfrak m_s$, $\varepsilon=\varepsilon_s$, and let
$\pi\colon\cZ\to F$ be the composite $\cZ\to\cZ_\Q\to A_s\to F$.

\emph{The kernel of $\pi$ is Diophantine.} Choose $M\in\Z_{>0}$ with
$h:=M\varepsilon\in\cZ$. We claim
\[
\ker\pi=\{x\in\cZ: \ hx^\nu=0\}.
\]
The image of $x$ in $A_s$ is $\varepsilon x$, and it lies in $\mathfrak m_s$ if
and only if it is nilpotent, since $A_s$ is local Artinian. An element $y$ of the
$\nu$-dimensional commutative algebra $\cZ_\Q$ is nilpotent if and only if
$y^\nu=0$: multiplication by a nilpotent $y$ is a nilpotent endomorphism of a
$\nu$-dimensional space, so its $\nu$-th power vanishes, and applying it to $1$
gives $y^\nu=0$. Since $\varepsilon$ is idempotent, $(\varepsilon x)^\nu=\varepsilon
x^\nu$, and since $\cZ$ is torsion-free, $\varepsilon x^\nu=0$ if and only if
$hx^\nu=0$.

\emph{The order.} $O:=\pi(\cZ)$ is a subring of $F$ that is finitely generated as
an abelian group and spans $F$ over $\Q$, because $\cZ_\Q\to F$ is onto; so $O$
is an order of $F$, and $O\cong\cZ/\ker\pi$. Let $f=[\cO_F:O]$. Then
$f\cO_F\subseteq O$. If $\omega_1,\dots,\omega_d$ is a $\Z$-basis of $\cO_F$ and
$g_i=f\omega_i\in O$, then $f\cO_F=\sum_iOg_i$: the right side contains
$\sum_i\Z g_i=f\cO_F$ and is contained in $f\cO_F$, as $f\cO_F$ is an
$O$-submodule of $F$. Choose $\tilde g_i\in\cZ$ with $\pi(\tilde g_i)=g_i$.

\emph{The translation.} For each variable $X_k$ of $\Gamma$ introduce variables
$x_k$ and $y_{k,1},\dots,y_{k,d}$ in $\cZ$, intended to satisfy
$\pi(x_k)=fX_k$. Let $\Gamma^\sharp$ consist of
\begin{enumerate}
\item[(i)] $h\bigl(x_k-\sum_iy_{k,i}\tilde g_i\bigr)^\nu=0$ for every $k$;
\item[(ii)] $h(x_a+x_b-x_c)^\nu=0$ for every gate $X_a+X_b=X_c$;
\item[(iii)] $h(x_ax_b-fx_c)^\nu=0$ for every gate $X_aX_b=X_c$;
\item[(iv)] $h(x_a-f)^\nu=0$ for every gate $X_a=1$;
\item[(v)] $w=t\cdot1$ and $h(x_a-fw)^\nu=0$, with a fresh variable $w$, for every
gate $X_a=t$.
\end{enumerate}
By the claim, (i) says $\pi(x_k)\in\sum_iOg_i=f\cO_F$, and (ii)--(v) say
$\pi(x_a)+\pi(x_b)=\pi(x_c)$, $\pi(x_a)\pi(x_b)=f\pi(x_c)$, $\pi(x_a)=f$ and
$\pi(x_a)=ft$. Given a solution of $\Gamma^\sharp$, put
$X_k=\pi(x_k)/f\in\cO_F$; then $fX_afX_b=f\cdot fX_c$ gives $X_aX_b=X_c$, and the
other gates follow likewise. Given a solution $(X_k)$ of $\Gamma$, write
$fX_k=\sum_i\lambda_{k,i}g_i$ with $\lambda_{k,i}\in O$, lift $\lambda_{k,i}$ to
$y_{k,i}\in\cZ$, and put $x_k=\sum_iy_{k,i}\tilde g_i$ and $w=t$. All data
($\nu$, $h$, $f$, $\tilde g_i$) are computable from a multiplication table of
$\cZ$ by linear algebra over $\Q$ and $\Z$, factorisation of polynomials over
$\Q$, and the computation of $\cO_F$.
\end{proof}

\begin{proposition}[Theorem~\ref{thm:C}(1)]\label{prop:residue}
For every residue field $F$ of $\cZ(B)_\Q$ we have
$\HTP_\Z(\cO_F)\le_m\HTP(\cZ(B))$ and $\HTP(\cZ(B))\le_m\QBLIN(B)$. If $\Z$ is Diophantine over
$\cO_F$, then $\QBLIN(B)$ is $\Sigma^0_1$-complete.
\end{proposition}

\begin{proof}
Convert an instance of $\HTP_\Z(\cO_F)$ to a gate system, apply
Lemma~\ref{lem:interp} and then (F3) and (F1). Suppose
$\Z=\{x\in\cO_F: \exists y\ D(x,y)=0\}$ with $D$ a polynomial over $\cO_F$. We may
assume $D$ has coefficients in $\Z$. Indeed, fix $\theta\in\cO_F$ with
$F=\Q(\theta)$, its minimal polynomial $\mu\in\Z[T]$, and $N\in\Z_{>0}$ with
$N\cO_F\subseteq\Z[\theta]$, and write $ND(x,y)=D'(\theta,x,y)$ with $D'$ over
$\Z$. If $T\in\cO_F$ satisfies $\mu(T)=0$, then $\theta\mapsto T$ defines an
automorphism $\sigma$ of $F$, as in the proof of Proposition~\ref{prop:OK}, and
$\{x: \exists y\ D'(T,x,y)=0\}=\sigma(\Z)=\Z$. Hence
$\Z=\{x\in\cO_F: \exists y,T\ D'(T,x,y)=0,\ \mu(T)=0\}$, a definition by a
system with integer coefficients, which we write again as $D(x,y)=0$. Now a
system over $\Z$ is solvable in $\Z$ if and only if the system obtained by adding
$D(x_k,y_k)=0$ for every variable $x_k$ is solvable in $\cO_F$; so $\HTP_\Z(\Z)\le_m\HTP_\Z(\cO_F)$,
and $\HTP_\Z(\Z)$ is $\Sigma^0_1$-complete by the MRDP theorem
\cite{DPR61,Mat70}. Finally $\QBLIN(B)$ is computably enumerable.
\end{proof}

The ingredients of Lemma~\ref{lem:interp} are standard in the theory of
existential interpretations: Garreta, Miasnikov and Ovchinnikov show that every
infinite finitely generated ring of characteristic zero and finite rank $n$
existentially interprets some ring of algebraic integers of degree at most $n$
\cite[Theorem~2.17(3)]{GMO-rings}, building on Eisentr\"ager's thesis
\cite{Eis03}. What Lemma~\ref{lem:interp} adds is that \emph{every} residue
field can be reached, with explicit formulas; together with
Proposition~\ref{prop:degree} this replaces the bound ``degree at most
$\operatorname{rank}\cZ$'' by ``degree at most $\min(m,n)$''.

\subsubsection{The degree bound}

\begin{proposition}[Theorem~\ref{thm:C}(2)]\label{prop:degree}
$\sum_s[F_s: \Q]\le\min(\bar m,\bar n)$.
\end{proposition}

\begin{proof}
By (F2), $\cZ\to\End\bar U$ is injective, and so is $\cZ_\Q\to\End(\bar
U_\Q)$, since $\Q$ is flat over $\Z$. Thus $\bar U_\Q$ is a faithful
$\cZ_\Q$-module and $\bar U_\Q=\bigoplus_s\varepsilon_s\bar U_\Q$ with
$\varepsilon_s\bar U_\Q\ne0$ for every $s$. Each $\varepsilon_s\bar U_\Q$ is a
nonzero finitely generated module over the local ring $A_s$, so by Nakayama's
lemma $\varepsilon_s\bar U_\Q/\mathfrak m_s\varepsilon_s\bar U_\Q$ is a nonzero
$F_s$-vector space, of $\Q$-dimension at least $[F_s: \Q]$. Hence
$\bar m=\dim_\Q\bar U_\Q\ge\sum_s[F_s: \Q]$. The same argument with $\bar V$
gives the bound by $\bar n$.
\end{proof}

The bound is attained by $B_K$, for which $\bar m=\bar n=[K: \Q]$ and the only
residue field is $K$ (Proposition~\ref{prop:OK}).

If equality holds with either $\bar m$ or $\bar n$, then $\cZ_\Q$ is
reduced. Indeed, on that side every nonzero local summand and its
residue-field quotient have the same dimension $[F_s: \Q]$. Thus
$\mathfrak m_s$ annihilates its summand and all the other summands. By
faithfulness $\mathfrak m_s=0$ for every $s$.

\begin{proposition}[Realization of residue-field and quotient-rank profiles]
\label{prop:profile-realization}
Fix a nonempty finite list $F_1,\ldots,F_h$ of number fields, allowing
repetitions. A pair $(M,N)$ is realized as the two nondegenerate quotient
ranks of a bilinear map whose rational adjoint centre has this list of
residue fields if and only if there exist positive integers $a_s,b_s$ with
\[
 M=\sum_{s=1}^h a_s[F_s: \Q],
 \qquad
 N=\sum_{s=1}^h b_s[F_s: \Q].
\]
The existence assertion allows the output rank to vary. Any ambient
ranks $m\ge M$, $n\ge N$ are possible, with corresponding radical ranks
$m-M$ and $n-N$.
\end{proposition}

\begin{proof}
For necessity, let $A_s$ be the corresponding Artinian local factor
with nilpotent maximal ideal $\mathfrak m_s$. It contains a copy of
$F_s$ over $\Q$. Indeed, choose a primitive element $\theta$ of $F_s$,
write $\mu$ for its minimal polynomial, and take a lift $a\in A_s$
of $\theta$. Then $\mu(a)\in\mathfrak m_s$ and $\mu'(a)$ is a unit by
separability. Replacing $a$ by $a-\mu(a)/\mu'(a)$ leaves its residue
unchanged and squares the ideal power containing the error, by Taylor
expansion. Nilpotence gives an exact root after finitely many
corrections, and $\Q[T]/(\mu)$ embeds by evaluation at that root.
Faithfulness on each side guarantees that
$\varepsilon_s\bar U_\Q$ and $\varepsilon_s\bar V_\Q$ are nonzero.
Their dimensions over this coefficient field are the desired $a_s,b_s$.

Conversely write $O_s=\cO_{F_s}$ and define
$\beta_s\colon O_s^{a_s}\times O_s^{b_s}\to O_s^{a_sb_s}$
by $\beta_s(u,v)=(u_iv_j)_{i,j}$. In the direct sum of the $\beta_s$
with independent output summands, an adjoint pair preserves the
summands: comparing the adjoint equation on vectors supported in two
distinct summands puts its two sides in disjoint output summands, and
nondegeneracy then forces the off-diagonal blocks to vanish. In a
single summand, take $u=te_i$ and $v=e_j$ in the adjoint equation.
One side is supported in column $j$, the other in row $i$. Reading the
$(i,j)$ entry gives $(P(te_i))_i=t(Qe_j)_j$. It follows that $P$ is
coordinatewise multiplication by one $c\in O_s$ common to all $i,j$.
This comparison also applies when $a_s=1$ or $b_s=1$, since the
corresponding single row or column is still available.
Taking $u=e_i$ and arbitrary $v$ gives $Q(v)=cv$. Every such pair
is adjoint, so the adjoint ring and its centre are both
$\prod_s O_s$. Each block is nondegenerate because a nonzero input coordinate gives
a nonzero output coordinate against a standard basis vector on the
other side. Therefore the direct sum is nondegenerate and has the
asserted ranks. Appending ignored integral variables produces exactly
the stated radicals and leaves the quotient map and its adjoint centre
unchanged.
\end{proof}

\subsubsection{Rings of integers}

\begin{proposition}[Theorem~\ref{thm:C}(3)]\label{prop:OK}
For every number field $K$, $\cZ(B_K)\cong\cO_K$ and
$\QBLIN(B_K)\equiv_m\HTP_\Z(\cO_K)$.
\end{proposition}

\begin{proof}
Identify $\Z^d$ with $\cO_K$, so $B_K(u,v)=uv$. Both radicals vanish because
$\cO_K$ is a domain. If $(P,Q)$ is adjoint, $P(u)v=uQ(v)$ for all $u,v$; with
$u=1$ we get $Q(v)=av$ for $a=P(1)$, and with $v=1$ we get $P(u)=uQ(1)=ua$.
Conversely every pair of multiplications by the same $a\in\cO_K$ is adjoint. So
$\cA(B_K)\cong\cO_K$, which is commutative, and $\cZ(B_K)\cong\cO_K$; its only
residue field is $K$. Proposition~\ref{prop:residue} gives
$\HTP_\Z(\cO_K)\le_m\QBLIN(B_K)$.

Conversely, an instance $\sum_{i,j}a^{(q)}_{ij}u_iv_j=c_q$ of $\QBLIN(B_K)$ is a
polynomial system over $\cO_K$ with integer coefficients and constants
$c_q\in\cO_K$. Following \cite[Proposition~7.3]{Man23}, fix $\theta\in\cO_K$ with
$K=\Q(\theta)$, its minimal polynomial $\mu\in\Z[T]$, and $D\in\Z_{>0}$ with
$D\cO_K\subseteq\Z[\theta]$, and compute $g_q\in\Z[T]$ with $Dc_q=g_q(\theta)$.
Replace the instance by the system $D\sum_{i,j}a^{(q)}_{ij}u_iv_j-g_q(T)=0$
($1\le q\le s$), $\mu(T)=0$, with a new unknown $T$. A solution of the instance
gives a solution with $T=\theta$. Conversely, if $T=\theta'$ in a solution, then
$\theta\mapsto\theta'$ defines a field embedding $K\to K$, which is an
automorphism $\sigma$ because $K$ is finite-dimensional over $\Q$; $\sigma$
preserves $\cO_K$, and applying $\sigma^{-1}$ gives a solution with $T=\theta$,
hence a solution of the instance.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}(3)]
If $\QBLIN(B)$ is undecidable for every $B$, then so is $\QBLIN(B_K)$, hence
$\HTP_\Z(\cO_K)$ by Proposition~\ref{prop:OK}. If $\HTP_\Z(\cO_K)$ is
undecidable for every $K$, then for a given $B$ pick any residue field $F$ of
$\cZ(B)_\Q$; Proposition~\ref{prop:residue} shows that $\QBLIN(B)$ is
undecidable. If $\Z$ is Diophantine over every $\cO_K$, the last assertion of
Proposition~\ref{prop:residue} applies. None of these steps uses \cite{KP,ABHS}.
\end{proof}

By \cite[Theorem~1.2]{KP} (see also \cite{ABHS} and \cite[\S1.2]{Poo25}) $\Z$ is Diophantine over $\cO_K$ for every number
field $K$, which proves Theorem~\ref{bil:thm:A} once more and shows that every
$\QBLIN(B)$ is $\Sigma^0_1$-complete.

\subsubsection{When the MRDP theorem suffices}

\begin{proposition}[Theorem~\ref{thm:C}(4)]\label{prop:MRDP}
For a nonzero $B$ the following are equivalent: \textup{(i)} there is a ring
homomorphism $\varphi\colon\cZ(B)\to\Z$; \textup{(ii)} $\Q$ is a residue field of
$\cZ(B)_\Q$. Both are decidable from $B$. Under them, a system with integer
coefficients is solvable in $\Z$ if and only if it is solvable in $\cZ(B)$, so
$\HTP_\Z(\Z)\le_m\HTP(\cZ(B))\le_m\QBLIN(B)$ via the identity on systems.
\end{proposition}

\begin{proof}
(i)$\Rightarrow$(ii): $\varphi\otimes\Q\colon\cZ_\Q\to\Q$ is onto, its kernel
is a maximal ideal, and the corresponding local factor $A_s$ has residue field
$\Q$. (ii)$\Rightarrow$(i): if $F_s=\Q$, the order $\pi_s(\cZ)\subseteq\Q$ of
Lemma~\ref{lem:interp} is a finitely generated subring of $\Q$ containing $1$,
hence equal to $\Z$, and $\pi_s\colon\cZ\to\Z$ is a ring homomorphism.

\emph{Decidability.} Let $b_1,\dots,b_\nu$ be a $\Z$-basis of $\cZ$ and $\chi_i$
the characteristic polynomial of multiplication by $b_i$. By Cayley--Hamilton
$\chi_i(b_i)=0$, so $\varphi(b_i)$ is an integer root of $\chi_i$. There are
finitely many candidate tuples $(\varphi(b_i))_i$, and for each one checks
$\varphi(1)=1$ and multiplicativity on the structure constants.

\emph{Retraction.} $\Z\cdot1\subseteq\cZ$ and $\varphi$ restricts to the identity
on $\Z\cdot1$. A solution in $\Z$ is a solution in $\cZ$; applying $\varphi$ to a
solution in $\cZ$ gives one in $\Z$. The second reduction is (F3), (F1).
\end{proof}

Condition (i) holds, for instance, in the following cases. (a) Some simple
factor of the semisimple algebra
$\cA(B)_\Q/\operatorname{rad}\cA(B)_\Q$ has centre $\Q$: the image of
$\cZ_\Q$ in that centre is a unital subalgebra of $\Q$. (b) $p=1$: then $\bar
B(u,v)=u^{\mathsf T}Dv$ with $D$ square and invertible over $\Q$, the adjoint
pairs are $(P,D^{-1}P^{\mathsf T}D)$, and $\cA(B)_\Q$ is a full matrix algebra
over $\Q$. (c) $B$ is the multiplication of an order in a central simple
$\Q$-algebra (as in Example~\ref{ex:quaternion}).

\begin{example}[Quaternion orders]\label{ex:quaternion}
Let $\Lambda=\Z\langle1,i,j,k\rangle$ be the Lipschitz order in the rational
quaternions $\mathbb H_\Q$ and $B_\Lambda\colon\Z^4\times\Z^4\to\Z^4$ its
multiplication. For every nonzero linear $L\colon\Z^4\to\Z$ the form
$L\circ B_\Lambda$ is nondegenerate: for $u\ne0$, $u\mathbb H_\Q=\mathbb H_\Q$, so
$L(u\,\cdot)\ne0$. Thus $B_\Lambda$ has full rank in every direction, the class
of \cite[Remark~7.11]{Man23}; Proposition~7.7 of \cite{Man23} needs a direction of
rank one, Theorem~7.9 needs $p=1$, and Remark~7.10(2) needs a line $\Q u$ and a
complement $S'$ of a line in $\Q^4$ with $uS'=0$, which is impossible in a
division algebra. On the other hand, if $(P,Q)$ is adjoint then $P(u)v=uQ(v)$;
$u=1$ gives $Q(v)=av$ with $a=P(1)$, and $v=1$ gives $P(u)=ua$. So
$\cA(B_\Lambda)\cong\Lambda^{\mathrm{op}}$ and $\cZ(B_\Lambda)$ is the centre of
$\Lambda$, which is $\Z$. By Proposition~\ref{prop:MRDP}, $\QBLIN(B_\Lambda)$ is
$\Sigma^0_1$-complete by the MRDP theorem alone. The same holds for the Hurwitz
order. By contrast, for a quartic field $K$ the map $B_K$ has the same shape and
also full rank in every direction, but $\QBLIN(B_K)\equiv_m\HTP_\Z(\cO_K)$ by
Proposition~\ref{prop:OK}.
\end{example}

\begin{remark}[Answer to {\cite[Remark~7.11]{Man23}}]\label{rem:711}
Remark~7.11 of \cite{Man23} suggests that the difficulty of $\QBLIN(B)$ is
governed by how many independent coordinates $B$ has and how low the rank of
$L\circ B$ can be. Theorem~\ref{thm:C} and Example~\ref{ex:quaternion} show that
how the centre $\cZ(B)$ of the adjoint ring distinguishes two maps with
identical shape and full rank in every direction. For $B_\Lambda$ the
scalar-retraction argument uses the MRDP theorem. For $B_K$ the precise
many-one equivalence is with Hilbert's tenth problem over $\cO_K$.
Theorem~\ref{thm:C}(2) gives a dimension bound on the residue fields.
\end{remark}

\subsubsection{Small dimension}

\begin{corollary}[Theorem~\ref{thm:C}(5)]\label{cor:classical}
Suppose some residue field $F$ of $\cZ(B)_\Q$ has $[F: \Q]\le3$, or has
$[F: \Q]=4$ and either a real place or a quadratic subfield; in particular this
holds if $\min(m,n)\le3$. Then $\Z$ is Diophantine over $\cO_F$ by
\cite{Den75,DL78,Den80,Phe88,Shl89}, and $\QBLIN(B)$ is $\Sigma^0_1$-complete.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:degree} the hypothesis holds when $\min(m,n)\le3$. A
number field of degree at most $3$ is $\Q$, a quadratic field, a totally real
cubic field, or a cubic field with exactly one complex place. A quartic field
with a real place is totally real or has exactly one complex place (signature
$(2,1)$). That $\Z$ is Diophantine over the ring of integers is due to Denef and
Lipshitz \cite{DL78} and Denef \cite{Den80} for totally real fields and quadratic
extensions of totally real fields (this includes every quadratic field), to
Denef and Lipshitz \cite{DL78} for quartic fields with a quadratic subfield, and
to Pheidas \cite{Phe88} and Shlapentokh \cite{Shl89} for fields with exactly one
complex place; see also \cite{Den75} for quadratic fields and \cite{Vid89} for
one complex place, and the account in \cite[\S3.1]{GFP20}. Conclude by
Proposition~\ref{prop:residue}.
\end{proof}

\begin{remark}
The remaining quartic fields are the totally imaginary ones without a quadratic
subfield, for example $\Q[x]/(x^4-x+1)$, of discriminant $229$ and Galois group
$S_4$. These fields are outside the classical cases listed in
Corollary~\ref{cor:classical}. In particular that corollary does not cover
every $B$ with $\min(m,n)=4$.
\end{remark}

Theorem~\ref{thm:C}(3) identifies $\QBLIN(B_K)$ with
$\HTP_\Z(\cO_K)$ in every degree. For instance $K=\Q(2^{1/5})$ has signature $(1,2)$; it is
not totally real, not a quadratic extension of any field (its degree is odd), and
has two complex places, so it lies outside the first three classes listed in
\cite[\S1.1]{KP}. For this particular $K$, $\Z$ is nevertheless Diophantine over
$\cO_K$ without \cite{KP,ABHS}, by the elliptic-curve criterion of Poonen
\cite{Poo02} applied to a curve of rank one over $\Q$ that keeps its rank over $K$
\cite[\S3.1]{GFP20}. For a different derivation of the general result,
see \cite{Zyw25,Poo25}.

\begin{remark}[Uniformity in $B$]\label{rem:uniform}
All data in Lemma~\ref{lem:interp}, Proposition~\ref{prop:MRDP} and (F3) are
computable from the matrix of $B$. Hence the reductions of
Theorem~\ref{thm:C} are uniform in $B$ on the decidable class of maps satisfying
Theorem~\ref{thm:C}(4), which contains all forms ($p=1$) and all orders in
central simple algebras. Across the full families, a single algorithm producing a halting reduction
from each nonzero $B$ exists if and only if a single algorithm produces a
halting reduction to $\HTP_\Z(\cO_F)$ from each number field $F$. Given the
latter, compute one residue field of $\cZ(B)_\Q$ and use
Lemma~\ref{lem:interp} and (F3). Given the former, apply it to the computable
multiplication map $B_F$ and use Proposition~\ref{prop:OK}.
\end{remark}

\subsection{Theorem D: quantitative forms}

Let $\QBLIN_r(B)$ be the restriction of $\QBLIN(B)$ to instances with $r$ left
and $r$ right unknowns (any number of rows), and
\[
\rho(B)=\min\{r: \QBLIN_r(B)\text{ is undecidable}\}\in\Z_{\ge1}\cup\{\infty\}.
\]
Write $\Imm B=\{B(u,v)\}\subseteq\Z^p$, let $I_k$ be the dot product on $\Z^k$,
and $\rho_k=\rho(I_k)$; note $\QBLIN(I_1)$ is Manin's problem (Q-DIFF)
\cite[Lemma~7.4]{Man23}. Since a unimodular change of coordinates in $\Z^m$ or
$\Z^n$ is a bijection on unknowns, $\rho$ is invariant under it, and by (F1)
$\rho(B)=\rho(\bar B)$. For a coefficient array, the \emph{Gram matrix} of a
candidate solution is $X=(B(u_i,v_j))_{i,j}\in(\Z^p)^{r\times r}$; an instance
is solvable if and only if the affine set of $X$ satisfying its rows meets the set
$S_r(B)$ of Gram matrices of $r$ pairs.

\begin{theorem}[Quantitative profile]\label{thm:D}
\begin{enumerate}
\item \emph{(One fixed system, one parameter.)} For every nonzero $B$ there are
$r_B,s_B\in\N$, integers $a^{(q)}_{ij}$ and vectors $c^0_q,c^1_q\in\Z^p$ such
that
\[
\Bigl\{t\in\N: \ \sum_{i,j\le r_B}a^{(q)}_{ij}B(u_i,v_j)=c^0_q+t\,c^1_q\
(q\le s_B)\text{ is solvable}\Bigr\}
\]
is $\Sigma^0_1$-complete. In particular $\rho(B)\le r_B<\infty$.
\item \emph{(One pair.)} $\rho(B)=1$ if and only if $\Imm B$ is not recursive.
There are $B$ with $\rho(B)=1$. If $p=1$ or $\min(m,n)\le2$, then $\Imm B$ is
recursive, so $\rho(B)\ge2$.
\item \emph{(Forms.)} Let $p=1$ and $k=\rank B$. Then
$\max(3,k+1)\le\rho(B)\le k+\rho_1-1$. There is an absolute $k_0$ such that $\rho(B)=k+1$ for every scalar-valued form of rank $k\ge k_0$.
\item \emph{(Rows.)} If $k\ge s$, the restriction of $\QBLIN(I_k)$ to $s$ rows is
decidable. Hence no fixed number of rows makes $\QBLIN(B)$ undecidable for every
$B$, although by (1) a fixed number $s_B$ suffices for each $B$.
\item \emph{(Sums of three cubes.)} If $\QBLIN_{k+1}(I_k)$ is decidable for some
$k\ge4$, or $\QBLIN_5(I_1)$ is decidable, or the image of the map
$\beta_3\colon\Z^5\times\Z^4\to\Z^6$ of
Proposition~\ref{prop:barrier} is recursive, then there is an algorithm deciding
which integers are sums of three integer cubes.
\end{enumerate}
\end{theorem}

No algorithm for sums of three cubes is known, so proving
$\rho_k\ge k+2$ for any $k\ge4$, or $\rho_1\ge6$, would solve that
decision problem. The rest of this section proves Theorem~\ref{thm:D}.

\subsubsection{Elementary reductions}

\begin{lemma}\label{lem:basic}
\begin{enumerate}
\item $\QBLIN_1(B)$ is decidable if and only if membership in $\Imm B$ is
decidable, by uniform reductions. The reduction to membership uses
at most one query.
\item Every instance of $\QBLIN_r(B)$ is computably equivalent to one with at most
$r^2$ rows.
\item Membership in images of bilinear maps $\Z^{m}\times\Z^{n}\to\Z^p$ is decidable
uniformly in the map if and only if the restriction of $\QBLIN(I_1)$ to $p$ rows
is decidable.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The rows read $a_qB(u,v)=c_q$ with $a_q\in\Z$. If all $a_q=0$ the instance is
solvable if and only if all $c_q=0$. Otherwise fix $a_{q_0}\ne0$; the instance is
unsolvable unless $w=c_{q_0}/a_{q_0}\in\Z^p$ and $a_qw=c_q$ for all $q$, and then
it is solvable if and only if $w\in\Imm B$. Conversely $w\in\Imm B$ is the
instance $B(u,v)=w$.

(2) The rows say $A\tilde X=C$, where $\tilde X\in\Z^{r^2\times p}$ lists the
entries of the Gram matrix, $A\in\Z^{s\times r^2}$ and $C\in\Z^{s\times p}$. Let
$G\in GL_s(\Z)$ with $GA=H$ in Hermite normal form. If a zero row of $H$ meets a
nonzero row of $GC$, output a fixed unsolvable instance; otherwise keep the at
most $r^2$ nonzero rows of $H\tilde X=GC$.

(3) A $p$-row instance of $\QBLIN(I_1)$ with $N$ pairs of unknowns asks
whether $c\in\Imm\beta$, where $\beta(x,y)=(\sum_{i,j}a^{(q)}_{ij}x_iy_j)_{q\le p}$ on
$\Z^N\times\Z^N$; and every map $\Z^m\times\Z^n\to\Z^p$ is of this form after
padding to $N=\max(m,n)$.
\end{proof}

\begin{lemma}[After {\cite[Lemma~7.4]{Man23}} and {\cite[Lemma~2.1]{CKMVW-undec}}]\label{lem:qdiff}
There are $r_1,s\in\N$, $a^{(q)}_{ij}\in\Z$ and $c^0,c^1\in\Z^s$ such that
$\{t\in\N: \ \sum_{i,j\le r_1}a^{(q)}_{ij}x_iy_j=c^0_q+tc^1_q\ (q\le s)\text{ is
solvable in }\Z\}$ is $\Sigma^0_1$-complete. Consequently $\rho_1<\infty$, and
the map $\beta_{\mathrm{univ}}(x,y)=(\sum_{i,j}a^{(q)}_{ij}x_iy_j)_q$ on
$\Z^{r_1}\times\Z^{r_1}$ has non-recursive image, so $\rho(\beta_{\mathrm{univ}})=1$.
\end{lemma}

\begin{proof}
By the MRDP theorem \cite{DPR61,Mat70} (with unknowns in $\Z$, by Lagrange's
four-square theorem) there is $P\in\Z[z_0,z_1,\dots,z_\ell]$ such that
$\mathcal K=\{t\in\N: \exists z\in\Z^\ell\ P(t,z)=0\}$ is $\Sigma^0_1$-complete.
Introducing a variable for each subterm of $P$, the condition becomes a fixed
system of equations, each a polynomial of degree at most $2$ with integer
coefficients equal to an integer constant, together with $z_0=t$. Renumber the
variables of this system, $z_0$ included, as $z_1,\dots,z_N$, so that the index
$0$ is free. Introduce
unknowns $x_0,\dots,x_N$, $y_0,\dots,y_N$, the rows $x_0y_0=1$ and
$x_iy_0-x_0y_i=0$, and replace $z_iz_j$ by $x_iy_j$ and $z_i$ by $x_iy_0$. The row
$x_0y_0=1$ forces $x_0=y_0=\epsilon\in\{\pm1\}$, the next rows force $y_i=x_i$,
and $z_i=\epsilon x_i$ then satisfies $z_iz_j=x_iy_j$ and $z_i=x_iy_0$;
conversely take $\epsilon=1$, $x_i=y_i=z_i$. Only the row coming from $z_0=t$ has
a right-hand side depending on $t$. For the last assertion, $t\mapsto
c^0+tc^1$ reduces $\mathcal K$ to $\Imm\beta_{\mathrm{univ}}$.
\end{proof}

\begin{remark}
Roman'kov \cite{Rom16} constructs finitely generated nilpotent groups of class two
in which the equation $[x,y]=g$, with $g$ the input, is undecidable; this is a
group-theoretic form of $\rho=1$ for the commutator map.
\end{remark}

\subsubsection{Recursive images}

\begin{proposition}\label{prop:images}
\begin{enumerate}
\item If $p=1$ and $B(u,v)=u^{\mathsf T}Dv$ with first invariant factor $d_1$, then
$\Imm B=d_1\Z$.
\item If $\min(m,n)\le2$, then $\Imm B$ is recursive, uniformly in $B$.
\end{enumerate}
\end{proposition}

Part (1) is immediate from the Smith form $\sum_ld_lu_lv_l$: every value is a
multiple of $d_1$, and $u=e_1$, $v=ce_1$ gives $d_1c$. For (2), by symmetry
($\Imm B=\Imm B^{\mathsf T}$ with $B^{\mathsf T}(v,u)=B(u,v)$) we may assume
$m\le2$. If $m=1$ then $B(x,y)=xM_1y$ and $\Imm B=M_1\Z^n$, a lattice. Let $m=2$
and $M(x)=x_1M_1+x_2M_2\in\Z^{p\times n}$, so $B(x,y)=M(x)y$ and $\Imm
B=\bigcup_{x}M(x)\Z^n$. Since $M(gx)=gM(x)$, a vector $c\ne0$ lies in $\Imm B$ if
and only if for one of the finitely many $g\ge1$ dividing all coordinates of $c$
there is a primitive $x\in\Z^2$ with $c/g\in M(x)\Z^n$. So it suffices to decide,
for given $c$, whether $c\in M(x)\Z^n$ for some primitive $x$. We use four lemmas.
For a matrix $N$ let $D_j(N)$ be the gcd of its $j\times j$ minors.

\begin{lemma}[Heger's criterion]\label{lem:heger}
For $N\in\Z^{p\times n}$ of rank $\rho$ and $c\in\Z^p$, $Ny=c$ has an integral
solution if and only if $\rank[N|c]=\rho$ and $D_\rho([N|c])=D_\rho(N)$.
\end{lemma}

\begin{proof}
Write $N=P\,\mathrm{diag}(e_1,\dots,e_\rho,0)\,Q$ with $P,Q$ unimodular, and
$c'=P^{-1}c$. Then $Ny=c$ is solvable if and only if $c'_i=0$ for $i>\rho$ and
$e_i\mid c'_i$ for $i\le\rho$. The first condition is $\rank[N|c]=\rho$. By
Cauchy--Binet, $D_\rho$ is unchanged by unimodular row and column operations, so
$D_\rho([N|c])=D_\rho([\mathrm{diag}(e,0)|c'])$. When $c'_i=0$ for $i>\rho$,
the nonzero $\rho\times\rho$ minors of the latter are $E=e_1\cdots e_\rho$ and
$\pm c'_iE/e_i$, and $\gcd(E,\{c'_iE/e_i\})=E$ if and only if $e_i\mid c'_i$ for
all $i$.
\end{proof}

\begin{lemma}\label{lem:nullst}
Let $h_1,\dots,h_N\in\Z[x_1,x_2]$ be binary forms, not all zero, with no common
factor of positive degree in $\Q[x_1,x_2]$. There is a computable $R\in\Z_{>0}$
such that $\gcd_ih_i(x)$ divides $R$ for every primitive $x\in\Z^2$; in
particular $\gcd_ih_i(x)=\gcd(R,h_1(x),\dots,h_N(x))$ depends only on $x$ modulo
$R$.
\end{lemma}

\begin{proof}
A common factor $q(t)$ of positive degree of the $h_i(t,1)$ in $\Q[t]$
homogenises to a common factor of the $h_i$, so the $h_i(t,1)$ (not all zero,
since a form vanishing on $x_2=1$ is zero) have gcd $1$, and the extended
Euclidean algorithm gives $\sum_ia_i(t)h_i(t,1)=1$. Homogenising, $\sum_i
A_ih_i=x_2^{D}$ with forms $A_i\in\Q[x_1,x_2]$; likewise $\sum_iA'_ih_i=x_1^{D'}$.
Clearing denominators, $Rx_2^D$ and $Rx_1^{D'}$ lie in $\sum_i\Z[x]h_i$, so
$\gcd_ih_i(x)$ divides $R\gcd(x_1^{D'},x_2^D)=R$ for primitive $x$.
\end{proof}

\begin{lemma}[Pell equations with congruences]\label{lem:pell}
Let $P=ax_1^2+bx_1x_2+cx_2^2\in\Z[x]$ be irreducible over $\Q$, $h\in\Z$,
$T\ge1$, $\alpha\in\Z^2$, and $E\subset\Z^2$ finite. It is decidable whether there
is a primitive $x\notin E$ with $x\equiv\alpha\pmod T$ and $P(x)=h$.
\end{lemma}

\begin{proof}
Irreducibility gives $a\ne0$ and $\Delta=b^2-4ac$ not a square; if $h=0$ there is
no solution. Put $X=2ax_1+bx_2$, $Y=x_2$, so $X^2-\Delta Y^2=4ah=:N\ne0$, and
$x_1=(X-bY)/2a$. If $\Delta<0$ then $|X|,|Y|\le2\sqrt{|ah|}$ and we enumerate.
Let $\Delta>0$ and $\phi(x)=X+Y\sqrt\Delta\in\Z[\sqrt\Delta]\subset\mathbb R$. By
Lagrange's theorem the Pell equation $u^2-\Delta v^2=1$ has a solution with
$v\ge1$; find one by search, put $\varepsilon=u+v\sqrt\Delta>1$, and let $L\ge1$
be the order of $\varepsilon$ in the finite group
$(\Z[\sqrt\Delta]/2aT)^\times$. Then $\eta=\varepsilon^L>1$ satisfies
$\eta\equiv1$ and $\eta^{-1}=\bar\eta\equiv1\pmod{2aT\Z[\sqrt\Delta]}$. If
$\phi(x)=X+Y\sqrt\Delta$ and $\eta\phi(x)=X'+Y'\sqrt\Delta$, then $X'\equiv X$
and $Y'\equiv Y\pmod{2aT}$, so $x'_2=Y'\equiv x_2$ and
$x'_1=x_1+((X'-X)-b(Y'-Y))/2a\equiv x_1\pmod T$ are integers. Thus $x\mapsto
x'=\phi^{-1}(\eta\phi(x))$ is a linear map with integral matrix, as is its
inverse (use $\bar\eta$); it lies in $GL_2(\Z)$, preserves primitivity, the
residue class modulo $T$, and the value of $P$. Given a solution $x$, choose
$k\in\Z$ with $\sqrt{|N|}\le|\eta^k\phi(x)|<\eta\sqrt{|N|}$; the conjugate then
has absolute value in $(\sqrt{|N|}/\eta,\sqrt{|N|}]$, so the corresponding
solution has $|X|\le(\eta+1)\sqrt{|N|}/2$ and $|Y|\le(\eta+1)\sqrt{|N|}/2\sqrt\Delta$.
Hence a solution in the class exists if and only if a bounded one does, and then
infinitely many do (the $\eta^k\phi(x)$ are distinct), so $E$ can be avoided.
\end{proof}

\begin{lemma}[Binary form equations]\label{lem:binary}
Let $H\in\Z[x_1,x_2]$ be a nonzero binary form, $h\in\Z\setminus\{0\}$, $T\ge1$,
$\alpha\in\Z^2$ and $E\subset\Z^2$ finite. It is decidable whether some primitive
$x\notin E$ satisfies $x\equiv\alpha\pmod T$ and $H(x)=h$.
\end{lemma}

\begin{proof}
We first record: \emph{a class $\alpha\bmod T$ contains a primitive vector if and
only if $\gcd(\alpha_1,\alpha_2,T)=1$, and then it contains infinitely many.}
Necessity is clear. Conversely, adjust $\alpha_2$ by a multiple of $T$ to make it
nonzero and let $\sigma$ be the product of the primes dividing $\alpha_2$ but not
$\alpha_1$; then $\gcd(\alpha_1+T\sigma,\alpha_2)=1$ (a prime dividing $\alpha_2$
and $\alpha_1$ does not divide $T\sigma$; one dividing $\alpha_2$ but not
$\alpha_1$ divides $\sigma$). If $x$ is primitive, choose $y$ with
$\det[x,y]=1$; the vectors $x+jTy$, $j\in\Z$, are primitive and distinct.

If $\deg H=0$ the question is $H=h$ and the record above. Otherwise factor
$H=\kappa\prod_jP_j^{e_j}$ with $\kappa\in\Z$ and pairwise non-associate
primitive irreducible $P_j\in\Z[x]$ (Gauss's lemma). Then $H(x)=h$ forces each
$P_j(x)$ to divide $h$, so it suffices to decide, for each of the finitely many
tuples $(h_j)$ of divisors of $h$ with $\kappa\prod_jh_j^{e_j}=h$, whether some
admissible $x$ has $P_j(x)=h_j$ for all $j$.

\emph{Some $P_j$ has degree $\ge3$.} By Baker's theorem \cite{Bak68}, all
integral solutions of $P_j(x)=h_j$ are bounded explicitly in terms of
$\deg P_j$, the height of $P_j$ and $|h_j|$; enumerate them.

\emph{Some $P_j$ is linear}, $P_j=\lambda_1x_1+\lambda_2x_2$ with
$\gcd(\lambda_1,\lambda_2)=1$. The solutions of $P_j(x)=h_j$ are
$x=x^*+\tau w$, $\tau\in\Z$, with $w=(-\lambda_2,\lambda_1)$. If some other
$P_i(x^*+\tau w)$ is a nonconstant polynomial in $\tau$, only finitely many $\tau$
remain, and we test them. Otherwise the conditions are $P_i(x^*)=h_i$, a linear
congruence for $\tau$ modulo $T$, and primitivity: completing $w$ to a basis
$(w,w')$ of $\Z^2$ and writing $x^*=\mu w+\nu' w'$, the vector $x^*+\tau w$ is
primitive if and only if $\gcd(\mu+\tau,\nu')=1$, a condition periodic modulo
$\nu'$ if $\nu'\ne0$ and satisfied by at most two $\tau$ if $\nu'=0$. Periodic
conditions are decided on one period, and if they hold they hold for infinitely
many $\tau$, so $E$ can be avoided.

\emph{All $P_j$ are irreducible quadratic.} If there are two, then
$h_2P_1-h_1P_2$ is a nonzero form (as $P_1,P_2$ are not proportional) of degree
$2$ vanishing at $x$, so $x$ lies on one of at most two rational lines through
$0$; on such a line $x=\tau w$ we need $\tau^2P_1(w)=h_1$, finitely many $\tau$.
If there is one, apply Lemma~\ref{lem:pell}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:images}(2)]
We decide whether $c\in M(x)\Z^n$ for some primitive $x$. Let $\rho$ be the rank
of $M$ over $\Q(x_1,x_2)$; if $\rho=0$ then $M=0$ and the answer is $c=0$. The
$\rho\times\rho$ minors $f_1,\dots,f_N$ of $M(x)$ are forms of degree $\rho$, not
all zero. A primitive $x$ is \emph{exceptional} if all $f_i(x)=0$, i.e.\
$\rank M(x)<\rho$; exceptional $x$ lie on the rational lines through $0$ along
which a fixed nonzero $f_i$ vanishes, so they form a computable finite set $E$,
and we test each of them by integer linear algebra. For $x\notin E$ we use
Lemma~\ref{lem:heger} with $N=M(x)$.

The $(\rho+1)\times(\rho+1)$ minors of $[M(x)|c]$ that use the column $c$ are
forms of degree $\rho$ (the others vanish identically). If one of them is a
nonzero form, the rank condition holds only for $x$ on finitely many computable
lines, and only finitely many primitive $x$ remain, which we test. Otherwise the
rank condition holds for all $x\notin E$. Let $g_1,\dots,g_K$ be the
$\rho\times\rho$ minors of $[M(x)|c]$ that use the column $c$. By
Lemma~\ref{lem:heger}, for $x\notin E$,
\[
c\in M(x)\Z^n\iff\gcd_if_i(x)\ \text{divides}\ g_k(x)\ \text{for all }k.
\]
Let $G\in\Z[x]$ be a primitive gcd of all the $f_i,g_k$ in $\Q[x]$, so
$f_i=Gf'_i$ and $g_k=Gg'_k$ in $\Z[x]$ (Gauss's lemma); let $H$ be a primitive
gcd of the $f'_i$, with $f'_i=Hf''_i$. The $f''_i$ have no common factor of
positive degree, nor do $H,g'_1,\dots,g'_K$ (a common factor would divide all
$f'_i$ and $g'_k$). Let $R_1,R_2$ be given by Lemma~\ref{lem:nullst} for these two
families and $\delta(x)=\gcd_if''_i(x)$, a divisor of $R_1$ depending only on
$x\bmod R_1$. For $x\notin E$ we have $G(x)H(x)\ne0$, and the condition becomes
$H(x)\delta(x)\mid g'_k(x)$ for all $k$. It implies that $H(x)$ divides
$\gcd(H(x),g'_1(x),\dots,g'_K(x))$, hence $R_2$. Given $H(x)=\eta$ with
$\eta\mid R_2$, the condition $\eta\delta(x)\mid g'_k(x)$ depends only on $x$
modulo $T=R_1R_2$, since $\eta\delta(x)\mid\eta R_1$. Hence $c\in M(x)\Z^n$ for
some primitive $x\notin E$ if and only if there are a divisor $\eta\ne0$ of $R_2$
and a class $\alpha\bmod T$ satisfying the (computable) divisibility condition,
and a primitive $x\notin E$ with $x\equiv\alpha\pmod T$ and $H(x)=\eta$. The last
question is decidable by Lemma~\ref{lem:binary}.
\end{proof}

\subsubsection{Bilinear forms}

Let $p=1$ and let $D\in\Z^{m\times n}$ have Smith form
\[
 \mathrm{diag}(d_1,\dots,d_k,0),\qquad d_1\mid\dots\mid d_k,\qquad k=\rank D\ge1.
\] For
$X\in\Z^{r\times r}$ let $e_1(X)\mid e_2(X)\mid\cdots\mid e_r(X)$ be its
invariant factors ($e_j=0$ beyond the rank). For a prime $\ell$ write
$\delta_j=v_\ell(d_j)$ and $\varepsilon_j=v_\ell(e_j(X))\in\Z_{\ge0}\cup\{\infty\}$.

\begin{lemma}[Realisable Gram matrices]\label{lem:gram}
\[
S_r(D)=\{X\in\Z^{r\times r}:\ \rank X\le k\text{ and }d_j\mid e_j(X)\text{ for
all }j\le\min(r,k)\}.
\]
If $r\le k$, membership of $X$ in $S_r(D)$ depends only on
$X$ modulo $d_k$.
\end{lemma}

\begin{proof}
After Smith reduction of $D$, $S_r(D)=\{A\,\mathrm{diag}(d_1,\dots,d_k)B^{\mathsf
T}: A,B\in\Z^{r\times k}\}$, since $U^{\mathsf T}$ times a unimodular matrix
ranges over all of $\Z^{r\times m}$.

($\supseteq$) Write $X=P\,\mathrm{diag}(e_1,\dots,e_r)Q$ with $P,Q$ unimodular
and $e_j=0$ for $j>\rank X$. Let $A\in\Z^{r\times k}$ have the first $\min(r,k)$
columns of $P$ and zeros elsewhere, and let $B^{\mathsf T}\in\Z^{k\times r}$ have
$j$-th row $(e_j/d_j)$ times the $j$-th row of $Q$ for $j\le\min(r,k)$ and zero
rows otherwise. Then $A\,\mathrm{diag}(d)B^{\mathsf T}=\sum_{j\le\min(r,k)}e_j
P_{\ast j}Q_{j\ast}=X$, because $e_j=0$ for $j>\rank X$ and $\rank
X\le\min(r,k)$.

($\subseteq$) For a finite abelian $\ell$-group $M\cong\bigoplus_i\Z/\ell^{\lambda_i}$
and $s\ge1$ let $n_s(M)=\#\{i: \lambda_i\ge s\}$. Then
$n_s(M)=\dim_{\F_\ell}\ell^{s-1}M/\ell^sM=\dim_{\F_\ell}(\ell^{s-1}M)[\ell]$. The
first expression shows $n_s(Q)\le n_s(M)$ for a quotient $Q$ of $M$, the second
shows $n_s(N)\le n_s(M)$ for a subgroup $N$. Let $X=A\,\mathrm{diag}(d)B^{\mathsf
T}$ and $t\ge1$. The image of $X$ modulo $\ell^t$ is a subgroup of the image under
$A$ of $M_0=\mathrm{diag}(d)(\Z/\ell^t)^k\cong\bigoplus_{j\le k}\Z/\ell^{(t-\delta_j)^+}$,
and is isomorphic to $\bigoplus_{i\le r}\Z/\ell^{(t-\varepsilon_i)^+}$ by the
Smith form of $X$. Hence
\[
\#\{i\le r: \ t-\varepsilon_i\ge s\}\le\#\{j\le k: \ t-\delta_j\ge s\}\qquad(s,t\ge1).
\]
If $\varepsilon_i<\delta_i$ for some $i\le\min(r,k)$, take $t>\delta_k$ and
$s=t-\varepsilon_i$: the left side is at least $i$ and the right side at most
$i-1$, since $\delta_j\ge\delta_i>\varepsilon_i$ for $j\ge i$. If $e_{k+1}(X)\ne0$,
take $t>\max(\varepsilon_{k+1},\delta_k)$ and $s=t-\varepsilon_{k+1}$: the left
side is at least $k+1$. So $d_j\mid e_j(X)$ and $\rank X\le k$.

For the last assertion, let $r\le k$, so the rank condition is vacuous, and fix
$\ell\mid d_k$ with $t=v_\ell(d_k)$. For $i\le r$ we have $\delta_i\le t$, so
$\varepsilon_i\ge\delta_i$ if and only if $\min(\varepsilon_i,t)\ge\delta_i$, and
the numbers $\min(\varepsilon_i,t)$ are determined by the isomorphism type of the
image of $X$ modulo $\ell^t$, which depends only on $X$ modulo $\ell^t$. Primes
$\ell\nmid d_k$ impose no condition.
\end{proof}

In particular $S_r(I_k)=\{X: \rank X\le k\}$.

\begin{proposition}\label{prop:formbounds}
Let $p=1$ and $k=\rank B$.
\begin{enumerate}
\item $\rho(B)\ge k+1$.
\item If at least $s\ge1$ invariant factors of $B$ equal $d_1$, then
$\rho(B)\le\rho_s+k-s$. In particular $\rho(B)\le\rho_1+k-1$.
\item $\rho_{k+1}\le\rho_k+1$ for all $k\ge1$.
\end{enumerate}
\end{proposition}

\begin{proof}
We may take $B(u,v)=u^{\mathsf T}Dv$ with $D$ as above.

(1) For $r\le k$, by Lemma~\ref{lem:gram} an instance asks whether an affine
lattice $X_0+\Lambda\subseteq\Z^{r\times r}$ (computed from the rows by integer
linear algebra; possibly empty) meets a union of residue classes modulo $d_k$
that is decidable class by class. This holds if and only if one of the finitely
many classes of $X_0+\Lambda$ modulo $d_k$ is in $S_r(D)$.

(2) Since $S_r(D)=d_1S_r(D/d_1)$, an instance with right-hand sides $c_q$ is
solvable for $D$ if and only if $d_1\mid c_q$ for all $q$ and the instance with
right-hand sides $c_q/d_1$ is solvable for $D/d_1$; so we may assume $d_1=\dots=
d_s=1$. Given an instance of $\QBLIN_r(I_s)$ with rows on $Z\in\Z^{r\times r}$,
form the instance of $\QBLIN_{r+k-s}(D)$ on
$Y=\begin{pmatrix}Z&\ast\\\ast&\ast\end{pmatrix}$ with the same rows on the top
left block and the rows forcing the off-diagonal blocks to be $0$ and the bottom
right block to be $d_kI_{k-s}$. We claim $Y\in S(D)$ if and only if $\rank Z\le
s$, i.e.\ $Z\in S(I_s)$. Indeed $\rank Y=\rank Z+k-s$, which gives necessity.
Conversely, if $\rank Z\le s$, then at every prime $\ell$ the valuations of the
invariant factors of the block-diagonal $Y$ are the sorted union of those of $Z$
(at most $s$ finite) and $k-s$ copies of $\delta_k$, so at most $s$ of them are
below $\delta_k$; as $\delta_1=\dots=\delta_s=0$ and $\delta_j\le\delta_k$, the
$j$-th smallest is at least $\delta_j$ for all $j\le k$, and
Lemma~\ref{lem:gram} gives $Y\in S(D)$. Taking $r=\rho_s$ yields an undecidable
restriction of $\QBLIN_{\rho_s+k-s}(B)$.

(3) Map rows on $Z\in\Z^{r\times r}$ to the same rows on the top left block of
$Y\in\Z^{(r+1)\times(r+1)}$ together with rows forcing
$Y=\mathrm{diag}(Z,1)$; then $\rank Y\le k+1$ if and only if $\rank Z\le k$.
\end{proof}

\begin{proposition}[Exactness for large rank]\label{prop:det}
There is an integer $k_0$ such that every scalar-valued bilinear form $B$
of rank $k\ge k_0$ satisfies $\rho(B)=k+1$.
\end{proposition}

\begin{proof}
Take the fixed polynomial $P(t,z)$ and $\Sigma^0_1$-complete set
$\mathcal K$ from Lemma~\ref{lem:qdiff}. For each nonconstant monomial
$\gamma z_{i_1}\cdots z_{i_e}$, where the variables include $z_0=t$,
make a path from a common source to a common sink through $e$ private
internal vertices. Give its first edge weight $\gamma$ and the
remaining edges weights $z_{i_1},\ldots,z_{i_e}$. Add a direct edge
whose weight is the constant term of $P$. The path sum is then $P$,
and every edge leaving the source has constant weight. Let $k_0$ be
the number of internal vertices. For $k\ge k_0$, add isolated
internal vertices to obtain exactly $k$, and order them so that
edges among internal vertices only go forward.

Write $A$ for the weighted adjacency matrix on the internal vertices,
$u$ for the row of weights from the source to them, $v$ for the column
of weights from them to the sink, and $w$ for the direct weight.
Here $u$ and $w$ are constant. Put $T=I-A$, which is unit upper
triangular. The unscaled matrix
\[
 M(t,z)=\begin{pmatrix}T&-v\\-u&-w\end{pmatrix}
\]
has determinant $-w-uT^{-1}v=-P(t,z)$, since $T^{-1}$ is the finite
path expansion on the internal vertices.

Let $D=\operatorname{diag}(d_1,\ldots,d_k)$ be the nonzero Smith block
of $B$, with all $d_i>0$ and $d_i\mid d_{i+1}$. On a Gram matrix $Y$
of size $k+1$, impose the affine row conditions expressing the
constant entries of $\operatorname{diag}(d_1,\ldots,d_k,d_k)M$,
including its constant last row. Every variable entry lies in a
row $i\le k$ and a column $j>i$. Link occurrences of the same
variable in rows $i,i'$ by the linear equation
$d_{i'}Y_{ij}=d_iY_{i'j'}$, and set a slot for $z_0$ in row $i$ to
$-d_i t$. These are ordinary $\QBLIN_{k+1}(B)$ rows.

Suppose the resulting instance has a solution. Its Gram matrix has
rank at most $k$, and by Lemma~\ref{lem:gram} its first $k$ Smith
invariant factors are divisible by $d_1,\ldots,d_k$, respectively.
The upper left $k\times k$ block is upper triangular with diagonal
$d_1,\ldots,d_k$, so the rank is exactly $k$. For $i\le k$ and any
$j>i$, take the minor on rows $1,\ldots,i$ and columns
$1,\ldots,i-1,j$. Its determinant is
$(d_1\cdots d_{i-1})Y_{ij}$ because row $i$ vanishes in the first
$i-1$ columns. The $i$-th determinantal divisor is divisible by
$d_1\cdots d_i$, so $d_i\mid Y_{ij}$. Thus each variable slot
$-Y_{ij}/d_i$ is an integer, the linking conditions give a consistent
assignment $z$, and $Y=\operatorname{diag}(d_1,\ldots,d_k,d_k)M(t,z)$.
The rank condition forces $P(t,z)=0$.

Conversely, given $P(t,z)=0$, take this scaled matrix $Y$. Its first
$k$ rows are $D[T\mid -v]$ and its last row is $-d_k[u\mid w]$.
Since $T^{-1}$ has integer entries and every $d_i$ divides $d_k$,
the row $R=-d_k uT^{-1}D^{-1}$ is integral. The vanishing determinant
means that the last row is a linear combination of the first $k$ rows,
and its first $k$ entries show that the coefficient row is precisely
$R$. Hence
\[
 Y=\begin{pmatrix}I_k\\R\end{pmatrix}D[T\mid -v],
\]
which realizes $Y$ as the Gram matrix of $k+1$ left and $k+1$ right
vectors. The rows are therefore solvable exactly for $t\in\mathcal K$.
This gives $\rho(B)\le k+1$, and Proposition~\ref{prop:formbounds}(1)
gives the reverse inequality.
\end{proof}

The threshold $k_0$ is explicit once the universal polynomial is fixed.
In particular $\rho(I_k)=k+1$ for $k\ge k_0$ and
$\rho(J_g)=2g+1$ for the standard symplectic form when $2g\ge k_0$.

\begin{proposition}\label{prop:two-pair}
The problem $\QBLIN_2(I_1)$ is decidable. In particular $\rho_1\ge3$,
and $\rho(B)\ge3$ for scalar-valued $B$ of rank one.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:gram}, the admissible Gram matrices are the singular
integer $2\times2$ matrices. The input rows give either an empty affine
set of integer solutions or a computable parametrization of it by an
affine lattice. Substitute this parametrization into the determinant.
The resulting single polynomial equation has degree at most two,
so its integer solvability is decidable by the algorithms for quadratic
equations \cite{Sie72,GS04}. By Smith reduction and division of all
right-hand sides by the first invariant factor, the same conclusion
holds for every rank-one scalar-valued $B$.
\end{proof}

\subsubsection{Rows}

For $\beta\colon\Z^a\times\Z^b\to\Z^s$ and $N\ge1$ let
$\beta^{\oplus N}((x_i)_i,(y_i)_i)=\sum_{i\le N}\beta(x_i,y_i)$.

\begin{theorem}\label{thm:R}
Let $\beta\colon\Z^a\times\Z^b\to\Z^s$ be bilinear and $L=\spn_\Z\Imm\beta$, of
rank $s'$. There exist $x_1,\dots,x_{s'}\in\Z^a$ with
\[
L=\sum_{j=1}^{s'}\beta(x_j,\Z^b).
\]
In particular $\Imm\beta^{\oplus s'}=L$, with the empty sum understood as
$\{0\}$.
\end{theorem}

\begin{proof}
Work in a lattice basis of $L$. If $s'=0$ there is nothing to prove.
For $s'>0$, form the integer linear map sending $x$ to the list of all
entries of the matrix of $\beta(x,\cdot)$ in the chosen basis of $L$ and
the standard basis of $\Z^b$. Its matrix has first Smith invariant factor
$1$. Indeed its entries are precisely the coordinates of the vectors
$\beta(e_i,f_j)$, which generate $L$. The Smith form therefore gives $x_1$
for which this list of entries is primitive. Applying Smith form again,
now to the matrix of $\beta(x_1,\cdot)$ itself, gives $y_1$ for which
$c=\beta(x_1,y_1)$ is primitive in $L$.

Apply induction to the composite of $\beta$ with $L\to L/\Z c$, whose
values span this free lattice of rank $s'-1$. It gives $x_2,\dots,x_{s'}$
whose images span the quotient as a sum of the corresponding one-sided
lattices. Since $\Z c\subseteq\beta(x_1,\Z^b)$, the asserted equality
follows. Each $\beta(x_j,\Z^b)$ is a subgroup, so every element of the
sum uses a single value from each summand.
\end{proof}

The estimate can be sharp already when $s'=2$. For
\[
 \beta((a,b),(c,d))=(ac+bd,\,2ad-2bc+bd),
\]
the values span $\Z^2$, but $(0,1)$ is not a value. If $(a,b)\ne(0,0)$,
write $(a,b)=g(A,B)$ with $g>0$ and $(A,B)$ primitive. The first
coordinate is zero only when $(c,d)=\ell(-B,A)$ for an integer $\ell$.
The second coordinate is then $g\ell(2A^2+AB+2B^2)$, whose absolute
value is either zero or at least two.

\begin{corollary}\label{cor:rows}
Let $p=1$ with invariant factors $d_1,\dots,d_k$. If some value $d$ occurs at
least $s$ times among them, then the restriction of $\QBLIN(B)$ to $s$ rows is
decidable. In particular the restriction of $\QBLIN(I_k)$ to $s$ rows is decidable
when $k\ge s$, and the least number of rows making $\QBLIN(I_k)$ undecidable is at
least $k+1$.
\end{corollary}

\begin{proof}
Take $B(u,v)=\sum_ld_lu_lv_l$. An $s$-row instance with $r$ pairs asks whether
$c\in\Imm\beta_a$, where $\beta_a(u,v)=(\sum_{i,j}a^{(q)}_{ij}B(u_i,v_j))_q$.
Writing $x^{(l)}=(u_{il})_i$, $y^{(l)}=(v_{jl})_j\in\Z^r$ and
$\gamma(x,y)=(\sum_{i,j}a^{(q)}_{ij}x_iy_j)_q$, we get
$\beta_a(u,v)=\sum_ld_l\gamma(x^{(l)},y^{(l)})$ with the $x^{(l)},y^{(l)}$
independent and arbitrary, so $\Imm\beta_a=\sum_ld_l\Imm\gamma$. Let
$L=\spn\Imm\gamma$, of rank at most $s$. By Theorem~\ref{thm:R} the $s$ copies
with value $d$ contribute $dL$, so $\Imm\beta_a=dL+\sum_{l\in J}d_l\Imm\gamma$,
where $J$ indexes the remaining factors. Thus $c\in\Imm\beta_a$ if and only if
$c\in L$ and $c\bmod dL$ lies in $\sum_{l\in J}d_l(\Imm\gamma\bmod dL)$. Since
$\gamma(x,y)\bmod dL$ depends only on $x,y$ modulo $d$, this finite set is
computable. For $I_k$ all $d_l=1$, and $\Imm\beta_a=L$ is a lattice spanned by
the vectors $(a^{(q)}_{ij})_q$.
\end{proof}

\subsubsection{The one-parameter theorem and the sums-of-cubes reductions}

\begin{theorem}[Theorem~\ref{thm:D}(1)]\label{thm:oneparam}
For every nonzero $B$ there are $r_B$, $s_B$, $a^{(q)}_{ij}$, $c^0_q$, $c^1_q$ as
in Theorem~\ref{thm:D}(1). One can take $r_B=(V+1)\max(\bar m,\bar n)$, where
$V$ is the number of variables of a fixed gate system over $\cZ(B)$, and
$c^1_q\in\{0\}\cup\{\bar B(\bar e_i,\bar f_j)\}$.
\end{theorem}

\begin{proof}
Let $\mathcal K=\{t: \exists z\ P(t,z)=0\}$ be $\Sigma^0_1$-complete and let $F$ be a
residue field of $\cZ(B)_\Q$. By \cite[Theorem~1.2]{KP} (or by
Proposition~\ref{prop:MRDP} if $F=\Q$, or Corollary~\ref{cor:classical} if
it applies), $\Z=\{x\in\cO_F: \exists y\ D(x,y)=0\}$, where by the proof of
Proposition~\ref{prop:residue} we may take $D$ to be a system with integer
coefficients. Let $\Gamma_t$ be the gate
system over $\cO_F$ expressing $P(z_0,z)=0$, $D(z_i,y_i)=0$ for every $i$, and
$z_0=t$; all gates except $z_0=t$ are independent of $t$, and $\Gamma_t$ is
solvable if and only if $t\in\mathcal K$. Apply Lemma~\ref{lem:interp}: all of
$\Gamma_t^\sharp$ is fixed except one gate $w=t\cdot1$. Convert the fixed
polynomial equations to gates and compile with (F3): the gate $w=t\cdot1$ yields
the rows $\bar B(x_{w,i},b_j)=t\,\bar B(\bar e_i,\bar f_j)$ and all other rows
are fixed. By (F1) the same instance serves for $B$. Pad left and right unknowns
to the same number.
\end{proof}

\begin{proposition}[Theorem~\ref{thm:D}(5)]\label{prop:barrier}
\begin{enumerate}
\item There is a bilinear map $\beta_3\colon\Z^5\times\Z^4\to\Z^6$ for which
$(1,0,0,0,0,\kappa)\in\Imm\beta_3$ if and only if $\kappa$ is a sum of
three integer cubes. This is also a five-pair instance of $\QBLIN(I_1)$.
\item There is a $5\times5$ matrix of affine-linear forms in $u,v,w,\kappa$
whose determinant is $\kappa-(u-v-w)^3-v^3-w^3$. Consequently, for every
$k\ge4$, deciding $\QBLIN_{k+1}(I_k)$ decides sums of three cubes.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $S=v+w$ and $f(u,v,w)=(u-v-w)^3+v^3+w^3$. Expanding gives
\[
 f=u^3-3u^2S+3uS^2-3vwS
   =u(u^2-3uS+3S^2)+w(-3vS).
\]
The transformation $(u,v,w)\mapsto(u-v-w,v,w)$ is unimodular over $\Z$.

For (1), index the inputs by $0,\ldots,4$ and $0,\ldots,3$.
Define the six coordinates of $\beta_3$ by
\[
\begin{pmatrix}
 x_0y_0\\
 x_1y_0-x_0y_1\\
 (x_2+x_3)y_0-x_0y_2\\
 x_4y_0-\bigl(x_1y_1-3x_1y_2+3(x_2+x_3)y_2\bigr)\\
 x_0y_3+3x_2y_2\\
 x_4y_1+x_3y_3
\end{pmatrix}.
\]
The first row forces $x_0=y_0=\epsilon\in\{1,-1\}$. Set
$(u,v,w)=(x_1,x_2,x_3)$; the next two rows give $y_1=u$, $y_2=S$.
The two auxiliary rows give $x_4=\epsilon(u^2-3uS+3S^2)$ and
$y_3=-3\epsilon vS$. The last row is $\epsilon f(u,v,w)=\kappa$.
Because $f$ is homogeneous of degree three, this is equivalent to
$\kappa$ being a sum of three cubes. The converse uses $\epsilon=1$.

For (2), use
\[
 M(u,v,w;\kappa)=
 \begin{pmatrix}
 -u&-w&0&0&\kappa\\
 1&0&-(u-3S)&-3S&0\\
 0&1&-3S&3S&0\\
 0&0&1&0&-u\\
 0&0&0&1&-v
 \end{pmatrix}.
\]
Put $C=\left(\begin{smallmatrix}u-3S&3S\\3S&-3S\end{smallmatrix}\right)$.
The bottom four rows have unit upper triangular left block. Adding
$u$ times row two and $w$ times row three to row one, then using rows
four and five to clear entries three and four of row one, leaves its
last entry equal to $\kappa-(u,w)C(u,v)^{\mathsf T}=\kappa-f$.
Expansion along row one gives $\det M=\kappa-f$ with positive cofactor
sign. In an instance of $\QBLIN_5(I_4)$ the entries $M_{11},M_{12},M_{55}$
carry the free variables $-u,-w,-v$. All other entries are prescribed
affine-linear functions of these three entries and the input $\kappa$,
so ordinary rows enforce the displayed affine matrix family.
By Lemma~\ref{lem:gram} the matrix is realizable precisely when it is
singular. For $k>4$ use $\operatorname{diag}(M,I_{k-4})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Part (1) follows from Theorem~\ref{thm:oneparam}. For (2), the first assertion is
Lemma~\ref{lem:basic}(1), the existence statement is Lemma~\ref{lem:qdiff}, the
last is Proposition~\ref{prop:images}. (3) is Propositions~\ref{prop:formbounds}
and~\ref{prop:det}, with the rank-one lower bound from
Proposition~\ref{prop:two-pair} and $\rho_1<\infty$ from Lemma~\ref{lem:qdiff}. (4) is
Corollary~\ref{cor:rows} together with (1). (5) is
Proposition~\ref{prop:barrier}, with Proposition~\ref{prop:formbounds}(3) for
$k>4$ (or directly the block-diagonal matrix).
\end{proof}

\begin{remark}[What remains open]\label{rem:sketches}
The following are not proved here.
\begin{enumerate}
\item Whether every image of a bilinear map with $p=2$ is recursive; by
Lemma~\ref{lem:basic}(3) this is the decidability of two-row $\QBLIN(I_1)$, and
it is a related two-coordinate case beyond the rank-one commutator
theorem of Duchin, Liang and Shapiro \cite{DLS}.
\item The exact value of $\rho_1$ and the small-rank values of $\rho_k$
below the range of Proposition~\ref{prop:det}. Proposition~\ref{prop:two-pair}
gives $\rho_1\ge3$, while a proof of $\rho_1\ge6$ would give an algorithm
for sums of three cubes by Proposition~\ref{prop:barrier}.
\item For $B_K$ the image is $\cO_K$, so $\rho(B_K)\ge2$; whether $\rho(B_K)\ge3$
depends on the decidability of single quadratic equations over $\cO_K$ with an
additional class-group condition, which we have not checked.
\end{enumerate}
\end{remark}

\section{Simply connected targets: Theorem E}\label{top:sec}

Let $Y$ be a finite simplicial complex. An instance of the \emph{extension
problem} $\EXT(Y)$ is a triple $(X,A,f)$, where $X$ is a finite simplicial
complex, $A\subseteq X$ a subcomplex and $f\colon A\to Y$ a simplicial map; it
is a yes-instance if $f$ extends to a continuous map $X\to Y$. For a fixed
finite complex $A_0$ and a fixed simplicial map $f_0\colon A_0\to Y$ we write
$\EXT(Y;A_0,f_0)$ for the set of finite complexes $X\supseteq A_0$ (given
together with the inclusion) to which $f_0$ extends. The \emph{cohomological
dimension} $\cd(X,A)$ of a pair is the least $c$ such that $H^k(X,A;\pi)=0$
for all $k>c$ and all abelian groups $\pi$. By the universal coefficient
theorem, $H^k(X,A;\pi)=0$ for all $\pi$ if and only if $H_k(X,A;\Z)=0$ and
$H_{k-1}(X,A;\Z)$ is free, so $\cd(X,A)$ is computable from a finite pair, and
$\cd(X,A)\le\dim X$.

Throughout this section $Y$ is a \emph{simply connected} finite simplicial
complex. We prove that the decidability threshold of $\EXT(Y)$ is exactly one
more than the first degree in which the minimal model of $Y$ has a nonzero
differential, and that hardness at the threshold is attained with a fixed pair
$(A_Y,f_Y)$ (Theorem~\ref{top:thm:E}). The decidable half is Manin's
\cite[Theorem~A]{Man23}. The hard half is a version of
\cite[Theorem~8.1]{Man23}, made self-contained and uniform
(Lemma~\ref{top:lem:uniform} and Proposition~\ref{top:prop:R0}), combined with
Theorem~A.

\subsection{Rational homotopy}\label{top:ssec:RHT}

Let $(\Lambda V,\partial)$ be the minimal Sullivan model of $Y$
\cite{Sul77,FHT}. Since $Y$ is simply connected of finite type,
$V=\bigoplus_{k\ge2}V^k$ with $V^k\cong\Hom(\pi_k(Y),\Q)$; for $\eta\in V^k$ and
$w\in\pi_k(Y)$ we write $\langle\eta,w\rangle=\eta(w\otimes1)$. We write $Y_k$
for the Postnikov sections of $Y$ and $(\cdot)_{(0)}$ for rationalisation.
Since $\partial$ is decomposable and generators have degree at least $2$, a
decomposable element of degree $k$ involves only generators of degree at most
$k-2$. Put
\[
d_0(Y)=\min\{n: \partial|_{V^n}\neq0\}\in\{3,4,\dots\}\cup\{\infty\}.
\]
We say that $Y$ is a \emph{rational H-space through degree $n$} if some map
from $Y$ to a product of Eilenberg--MacLane spaces induces isomorphisms on
$\pi_k\otimes\Q$ for $k\le n$.

\begin{lemma}\label{top:lem:R1}
For $n\ge2$ the following are equivalent:
\textup{(a)} $\partial=0$ on $V^{\le n}$;
\textup{(b)} $Y_{n(0)}$ is a product of rational Eilenberg--MacLane spaces;
\textup{(c)} $Y$ is a rational H-space through degree $n$.
Moreover $\partial=0$ on $V^2$, so $d_0(Y)\ge3$, and $Y$ is a rational H-space
through degree $n$ if and only if $n<d_0(Y)$.
\end{lemma}

\begin{proof}
(a)$\Rightarrow$(b): the minimal model of $Y_{n(0)}$ is $\Lambda V^{\le n}$, here
with zero differential, and a simply connected rational space with such a
model is a product of rational Eilenberg--MacLane spaces.
(b)$\Rightarrow$(c): compose $Y\to Y_{n(0)}$ with the equivalence.
(c)$\Rightarrow$(a): the map is modelled by a morphism
$\varphi\colon(\Lambda W,0)\to(\Lambda V,\partial)$ whose linear part is onto
$V^{\le n}$. Induct on $k\le n$, assuming $\partial=0$ on $V^{<k}$: for
$v\in V^k$ choose $w$ with $\varphi(w)=v+\delta$, $\delta$ decomposable; then
$\delta\in\Lambda V^{\le k-2}$, so $\partial\delta=0$ and
$\partial v=\varphi(0)-\partial\delta=0$. Finally $\partial V^2$ lies in the
decomposables of degree $3$, of which there are none.
\end{proof}

A simply connected rational H-space of finite type is a product of rational
Eilenberg--MacLane spaces \cite{MM}, \cite[\S12]{FHT}; we call $Y$ a
\emph{rational H-space} if $d_0(Y)=\infty$.

\begin{fact}[{$k$-invariants \cite[\S\S2, 8, 10]{Sul77}, \cite[\S\S12.2--12.3]{GM}}]\label{top:fact:k}
Let $d=d_0(Y)<\infty$ and $\Pi=\pi_d(Y)\otimes\Q$, so that $V^d=\Hom(\Pi,\Q)$.
\begin{enumerate}
\item[(1)] $Y_{d-1(0)}\simeq\prod_{k<d}K(\pi_k(Y)\otimes\Q,k)$ and
$H^*(Y_{d-1(0)};\Q)=\Lambda V^{<d}$, where $x\in V^k$ is the fundamental class
of the factor $K(\pi_k(Y)\otimes\Q,k)$ composed with $x$. Consequently, for
every map $g\colon S^k\to Y$ with $k<d$ and every $x\in V^k$,
\begin{equation}\label{top:eq:sphere}
(\rho_{d-1}\circ g)^*x=\langle x,[g]\rangle\,s_k ,
\end{equation}
where $\rho_{d-1}\colon Y\to Y_{d-1(0)}$ is the canonical map and $s_k\in
H^k(S^k;\Q)$ the generator; decomposable classes pull back to $0$ on a sphere.
\item[(2)] $Y_{d(0)}\to Y_{d-1(0)}$ is a principal fibration with fibre
$K(\Pi,d)$, the homotopy fibre of its $k$-invariant
$k_d\colon Y_{d-1(0)}\to K(\Pi,d+1)$, and under
$H^{d+1}(Y_{d-1(0)};\Pi)=\Hom(V^d,(\Lambda V^{<d})^{d+1})$ the class $k_d$ is
$\eta\mapsto\partial\eta$, up to a universal sign.
\end{enumerate}
\end{fact}

Indeed the rational Postnikov extension is principal. In the path
fibration of $K(\Pi,d+1)$ a fundamental class $u$ in degree $d+1$
is the differential of a fibre generator of degree $d$ in the relative
model. Pulling that model back along $k_d$ replaces $u$ by $k_d^*u$.
On evaluating against $\eta\in\Pi^*$ one obtains the differential
$\partial\eta$, with the sign fixed by the transgression convention
\cite[\S\S12.2--12.3]{GM}. Part~(1) is
Lemma~\ref{top:lem:R1}(b) together with the naturality of the identification
$V^k\cong\Hom(\pi_k(Y),\Q)$.

\begin{proposition}\label{top:prop:classif}
The following are equivalent: \textup{(i)} $Y$ is a rational H-space;
\textup{(ii)} $H^*(Y;\Q)$ is an exterior algebra on odd-degree generators.
Condition \textup{(ii)} and the number $d_0(Y)$ can be computed from $Y$.
\end{proposition}

\begin{proof}
(i)$\Rightarrow$(ii): $H^*(Y;\Q)$ is then a finite-dimensional connected
graded-commutative Hopf algebra, hence exterior on odd generators by Hopf's
theorem \cite{Hopf}. (ii)$\Rightarrow$(i): lift a basis $W$ of the
indecomposables of $H^*(Y;\Q)$ to cocycles in the algebra of polynomial forms
$A_{PL}(Y)$; odd elements square to zero, so this defines a
quasi-isomorphism $(\Lambda W,0)\to A_{PL}(Y)$, which is therefore the minimal
model, and $\partial=0$. For the algorithm, compute $H^*(Y;\Q)$ with cup
products, compute the indecomposables $Q=H^+/(H^+)^2$, and check that all
degrees of $Q$ are odd and that $\dim\Lambda Q=\dim H^*(Y;\Q)$; since
$\Lambda Q\to H^*(Y;\Q)$ is onto, equality of dimensions means it is an
isomorphism. If $Y$ is not a rational H-space, $d_0(Y)$ is the least $n\ge2$
for which $Y$ is not a rational H-space through degree $n$
(Lemma~\ref{top:lem:R1}), and this property is decidable for each $n$ by part~(1)
of the second assertion of \cite[Theorem~A]{Man23} (quoted below as
Theorem~\ref{top:thm:Manin}(ii)); search $n=2,3,\dots$.
\end{proof}

\begin{proposition}[The first cohomology relation]\label{top:prop:firstrelation}
Let $H=H^*(Y;\Q)$, $H^+=\bigoplus_{i>0}H^i$, and
$W=H^+/(H^+)^2$. Choose homogeneous representatives for a basis of $W$.
They define a surjection $p\colon\Lambda W\to H$, where $\Lambda$ denotes
the free graded-commutative algebra (polynomial in even degrees and
exterior in odd degrees). Write $r=\inf\{j:(\ker p)^j\ne0\}$, with
$\inf\varnothing=\infty$. Then
\[
                         r=d_0(Y)+1 .
\]
In particular $r$ is independent of the representatives. If
$N=\max\{i:H^i\ne0\}$ and $r$ is finite, then $r\le 2N$.
The bound is attained by every even-dimensional sphere.
\end{proposition}
\begin{proof}
Surjectivity follows by induction on degree. Thus $r$ is the first
degree in which $\dim(\Lambda W)^j>\dim H^j$, a criterion independent of
the chosen lifts. Suppose first that $d=d_0(Y)$ is finite. In the minimal
model all generators below degree $d$ are closed, and there are no
boundaries through degree $d$. In degrees below $d$, take the generators
themselves as representatives of $W$. In degree $d$, take a basis of
$\ker(\partial:V^d\to(\Lambda V)^{d+1})$: every decomposable in degree
$d$ already belongs to the algebra on the lower generators. These choices
exhibit no relation through degree $d$. In degree $d+1$, each nonzero
element of $\partial V^d$ is a nonzero polynomial in the generators of
degree at most $d-1$ (here $V^1=0$). Its cohomology class is zero, so it
gives a relation. If $d_0=\infty$, the minimal model has zero differential
and its cohomology is free.

Finally, each generator of $\Lambda W$ has degree at most $N$. If a
nonzero monomial has degree above $N$, take a shortest initial subproduct
of degree above $N$. Its degree is at most $2N$, and it maps to zero.
If there is no such monomial, every relation already lies in degrees
at most $N$. For $S^{2k}$ the first relation is $x^2=0$ in degree $4k$.
\end{proof}

The proposition gives a finite calculation from the cup-product table.
Compute $q_i=\dim W^i$ by linear algebra on products of positive-degree
classes, and compare the coefficients through $2N$ in
\[
  \prod_{i\ {\rm odd}}(1+z^i)^{q_i}
  \prod_{i\ {\rm even}}(1-z^i)^{-q_i}
  \quad\text{and}\quad \sum_i (\dim H^i)z^i.
\]
The first discrepancy gives $r$. Agreement gives $r=\infty$.
This calculation uses no formality hypothesis on $Y$.

\subsection{Manin's decision theorem}\label{top:ssec:manin}

\begin{theorem}[{Manin \cite[Theorem~A]{Man23}}]\label{top:thm:Manin}
Let $Y$ be a simply connected simplicial complex of finite type and $d\ge2$,
and suppose that $Y$ is a rational H-space through degree $d$.
\begin{enumerate}
\item[(i)] For simplicial pairs $(X,A)$ of finite complexes with
$\cd(X,A)=d+1$ and simplicial maps $f\colon A\to Y$, the existence of a
continuous extension of $f$ to $X$ is decidable.
\item[(ii)] There is an algorithm which, given a simply connected simplicial
complex $Y$ of finite type, $d$, a finite simplicial pair $(X,A)$ of
cohomological dimension $d$ and a simplicial map $f\colon A\to Y$,
(1) determines whether $Y$ is a rational H-space through degree $d$, and
(2) if it is, outputs the set $[X,Y]^f$ of homotopy classes rel $A$ of
extensions of $f$, in a finite format from which its emptiness can be read
off.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{top:cor:dec}
If $d_0(Y)=\infty$, then $\EXT(Y)$ is decidable. If $3\le d_0(Y)<\infty$, then
$\EXT(Y)$ restricted to instances with $\cd(X,A)\le d_0(Y)$ is decidable.
\end{corollary}

\begin{proof}
Given $(X,A,f)$ and a target value $c\ge\cd(X,A)$, let $X^+=X\sqcup\Sigma$ with
$\Sigma$ the boundary of a $(c+1)$-simplex. Then $\cd(X^+,A)=c$ exactly, and
$f$ extends over $X^+$ if and only if it extends over $X$ (map $\Sigma$ to a
point). If $d_0(Y)<\infty$, apply Theorem~\ref{top:thm:Manin}(i) with
$d=d_0(Y)-1\ge2$ and $c=d+1$; the hypothesis holds by
Lemma~\ref{top:lem:R1}. If $d_0(Y)=\infty$, apply
Theorem~\ref{top:thm:Manin}(ii) with $d=c=\max(\cd(X,A),2)$, which is
uniform in $d$.
\end{proof}

\begin{lemma}\label{top:lem:ce}
For every finite simplicial complex $Y$ (not necessarily simply connected),
$\EXT(Y)$ is computably enumerable.
\end{lemma}

\begin{proof}
Take barycentric subdivisions of source and target. Ordering a simplex
of the subdivision by inclusion of its faces makes every induced
simplicial map order preserving (repetitions are allowed). We can
therefore work with finite simplicial sets without changing the
extension problem. Let
$\Ex^\infty Y=\operatorname{colim}_r\Ex^rY$ be Kan's functor \cite{Kan57},
\cite[\S III.4]{GJ}; it is a Kan complex, $Y\to\Ex^\infty Y$ is a weak
equivalence, and each $\Ex^rY$ is a simplicial set with finitely many
simplices in each degree, computable from $Y$. Since $\Ex^\infty Y$ is Kan
and $A\subseteq X$ is a cofibration, $f$ extends continuously over $X$ if and
only if the composite $A\to\Ex^\infty Y$ extends to a simplicial map
$X\to\Ex^\infty Y$ \cite[\S\S I.11, III.4]{GJ}; as $X$ is finite, such a map
factors through some $\Ex^rY$. Enumerate $r$ and the finitely many simplicial
maps $X\to\Ex^rY$ extending $A\to Y\to\Ex^rY$.
\end{proof}

\subsection{Fat wedges}\label{top:ssec:fw}

Let $n_1,\dots,n_\kappa\ge2$, $\kappa\ge2$, with $\sum_an_a=n+1$, and let
$P=\prod_aS^{n_a}$ with the product of the cell structures
$S^{n_a}=e^0\cup e^{n_a}$. Its cells are $e_S$, $S\subseteq\{1,\dots,\kappa\}$,
of dimension $n_S=\sum_{a\in S}n_a$. For $S\neq\emptyset$ let
$P_S=\prod_{a\in S}S^{n_a}\subseteq P$ be the closed sub-product, $\FW_S$ its
\emph{fat wedge} $P_S\smallsetminus e_S$, and
$\chi_S\colon(D^{n_S},S^{n_S-1})\to(P_S,\FW_S)$ a characteristic map of $e_S$,
with attaching map $\tau_S=\chi_S|_{S^{n_S-1}}$. Write $\FW=\FW_{\{1,\dots,\kappa\}}$
and $\tau=\tau_{\{1,\dots,\kappa\}}\colon S^n\to\FW$. For $a$ and $r\ge1$ let
$\psi_{a,r}\colon P\to P$ be the identity on the factors other than $a$ and, on
the factor $a$, a fixed based cellular map of degree $r$. It is cellular and
maps every $P_S$, every $\FW_S$, and every union of closed sub-products into
itself. Let $s_a\in H^{n_a}(P;\Q)$ be the pull-back of the generator of
$H^{n_a}(S^{n_a};\Q)$, and $s_S=\prod_{a\in S}s_a$ in increasing order of
indices.

\begin{lemma}\label{top:lem:fw}
Let $S\subseteq\{1,\dots,\kappa\}$ with $|S|\ge2$.
\begin{enumerate}
\item[(a)] All cellular boundary maps of $P_S$ vanish, and $H^*(P_S;\Q)$ has
basis $\{s_{S'}:S'\subseteq S\}$, with $s_a^2=0$ and
$s_{S'}s_{S''}=\pm s_{S'\cup S''}$ if $S'\cap S''=\emptyset$, $0$ otherwise.
\item[(b)] Every cell of $\FW_S$ has dimension at most $n_S-2$. For every
abelian group $\pi$ the restriction $H^j(P_S;\pi)\to H^j(\FW_S;\pi)$ is an
isomorphism for $j<n_S$, and $j^*\colon H^{n_S}(P_S,\FW_S;\pi)\to H^{n_S}(P_S;\pi)$
is an isomorphism. In particular $\tau_S^*=0$ on $H^{n_S-1}(\FW_S;\pi)$.
\item[(c)] $\FW_S$ is simply connected, and $\pi_{n_S}(P_S,\FW_S)\cong\Z$,
generated by $[\chi_S]$, with $\partial[\chi_S]=[\tau_S]$.
\item[(d)] For $a\in S$, $[\psi_{a,r}\circ\tau_S]=r[\tau_S]$ in
$\pi_{n_S-1}(\FW_S)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The cellular chain complex of a product is the tensor product of those of
the factors, and each factor has zero boundary. The ring structure is the
Künneth formula. (b) A cell $e_{S'}$ with $S'\subsetneq S$ omits some $a\in S$,
so its dimension is at most $n_S-n_a\le n_S-2$. By (a) the cellular cochain
complexes of $\FW_S$ and $P_S$ agree, with zero differential, in degrees
$<n_S$, which gives the first claim; in the exact sequence
$H^{n_S-1}(P_S)\to H^{n_S-1}(\FW_S)\xrightarrow{\delta}H^{n_S}(P_S,\FW_S)
\xrightarrow{j^*}H^{n_S}(P_S)\to H^{n_S}(\FW_S)=0$ the first map is onto, so
$\delta=0$ and $j^*$ is an isomorphism. Under
$H^{n_S}(P_S,\FW_S;\pi)\cong H^{n_S-1}(S^{n_S-1};\pi)$, induced by $\chi_S$, the
map $\delta$ becomes $\tau_S^*$. (c) $\FW_S$ contains the $(n_S-2)$-skeleton of
$P_S$, and $n_S-2\ge2$, so $\pi_1(\FW_S)=\pi_1(P_S)=1$. The pair $(P_S,\FW_S)$
has cells only in dimension $n_S$, hence is $(n_S-1)$-connected, and the
relative Hurewicz theorem \cite[Theorem~4.32]{Hatcher} gives
$\pi_{n_S}(P_S,\FW_S)\cong H_{n_S}(P_S,\FW_S)=\Z e_S$. (d) $\psi=\psi_{a,r}$ maps
$(P_S,\FW_S)$ to itself, and its cellular chain map is the tensor product of
those of the factors, which multiplies $e_S$ by $r$. By naturality of the
Hurewicz isomorphism in (c), $\psi_*[\chi_S]=r[\chi_S]$, and applying
$\partial$ gives $[\psi\circ\tau_S]=r[\tau_S]$.
\end{proof}

For classes $\beta_a\in\pi_{n_a}(Y)$, the \emph{higher Whitehead product set}
$[\beta_1,\dots,\beta_\kappa]\subseteq\pi_n(Y)$ is the set of classes
$[F\circ\tau]$ over all maps $F\colon\FW\to Y$ with $[F|_{S^{n_a}}]=\beta_a$ for
all $a$ (base points play no role, $Y$ being simply connected).

\subsection{The top-cell formula}\label{top:ssec:R0}

The next lemma identifies an obstruction with an evaluation of a $k$-invariant.
It is stated in the generality needed in Section~\ref{bey:sec}.

\begin{lemma}[Relative obstruction class]\label{top:lem:obs}
Let $n\ge2$, $\Pi$ a $\Q$-vector space, $k\colon B\to K(\Pi,n+1)$ a based map
of connected spaces and $p\colon E\to B$ its homotopy fibre, with fibre
$\Phi_0\simeq K(\Pi,n)$ over the base point and inclusion
$\iota\colon\Phi_0\to E$. Let $(P,\FW)$ be a CW pair with $P=\FW\cup_\tau e^{n+1}$,
$\tau$ based, and let $G'\colon P\to B$ and $L\colon\FW\to E$ be based maps with
$pL=G'|_{\FW}$. Then there is $\vartheta\in H^{n+1}(P,\FW;\Pi)$ with
$j^*\vartheta=G'^*k$ and $\iota_*\langle\vartheta,e\rangle=\pm[L\circ\tau]$ in
$\pi_n(E)$, where $e$ is the oriented top cell and the sign is universal. If
$\pi_n(B)=\pi_{n+1}(B)=0$, then $\iota_*\colon\Pi=\pi_n(\Phi_0)\to\pi_n(E)$ is an
isomorphism.
\end{lemma}

\begin{proof}
Write $E=\{(x,\omega):\omega(0)=k(x),\ \omega(1)=\ast\}$, so that
$L=(G'|_{\FW},\omega_L)$. The map $\Theta\colon P\cup C\FW\to K(\Pi,n+1)$ equal
to $kG'$ on $P$ and to $(x,t)\mapsto\omega_L(x)(t)$ on the cone defines,
through the homotopy equivalence $P\cup C\FW\to P/\FW$, a class
$\vartheta\in[P/\FW,K(\Pi,n+1)]=H^{n+1}(P,\FW;\Pi)$. Restricting $\Theta$ to $P$
gives $kG'$, and this restriction is $j^*$, so $j^*\vartheta=G'^*k$. Evaluating
$\vartheta$ on $e$ means composing with
$\chi\cup C\tau\colon D^{n+1}\cup CS^n=S^{n+1}\to P\cup C\FW$; the resulting
element of $\pi_{n+1}(K(\Pi,n+1))=\Pi$ is glued from the null-homotopy
$kG'\chi$ of $kG'\tau$ and the null-homotopy $\omega_L\tau$. Deforming
$L\circ\tau$ into $\Phi_0$ along the based null-homotopy $G'\chi$ of $G'\tau$ in
$B$ (homotopy lifting) produces the map $S^n\to\Phi_0=\Omega K(\Pi,n+1)$
adjoint to that glued sphere, up to a universal sign
\cite[\S4.3]{Hatcher}. The last assertion is the exact homotopy sequence of
$p$.
\end{proof}

For the rest of this section assume $d=d_0(Y)<\infty$. Fix a basis of each
$V^k$, $k<d$, dual to a $\Z$-basis of $\pi_k(Y)/\tors$; then $\langle x,w\rangle\in\Z$
for basis elements $x$, and $\langle x,\cdot\rangle$ vanishes on torsion. Let
$\kappa\ge2$ be the least length of a monomial (in the basis elements) occurring
in $\partial\eta$ for some $\eta\in V^d$. For a monomial $y_1\cdots y_\kappa$ of
length $\kappa$ and classes $\beta_a\in\pi_{n_a}(Y)$ with $\sum_an_a=d+1$, put
\[
\Ev(y_1\cdots y_\kappa)(\beta_1,\dots,\beta_\kappa)
=\sum_{\sigma\in S_\kappa}\varepsilon(\sigma)\prod_{a=1}^\kappa
\langle y_a,\beta_{\sigma(a)}\rangle,
\]
where $s_{\sigma(1)}\cdots s_{\sigma(\kappa)}=\varepsilon(\sigma)s_1\cdots s_\kappa$
in $H^*(P;\Q)$ and the terms with $\deg y_a\neq n_{\sigma(a)}$ are omitted.
Extend $\Ev$ linearly to the length-$\kappa$ part $\partial_\kappa\eta$ of
$\partial\eta$. It is $\kappa$-linear in the $\beta_a$, and vanishes if some
$\beta_a$ is torsion.

\begin{proposition}[Top-cell formula]\label{top:prop:R0}
Let $n_1,\dots,n_\kappa\ge2$ with $\sum_an_a=d+1$, let $F\colon\FW\to Y$ be any
map and $\beta_a=[F|_{S^{n_a}}]$. Then for every $\eta\in V^d$
\[
\langle\eta,[F\circ\tau]\rangle=\pm\Ev(\partial_\kappa\eta)(\beta_1,\dots,\beta_\kappa),
\]
with a sign depending only on conventions and on $(n_1,\dots,n_\kappa)$. In
particular all elements of $[\beta_1,\dots,\beta_\kappa]$ have the same image
in $\pi_d(Y)\otimes\Q$, and this image is $\kappa$-linear in the $\beta_a$ and
depends only on their images in $\pi_{n_a}(Y)/\tors$.
\end{proposition}

\begin{proof}
Put $B=Y_{d-1(0)}$ and replace $Y_{d(0)}$ by the homotopy fibre $E$ of $k_d$
(Fact~\ref{top:fact:k}(2)). Let $L\colon\FW\to E$ be $\rho_d\circ F$ followed by
this fibre homotopy equivalence. By Fact~\ref{top:fact:k}(1), $\pi_j(B)=0$ for
$j\ge d$; since $\dim\FW\le d-1$ (Lemma~\ref{top:lem:fw}(b)), the map $pL$ extends
to $G'\colon P\to B$. The class $[L\circ\tau]\in\pi_d(E)\cong\pi_d(Y)\otimes\Q$ is
$[F\circ\tau]\otimes1$. Lemma~\ref{top:lem:obs} gives
$\vartheta\in H^{d+1}(P,\FW;\pi_d(Y)\otimes\Q)$ with $j^*\vartheta=G'^*k_d$ and
$\langle\vartheta,e\rangle=\pm[F\circ\tau]\otimes1$. Apply $\eta\in V^d$: since $j^*$
is an isomorphism (Lemma~\ref{top:lem:fw}(b)) and $e$ is the fundamental cycle
of $P$, Fact~\ref{top:fact:k}(2) gives
\[
\langle\eta,[F\circ\tau]\rangle=\pm\langle\eta_*\vartheta,e\rangle
=\pm\langle G'^*(\eta_*k_d),[P]\rangle=\pm\langle G'^*(\partial\eta),[P]\rangle .
\]
For a generator $x\in V^k$, $k<d$, write $G'^*x=\sum_{n_S=k}c_{x,S}s_S$.
Restricting to the factor $S^{n_a}\subseteq\FW$, on which $G'$ is
$\rho_{d-1}\circ F$, \eqref{top:eq:sphere} gives $c_{x,\{a\}}=\langle x,\beta_a\rangle$.
Since $G'^*$ is a ring map, the coefficient of $s_{\{1,\dots,\kappa\}}$ in
$G'^*(y_1\cdots y_j)$, for a monomial of $\partial\eta$ (so $j\ge\kappa$), is by
Lemma~\ref{top:lem:fw}(a) a signed sum over ordered partitions of
$\{1,\dots,\kappa\}$ into $j$ nonempty sets. This forces $j=\kappa$ and
singletons, and the sum is $\Ev(y_1\cdots y_\kappa)(\beta_1,\dots,\beta_\kappa)$.
The mixed coefficients $c_{x,S}$, $|S|\ge2$, never enter. The last sentence
follows because the $\eta\in V^d$ separate $\pi_d(Y)\otimes\Q$.
\end{proof}

This is the case of the formula of Andrews and Arkowitz
\cite[Theorem~5.4]{AA} used in \cite[Lemma~8.5]{Man23}; the proof above needs
only the identification of the $k$-invariant.

\begin{corollary}\label{top:cor:nonvanishing}
Let $\eta_0\in V^d$ and let $\mu=x_1^{e_1}\cdots x_t^{e_t}$ ($x_l$ distinct
basis elements) be a monomial of length $\kappa$ occurring in $\partial\eta_0$
with coefficient $c\neq0$. List its factors as $(y_1,\dots,y_\kappa)$, of
degrees $(d_1,\dots,d_\kappa)$, and let $\alpha_a\in\pi_{d_a}(Y)$ map to the
basis element of $\pi_{d_a}(Y)/\tors$ dual to $y_a$. Then
$\Ev(\partial_\kappa\eta_0)(\alpha_1,\dots,\alpha_\kappa)=\pm c\prod_le_l!\neq0$.
\end{corollary}

\begin{proof}
A monomial of $\partial_\kappa\eta_0$ contributes only if its multiset of
factors equals that of $\mu$, so only $\mu$ contributes. The surviving
permutations $\sigma$ permute positions carrying the same generator; a repeated
generator has even degree (odd generators square to zero in $\Lambda V$), so
all $\prod_le_l!$ surviving terms have the same sign.
\end{proof}

\subsection{Uniform realisability}\label{top:ssec:uniform}

For a finitely generated abelian group $H$ let $E(H)$ be the exponent of its
torsion subgroup.

\begin{lemma}[Uniform scaling]\label{top:lem:uniform}
Let $n_1,\dots,n_\kappa\ge2$ with $\sum_an_a=d+1$. For each
$S\subsetneq\{1,\dots,\kappa\}$ with $|S|\ge2$ put $c_S=E(\pi_{n_S-1}(Y))$, and
for each $a$ put $r_a=\prod\{c_S: \min S=a\}$. Then for all
$\beta_a\in\pi_{n_a}(Y)$ and all maps $b_a\colon S^{n_a}\to Y$ representing
$r_a\beta_a$, the map $\bigvee_ab_a$ extends over $\FW(S^{n_1},\dots,S^{n_\kappa})$.
In particular $[r_1\beta_1,\dots,r_\kappa\beta_\kappa]\neq\emptyset$, and the
$r_a$ depend only on $Y$ and $(n_1,\dots,n_\kappa)$.
\end{lemma}

\begin{proof}
For $|S|\ge2$ and a map $H\colon\FW_S\to Y$, $H$ extends over $e_S$ if and only
if $o_S(H)=[H\circ\tau_S]=0$ in $\pi_{n_S-1}(Y)$.

\emph{(i) Lower obstructions are torsion.} Let $S$ be proper with $|S|\ge2$, and
$H\colon\FW_S\to Y$ any map. Then $m=n_S-1\le d+1-2-1=d-2$, so by
Lemma~\ref{top:lem:R1} $Y_{m(0)}$ is a product of Eilenberg--MacLane spaces
$K(\pi_j(Y)\otimes\Q,j)$, $j\le m<n_S$. Each component of
$\FW_S\to Y\to Y_{m(0)}$ is a cohomology class of degree $j<n_S$, hence by
Lemma~\ref{top:lem:fw}(b) the restriction of a class on $P_S$; so the composite
extends over $P_S$, and $o_S(H)\otimes1=0$, that is, $o_S(H)$ is torsion.

\emph{(ii) Scaling.} If $a\in S$ and $r\ge1$, then
$o_S(H\circ\psi_{a,r}|_{\FW_S})=r\,o_S(H)$ by Lemma~\ref{top:lem:fw}(d).

\emph{(iii) Induction.} List the proper $S$ with $|S|\ge2$ as $S_1,\dots,S_N$ in
order of non-decreasing $|S|$, and put $D_0=\bigvee_aS^{n_a}$,
$D_t=D_{t-1}\cup P_{S_t}$. Then $\FW_{S_t}\subseteq D_{t-1}$,
$D_t=D_{t-1}\cup e_{S_t}$, and $D_N=\FW$. Choose maps $b'_a$ representing
$\beta_a$. We construct $H_t\colon D_t\to Y$ with
$H_t|_{S^{n_a}}=b'_a\circ\theta_{a,t}$, where $\theta_{a,t}$ is the composite of
the scalings applied so far on the factor $a$, of degree
$R_{a,t}=\prod\{c_{S_s}:s\le t,\ \min S_s=a\}$. Put $H_0=\bigvee_ab'_a$. Given
$H_{t-1}$, let $S=S_t$, $i=\min S$, and $H'=H_{t-1}\circ\psi_{i,c_S}|_{D_{t-1}}$,
which is defined because $\psi_{i,c_S}$ maps $D_{t-1}$ into itself. By (ii) and
(i), $o_S(H'|_{\FW_S})=c_S\,o_S(H_{t-1}|_{\FW_S})=0$, so $H'$ extends over $e_S$
to $H_t$. Every proper $S$ is visited once, so $H_N|_{S^{n_a}}$ represents
$R_{a,N}\beta_a=r_a\beta_a$. Finally a homotopy from $H_N|_{\bigvee S^{n_a}}$ to
$\bigvee_ab_a$ extends over $\FW$ by the homotopy extension property.
\end{proof}

\begin{remark}[Relation to {\cite[Lemma~8.4]{Man23}}]\label{top:rem:84}
Lemma~\ref{top:lem:uniform} is the scaling lemma \cite[Lemma~8.4]{Man23} in the
case used there, with explicit constants. The proof in \cite{Man23} keeps the
partial map a lift of a fixed rational extension while passing to higher cells;
a choice of integral filling need not realize that prescribed rational filling.
Step~(i) above avoids this: under the standing hypothesis that $Y$ is a
rational H-space through degree $d-1$, \emph{every} partial map has torsion
obstructions on the lower cells, so no rational lift has to be maintained. The
conclusion of \cite[Theorem~8.1]{Man23} is not affected.
\end{remark}

\subsection{The bilinear map and the reduction}\label{top:ssec:reduction}

Choose $\eta_0\in V^d$ and a monomial $\mu$ as in
Corollary~\ref{top:cor:nonvanishing}, with factors $y_1,\dots,y_\kappa$ of degrees
$d_1,\dots,d_\kappa$ and classes $\alpha_a$. Let $r_a$ be the integers of
Lemma~\ref{top:lem:uniform} for $(n_1,\dots,n_\kappa)=(d_1,\dots,d_\kappa)$ and put
$\alpha'_a=r_a\alpha_a$ for $a\ge3$. Identify $\pi_{d_1}(Y)/\tors\cong\Z^m$ and
$\pi_{d_2}(Y)/\tors\cong\Z^{m'}$, and fix a $\Z$-basis $g_1,\dots,g_p$ of
$\pi_d(Y)/\tors$ with dual basis $\eta_1,\dots,\eta_p$ of $V^d$. For
$\beta\in\Z^m$ and $\gamma\in\Z^{m'}$ choose lifts $\hat\beta\in\pi_{d_1}(Y)$,
$\hat\gamma\in\pi_{d_2}(Y)$ and put
\[
B_Y(\beta,\gamma)_k=\langle\eta_k,w\rangle\qquad\text{for any }
w\in[r_1\hat\beta,r_2\hat\gamma,\alpha'_3,\dots,\alpha'_\kappa],\quad1\le k\le p.
\]

\begin{lemma}\label{top:lem:BY}
$B_Y\colon\Z^m\times\Z^{m'}\to\Z^p$ is well defined, bilinear and nonzero.
\end{lemma}

\begin{proof}
The set is nonempty by Lemma~\ref{top:lem:uniform}. By
Proposition~\ref{top:prop:R0} every element has pairing
\[
\pm\Ev(\partial_\kappa\eta_k)(r_1\hat\beta,r_2\hat\gamma,\alpha'_3,\dots,\alpha'_\kappa),
\]
which depends only on $(\beta,\gamma)$, is bilinear, and is an integer because
$w\in\pi_d(Y)$ and $\eta_k$ is dual to a $\Z$-basis of $\pi_d(Y)/\tors$. Writing
$\eta_0=\sum_k\lambda_k\eta_k$, Corollary~\ref{top:cor:nonvanishing} gives
$\sum_k\lambda_kB_Y(\alpha_1,\alpha_2)_k=\pm(\prod_ar_a)\,c\prod_le_l!\neq0$.
\end{proof}

Recall (Definition~\ref{bil:def:raw}) that an instance of $\QBLIN(B_Y)$ is a
system
\[
 \sum_{i,j=1}^ra^{(q)}_{ij}B_Y(u_i,v_j)=c_q\qquad(1\le q\le s)
\]
with
$a^{(q)}_{ij}\in\Z$, $c_q=(c_{kq})_k\in\Z^p$, in unknowns $u_i\in\Z^m$,
$v_j\in\Z^{m'}$.

\begin{proposition}[Reduction with a fixed pair]\label{top:prop:reduction}
There are a finite wedge of simplicial spheres $A_Y$ of dimension at most $d$,
a simplicial map $f_Y\colon A_Y\to Y$, and a computable map $I\mapsto X(I)$
from instances of $\QBLIN(B_Y)$ to finite simplicial complexes
$X(I)\supseteq A_Y$, such that $X(I)$ is simply connected,
$\dim X(I)=\cd(X(I),A_Y)=d+1$, and $I$ is solvable if and only if $f_Y$
extends to $X(I)$.
\end{proposition}

The construction follows the proof of \cite[Theorem~8.1]{Man23}. The
right-hand sides $c_q$ enter through fixed spheres $T_k$ in the attaching maps,
so that $(A_Y,f_Y)$ does not depend on the instance.

\begin{proof}
\emph{Fixed data.} Triangulated $d$-spheres $T_k$ ($1\le k\le p$) with
simplicial maps to $Y$ representing lifts $\hat g_k\in\pi_d(Y)$ of the $g_k$;
triangulated spheres $S^{d_a}_\ast$ ($3\le a\le\kappa$) with simplicial maps
representing $\alpha'_a$; $A_Y=\bigvee_kT_k\vee\bigvee_{a\ge3}S^{d_a}_\ast$
with wedge point $x_0$, and $f_Y$ the union of these maps; a triangulated fat
wedge $\Phi=\FW(S^{d_1},\dots,S^{d_\kappa})$ with a simplicial representative
$\tau$ of its attaching map (on a subdivided $d$-sphere); for $a=1,2$ the
simplicial mapping cylinder $M_a$ of a based simplicial map
$\psi_a\colon S^{d_a}\to S'^{d_a}$ of degree $r_a$, so that the inclusion
$S^{d_a}\hookrightarrow M_a$ is homotopic to $\psi_a$ followed by
$S'^{d_a}\hookrightarrow M_a$ and the retraction $M_a\to S'^{d_a}$ restricts to
$\psi_a$; and $\rho=E(\pi_d(Y))$.

\emph{Construction.} Let $I=(r,s,(a^{(q)}_{ij}),(c_q))$; add the equation $0=0$
if necessary so that $s\ge1$. Attach to $A_Y$ copies
$M_1^{(i)}\supseteq S^{(1)}_i,S'^{(1)}_i$ and $M_2^{(j)}\supseteq S^{(2)}_j,S'^{(2)}_j$
($1\le i,j\le r$) by identifying the base vertices of $S^{(1)}_i$ and
$S^{(2)}_j$ with $x_0$. For each $(i,j)$ glue a copy
$\Phi_{ij}$ of $\Phi$ along its wedge spheres, identically, to
$S^{(1)}_i,S^{(2)}_j,S^{d_3}_\ast,\dots,S^{d_\kappa}_\ast$. Call the result
$X_0$, and let $\varphi_{ij}\colon S^d\to X_0$ be the copy of $\tau$ in
$\Phi_{ij}$. For each $q$ attach a $(d+1)$-cell $e_q$ along a simplicial map
$h_q$ representing
\[
[h_q]=\rho\Bigl(\sum_kc_{kq}[T_k]-\sum_{i,j}a^{(q)}_{ij}[\varphi_{ij}]\Bigr)\in\pi_d(X_0),
\]
realised as a simplicial pinch map of a subdivided $d$-sphere onto a wedge of
$\sum_k|\rho c_{kq}|+\sum_{i,j}|\rho a^{(q)}_{ij}|$ spheres followed by the maps
$T_k$, $\varphi_{ij}$ or their reflections, and a simplicial mapping cylinder
and cone, as in \cite[\S3]{CKMVW-undec}. This is $X=X(I)$. Up to homotopy
equivalence rel $X_0$ it is the CW complex $X_0\cup\bigcup_qe_q$, which we use
for (co)homology; this changes neither extendability of $f_Y$ nor $\cd$.

\emph{Simple connectivity.} $X_0$ is obtained from simply connected complexes
(spheres of dimension at least $2$, the cylinders $M_a$, and the $\Phi_{ij}$,
by Lemma~\ref{top:lem:fw}(c)) by gluing along connected, simply connected
subcomplexes, hence is simply connected by van Kampen; cells of dimension
$d+1\ge4$ do not change $\pi_1$.

\emph{Dimension and $\cd$.} The cells of $\Phi_{ij}$ have dimension at most
$d-1$ (Lemma~\ref{top:lem:fw}(b)), those of the $M_a^{(\cdot)}$ at most
$d_a+1\le d$, the $T_k$ have dimension $d$, and the $e_q$ (and the simplicial
cylinders realising them) dimension $d+1$; so $\dim X=d+1$. The cellular
boundary of $e_q$ is the Hurewicz image of $[h_q]$, namely
$\rho\bigl(\sum_kc_{kq}h[T_k]-\sum a^{(q)}_{ij}h[\varphi_{ij}]\bigr)$, and
$h[\varphi_{ij}]=0$ because $\Phi_{ij}$ has no $d$-cells. So
$\partial e_q\in C_d(A_Y)$, the boundary map vanishes on $C_{d+1}(X,A_Y)$, and
$H_{d+1}(X,A_Y)\cong\Z^s\neq0$. Hence $H^{d+1}(X,A_Y;\Z)\neq0$, while all
cohomology above degree $d+1$ vanishes; thus $\cd(X,A_Y)=d+1$.

\emph{($\Rightarrow$)} Let $F\colon X\to Y$ extend $f_Y$. Put
$\hat\beta_i=[F|_{S'^{(1)}_i}]$, $\hat\gamma_j=[F|_{S'^{(2)}_j}]$ and let
$u_i\in\Z^m$, $v_j\in\Z^{m'}$ be their images. By the property of $M_a$,
$[F|_{S^{(1)}_i}]=r_1\hat\beta_i$ and $[F|_{S^{(2)}_j}]=r_2\hat\gamma_j$. So
$F|_{\Phi_{ij}}$ is a fat-wedge map with these classes and $\alpha'_a$ on the
wedge spheres, and $F_*[\varphi_{ij}]\in[r_1\hat\beta_i,r_2\hat\gamma_j,\alpha'_3,\dots,\alpha'_\kappa]$;
by definition $\langle\eta_k,F_*[\varphi_{ij}]\rangle=B_Y(u_i,v_j)_k$. Since $F$
extends over $e_q$, $F_*[h_q]=0$, and $F_*[T_k]=\hat g_k$. Pairing with $\eta_k$
gives $\rho\bigl(c_{kq}-\sum_{i,j}a^{(q)}_{ij}B_Y(u_i,v_j)_k\bigr)=0$, so $(u,v)$
solves $I$.

\emph{($\Leftarrow$)} Let $(u,v)$ be a solution. Choose maps
$b_i\colon S'^{(1)}_i\to Y$, $b'_j\colon S'^{(2)}_j\to Y$ representing lifts
$\hat\beta_i,\hat\gamma_j$ of $u_i,v_j$, and define $F$ on $M_1^{(i)}$,
$M_2^{(j)}$ as $b_i$, $b'_j$ composed with the retractions; then
$F|_{S^{(1)}_i}=b_i\psi_1$ represents $r_1\hat\beta_i$, and similarly for
$S^{(2)}_j$. Let $F=f_Y$ on $A_Y$. On each $\Phi_{ij}$, $F$ is now defined on the
wedge spheres, by maps representing $r_1\hat\beta_i,r_2\hat\gamma_j,
r_3\alpha_3,\dots,r_\kappa\alpha_\kappa$; by Lemma~\ref{top:lem:uniform}, applied
with $\beta=(\hat\beta_i,\hat\gamma_j,\alpha_3,\dots,\alpha_\kappa)$, it extends
over $\Phi_{ij}$. The $\Phi_{ij}$ meet each other and the rest of $X_0$ only in
their wedge spheres, so these extensions define $F$ on $X_0$. Then
$F_*[h_q]=\rho w_q$ with
$w_q=\sum_kc_{kq}\hat g_k-\sum a^{(q)}_{ij}F_*[\varphi_{ij}]$, and
$\langle\eta_k,w_q\rangle=c_{kq}-\sum a^{(q)}_{ij}B_Y(u_i,v_j)_k=0$ for all $k$. As
the $\eta_k$ span $\Hom(\pi_d(Y),\Q)$, $w_q$ is torsion and $\rho w_q=0$, so $F$
extends over every $e_q$.

\emph{Computability.} All fixed data are finite. From $I$ one writes down $r^2$
copies of $\Phi$, $2r$ cylinders, and for each $q$ the explicit pinch map
above; these are finite simplicial operations on the coefficient data.
\end{proof}

\subsection{Theorem E}\label{top:ssec:E}

\begin{theorem}[Theorem~E]\label{top:thm:E}
Let $Y$ be a simply connected finite simplicial complex.
\begin{enumerate}
\item If $Y$ is a rational H-space, then $\EXT(Y)$ is decidable.
\item Otherwise $3\le d_0(Y)<\infty$, and
\begin{enumerate}
\item[(a)] $\EXT(Y)$ restricted to instances with $\cd(X,A)\le d_0(Y)$ is
decidable;
\item[(b)] there are a finite wedge of spheres $A_Y$ and a simplicial map
$f_Y\colon A_Y\to Y$ such that $\EXT(Y;A_Y,f_Y)$, restricted to simply
connected $X$ with $\dim X=\cd(X,A_Y)=d_0(Y)+1$, is $\Sigma^0_1$-complete.
\end{enumerate}
\item Whether $Y$ is a rational H-space, and the number $d_0(Y)$, are
computable from $Y$.
\end{enumerate}
Consequently $\EXT(Y)$ is decidable if and only if $Y$ is a rational H-space,
and for every $n\ge d_0(Y)$ the restriction of $\EXT(Y)$ to
$\dim X=\cd(X,A)=n+1$ is $\Sigma^0_1$-complete.
\end{theorem}

\begin{proof}
(1) and (2a) are Corollary~\ref{top:cor:dec}, and (3) is
Proposition~\ref{top:prop:classif}. For (2b) let $d=d_0(Y)$ and take
$(A_Y,f_Y)$ from Proposition~\ref{top:prop:reduction}. By
Lemma~\ref{top:lem:BY} the map $B_Y$ is nonzero, so $\QBLIN(B_Y)$ is
$\Sigma^0_1$-complete by Theorem~\ref{bil:thm:A}, and
Proposition~\ref{top:prop:reduction} is a many-one reduction from it to the
stated restriction of $\EXT(Y;A_Y,f_Y)$, which is computably enumerable by
Lemma~\ref{top:lem:ce}. For the last sentence, add to the hard instances a
simplicial $(n+1)$-sphere wedged at the base point. This preserves simple
connectivity and the fixed boundary map, and gives relative cohomological
dimension $n+1$. If the restrictions are read as ordinary index sets,
simple connectivity of a connected finite complex is itself semidecidable:
enumerate proofs that every generator of its finite fundamental-group
presentation represents the identity.
\end{proof}

Since the threshold instances are simply connected and the pair is fixed, the
undecidability is not caused by the fundamental group of the source or by
varying boundary data.

\begin{example}[Spheres and projective spaces]\label{top:ex:spheres}
(1) $S^2$: the minimal model is $x_2,y_3$ with $\partial y=x^2$, so $d_0=3$,
$\kappa=2$, all $r_a=1$, and $B_Y(\beta,\gamma)=\pm2\beta\gamma$, which is the
Whitehead square $[\iota_2,\iota_2]=2\eta$ in coordinates. The threshold is
$4$, in accordance with \cite{CKMVW-undec}. More generally
$\partial y_{4k-1}=x_{2k}^2$ for $S^{2k}$, so $d_0=4k-1$ and the threshold is
$4k$; odd spheres are rational H-spaces \cite{Vok-odd}.
(2) $\CP^n$: $\partial y_{2n+1}=x_2^{n+1}$, so $d_0=2n+1$ and $\kappa=n+1$. For
proper $S$ with $|S|\ge2$ we have $3\le n_S-1=2|S|-1\le2n-1$, and
$\pi_{2|S|-1}(\CP^n)\cong\pi_{2|S|-1}(S^{2n+1})=0$, so $r_a=1$, and $B_Y(\beta,\gamma)=\pm(n+1)!\,\beta\gamma$, coming from the
higher Whitehead product $[\beta,\gamma,\iota,\dots,\iota]$. For $\CP^2$ the
instance attached to a system $\sum a^{(q)}_{ij}u_iv_j=c_q$ is
$X=A_Y\vee\bigvee_iS^2_{u_i}\vee\bigvee_jS^2_{v_j}\cup\bigcup_{i,j}\Phi_{ij}\cup\bigcup_qe^6_q$,
with $\Phi_{ij}$ a copy of $\FW(S^2,S^2,S^2)$ (the $4$-skeleton of
$(S^2)^3$) glued along $S^2_{u_i},S^2_{v_j}$ and the fixed sphere $S^2_\ast$,
and $f_Y$ extends if and only if $\pm6\sum_{i,j}a^{(q)}_{ij}u_iv_j=c_q$ for all
$q$. The threshold for $\CP^2$ is $6$.
(3) A wedge of two or more spheres of dimension at least two is never a rational
H-space; for $S^2\vee S^2$ one has $V^3$ spanned by $y_{11},y_{12},y_{22}$ with
$\partial y_{ab}=x_ax_b$, $\kappa=2$, all $r_a=1$, and $B_Y$ is the Whitehead
product $\pi_2\times\pi_2\to\pi_3/\tors\cong\Z^3$, with
$\langle y_{12},[\iota_1,\iota_2]\rangle=\pm1$; the threshold is $4$.
\end{example}

\subsection{A fixed source and two local extensions}\label{top:ssec:local}
Theorem~\ref{top:thm:E} varies the source while fixing the boundary map.
There is a complementary construction in which the source, the boundary
subcomplex and the target are all fixed. It explains why testing the
boundary map after localization cannot decide integral extension.

\begin{lemma}[Two local solutions]\label{top:lem:twolocal}
Fix a nonzero integral bilinear map $B$ and a computably enumerable set
$S\subseteq\N^2$. There is a system with fixed integer coefficients,
fixed numbers of rows and unknowns, and right-hand side
$c^0+e c^1+t c^2$, whose integral solvability is equivalent to
$(e,t)\in S$. For every $(e,t)$ it has solutions over both $\Z[1/2]$
and $\Z[1/3]$, computable from $(e,t)$ for this fixed system.
\end{lemma}
\begin{proof}
Apply the proof of Theorem~\ref{thm:oneparam} to a Diophantine
representation of $S$, leaving two integer parameter wires $E,T$.
The four-square theorem supplies nonnegative witnesses if the
representation starts over $\N$. Over the radical-reduced centre
$C=\cZ(B)$ we obtain fixed residual polynomials $F_j$ together with
$E=e\cdot1$ and $T=t\cdot1$. More explicitly, in
Lemma~\ref{lem:interp} apply clause (v) separately to the two parameter
gates and use a separate scalar wire for each. Keep the two pins and
replace all other constraints by
\[
                 (2u-1)(3v-1)F_j=0\qquad\text{for every }j.
\]
For $a\in C$, multiplication by $2a-1$ on the finite free abelian
group $C$ has determinant $\pm1$ modulo $2$. Multiplication by $3a-1$
likewise has nonzero determinant modulo $3$. Both are injective, so
the masked system has exactly the original integral parameter set.

Write its polynomial evaluations as addition and multiplication gates,
keeping the gates for the pins outside the mask. By
Lemma~\ref{bil:lem:constgates} their raw right-hand sides are respectively
$e\,\bar B(\bar e_i,\bar f_j)$ and $t\,\bar B(\bar e_i,\bar f_j)$, in the notation
of the radical quotient. All other right-hand sides are fixed. Over
$C\otimes\Z[1/2]$ set $u=1/2$, and over $C\otimes\Z[1/3]$ set $v=1/3$.
In both cases set the other free witness variables to zero, retain the
pinned parameters, and evaluate all auxiliary gates in order.
The forward construction in Lemma~\ref{bil:lem:constgates} gives
solutions over the corresponding localized lattices by applying the
resulting central endomorphisms to the frame vectors. The free
radical quotients have integral linear sections, which lift these
witnesses to the original inputs of $B$. This direction uses only the
displayed substitutions and evaluation of fixed polynomial gates.
\end{proof}

For $\ell=2,3$, let $Y[1/\ell]$ denote localization with coefficients
$R_\ell=\Z[1/\ell]$; thus multiplication by $\ell$ is inverted.
For simply connected spaces its map on homotopy groups is tensoring with
$R_\ell$, and an $R_\ell$-homology equivalence of simply connected CW
complexes induces a bijection on homotopy classes of maps into a local
space \cite[Ch.~II]{HMR}.

\begin{theorem}[A universal family of boundary maps]\label{top:thm:local}
Let $Y$ be a simply connected finite complex with $d=d_0(Y)<\infty$.
There are a fixed simply connected finite simplicial pair $(X,A)$ with
$\dim X=\cd(X,A)=d+1$ and a computable family of boundary maps
$f_{e,t}:A\to Y$, for $e,t\in\N$, with the following properties.
For a standard enumeration $(W_e)$ of the computably enumerable subsets
of $\N$,
\[
    f_{e,t}\text{ extends to }X \quad\Longleftrightarrow\quad t\in W_e .
\]
Each boundary sphere carries either a fixed map or a class affine in
$(e,t)$ in $\pi_d(Y)$. Both composites $A\to Y\to Y[1/2]$ and
$A\to Y\to Y[1/3]$ extend over $X$ for every input. In particular the
maps extend rationally and at every prime. The varying maps on the fixed
polyhedron $A$ are encoded by simplicial maps on subdivisions of $A$.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{top:lem:twolocal} to $B_Y$ and the relation
$S=\{(e,t):t\in W_e\}$. Use the cylinders and fat wedges of
Proposition~\ref{top:prop:reduction} for its fixed coefficient
arrays. For each row $q$ put a separate $d$-sphere $T_q$ in the
boundary and attach the top cell along
\[
     \rho\bigl([T_q]-\textstyle\sum_{i,j}a_{ij}^{(q)}[\varphi_{ij}]\bigr).
\]
Here $A$ is the wedge of these spheres and the fixed axes for slots
$3,\ldots,\kappa$. Choose an integral splitting of
$\pi_d(Y)\to\pi_d(Y)/\tors$. On $T_q$ take the lift of
$c^0_q+e c^1_q+t c^2_q$ under this splitting; pinch and degree maps give
effective representatives. The source attachments are independent of
both parameters. The dimension, relative homology and two implications
of Proposition~\ref{top:prop:reduction} apply verbatim with these
boundary values. This proves the integral assertion.

Fix $\ell\in\{2,3\}$ and a localized solution. Use splittings also on
the first two homotopy groups appearing as axes, so that all its vectors
give classes in the corresponding localized groups. Multiply all first
and second inputs by a common $b=\ell^h$ clearing their denominators.
For each pair of inputs use Lemma~\ref{top:lem:uniform} on the resulting
integral classes with the remaining axes fixed. On the fat wedge the
self-map of degree $b$ on each of the first two factors, identity on
the others, is an $R_\ell$-homology equivalence: in the product-cell
basis it scales each summand by $1,b$ or $b^2$. Hence, after composing
the integral fat-wedge map with $Y\to Y[1/\ell]$, its homotopy class
is the pullback of a map on the same fat wedge. Its first two axis
classes are the desired scaled localized inputs, and the fixed axes
have their original classes. The homotopy extension property makes
the prescribed axis representatives agree on every shared sphere.
Use the cylinder retractions on the variable spheres.

On the top attaching sphere precomposition scales the class by $b^2$
by Lemma~\ref{top:lem:fw}(d) applied twice. Its free rational
coordinates before dividing by $b^2$ are
$B_Y(bu_i,bv_j)=b^2 B_Y(u_i,v_j)$. Thus the difference in each row
vanishes rationally. Its torsion in $\pi_d(Y)\otimes R_\ell$ is killed
by the same $\rho$ as over $\Z$. Every row attachment therefore extends.
For every prime $p$, at least one of $2,3$ is a unit in $\Z_{(p)}$.
The corresponding factorization of localization maps gives the last
assertion.
\end{proof}

\begin{corollary}\label{top:cor:blind}
For the pair in Theorem~\ref{top:thm:local}, every composite of
$f_{e,t}$ with a map $Y\to T$ to a space having finitely many homotopy
groups, all finite, extends over $X$, including when $t\notin W_e$.
\end{corollary}
\begin{proof}
Since $Y$ is simply connected, lift the comparison map to the universal
cover of its target component (use CW models). This simply connected
space is equivalent to the finite product of its primary localizations:
the canonical map induces the primary decomposition on each homotopy
group, hence is a weak equivalence. A component at an odd prime factors
through $Y[1/2]$; at the prime $2$ it factors through $Y[1/3]$.
Theorem~\ref{top:thm:local} supplies all the required extensions.
Take their product and project back to $T$. A boundary homotopy can
be made exact by the cofibration $A\subset X$.
\end{proof}

\subsection{Threshold four}\label{top:ssec:four}

\begin{corollary}\label{top:cor:four}
Let $Y$ be a simply connected finite simplicial complex.
\begin{enumerate}
\item $\EXT(Y)$ restricted to $\cd(X,A)\le3$ is decidable.
\item If the cup-product map $\Sym^2H^2(Y;\Q)\to H^4(Y;\Q)$ is not injective,
then $d_0(Y)=3$, and $\EXT(Y)$ restricted to $\dim X=\cd(X,A)=4$ is
$\Sigma^0_1$-complete, with a fixed pair $(A_Y,f_Y)$ and simply connected
$X$.
\item If it is injective, then $\EXT(Y)$ restricted to $\cd(X,A)\le4$ is
decidable.
\end{enumerate}
\end{corollary}

\begin{proof}
Since $V^1=0$, the degree-$3$ part of $\Lambda V$ is $V^3$, and the degree-$4$
part is $\Sym^2V^2\oplus V^4$. Here $\partial V^2=0$ and $\partial V^3\subseteq
\Sym^2V^2$ (Lemma~\ref{top:lem:R1} and decomposability). Thus $H^2(Y;\Q)=V^2$,
every element of $\Sym^2V^2$ is a cocycle, and the coboundaries of degree $4$
are exactly $\partial V^3$. Since $H^*(\Lambda V,\partial)\cong H^*(Y;\Q)$ as
algebras, the kernel of $\Sym^2H^2(Y;\Q)\to H^4(Y;\Q)$ is
$\Sym^2V^2\cap\partial V^3=\partial V^3$. So the cup-square map is non-injective
if and only if $\partial|_{V^3}\neq0$, that is, if and only if $d_0(Y)=3$;
otherwise $d_0(Y)\ge4$. Now apply Theorem~\ref{top:thm:E}: (1) because
$d_0(Y)\ge3$ always, (2) by part (2b) with $d_0=3$, and (3) by part (1) or
(2a) with $d_0\ge4$.
\end{proof}

In case (2) the bilinear map $B_Y$ is the Whitehead product
$\pi_2(Y)\times\pi_2(Y)\to\pi_3(Y)/\tors$, which is dual to $\partial|_{V^3}$;
it is symmetric, and Corollary~\ref{top:cor:four} uses Theorem~A for it.
Examples: $S^2$, $S^2\vee S^2$, $S^2\times S^2$ and $\CP^2\#\CP^2$ have
threshold four (for the last two $\dim\Sym^2H^2=3>1=\dim H^4$), while for
$\CP^2$ the map $\Sym^2H^2\to H^4$, $x^2\mapsto x^2$, is injective and the
threshold is six (Example~\ref{top:ex:spheres}). The case of $S^2$ and the
decidability for $\dim X\le3$ are due to \v{C}adek, Kr\v{c}\'al, Matou\v{s}ek,
Vok\v{r}\'{\i}nek and Wagner \cite{CKMVW-undec,CKMVW-poly}.

\subsection{Remarks}\label{top:ssec:remarks}

\begin{remark}[Uniformity in $Y$]\label{top:rem:uniformY}
The numerical cutoff is uniform in the input triangulation of $Y$:
Proposition~\ref{top:prop:firstrelation} needs only its rational cup-product
table. In Proposition~\ref{top:prop:reduction} the target and the sphere
representatives are fixed before processing any bilinear instance.
The existential number-ring definition in Theorem~\ref{bil:thm:KP}
suffices for this fixed-target conclusion. Neither the calculation of the
cutoff nor the algorithm below it requires finding such a definition.
\end{remark}

\begin{remark}[On {\cite[\S\S3--4]{Man23}}]\label{top:rem:34}
The decidable half of Theorem~\ref{top:thm:E} is quoted from
\cite[Theorem~A]{Man23}. Two of the general lemmas of \cite[\S3]{Man23} on
power maps of H-spaces, Lemmas~3.4 and~3.6(ii), are stated for arbitrary
simply connected H-spaces of finite type, and in that generality they fail for
even power maps: on $BU$, with the Whitney-sum structure,
$\chi_2^*c_2=2c_2+c_1^2$, which is not divisible by $2$ in $H^4(BU;\Z)$.
In the proof of \cite[Theorem~A]{Man23} these lemmas are applied only to finite
products $H=\prod_iK(\pi_i,i)$ of Eilenberg--MacLane spaces of finitely
generated groups and to $H\times H$, and there they hold. Indeed such an $H$
is, as an H-space, a product of factors $K(\Z,i)$ and $K(\pi,i)$ with $\pi$
finite; by the Künneth and universal coefficient theorems
$H^*(H;\Z)/\tors$ is the tensor product of the lattices
$H^*(K(\Z,i);\Z)/\tors$, each of rank at most one in every degree, on which
$\chi_r$ acts by $r^k$ in degree $ki$; so $H^*(H;\Z)/\tors$ has a basis of
eigenvectors of $\chi_r^*$ with eigenvalues divisible by $r$ in positive
degrees. Theorem~A of \cite{Man23} is therefore unaffected.
\end{remark}

\section{Beyond simply connected targets: Theorem F}\label{bey:sec}

We extend the threshold of Theorem~\ref{top:thm:E} to finite nilpotent
targets, to targets with finite fundamental group, and to equivariant
extension into simply connected complexes with free actions of finite groups.
The decidable side is a finite congruence model
(Theorem~\ref{bey:thm:fcm}): below the threshold, every extension problem is
equivalent to a finite simplicial labelling problem together with an integral
linear system. It avoids effective homology and Manin's H-space machinery
altogether, and it works with local coefficients. The hard side combines
Theorem~A with fat wedges that may have circle factors.

All spaces are compactly generated; simplicial sets are regarded as spaces via
geometric realisation when convenient. For a connected space $Z$ and a local
coefficient system $M$ on $Z$ we write $H^*(Z;M)$ for cohomology with local
coefficients. For a finite simplicial pair $(X,A)$, the \emph{local
cohomological dimension} $\cd_{\mathrm{loc}}(X,A)$ is the least $c$ such that
$H^k(X,A;M)=0$ for all $k>c$ and all local coefficient systems $M$ on $X$. Thus
$\cd(X,A)\le\cd_{\mathrm{loc}}(X,A)\le\dim X$.

\subsection{Nilpotent targets and the statement}\label{bey:ssec:statement}

Let $Y$ be a connected finite complex with $G=\pi_1(Y)$, and let
$I\subset\Z[G]$ be the augmentation ideal. $Y$ is \emph{nilpotent} if $G$ is
nilpotent and, for every $n\ge2$, $I^k\pi_n(Y)=0$ for some $k$. Then every
$\pi_n(Y)$ is finitely generated \cite[Ch.~II]{HMR}, and $Y$ has a minimal
Sullivan model $(\Lambda V,\partial)$ with $V=\bigoplus_{n\ge1}V^n$, $V^1$ dual to
the Malcev Lie algebra of $G$ and $V^n\cong\Hom(\pi_n(Y),\Q)$ for $n\ge2$
\cite{Sul77,BG76}, \cite{FHT2}. Put
\[
d_0(Y)=\min\{n\ge1:\partial|_{V^n}\neq0\}\in\{1,2,\dots\}\cup\{\infty\}.
\]
For simply connected $Y$ this is the number of Section~\ref{top:sec}.

\begin{fact}[{\cite[\S\S2, 8, 10]{Sul77}, \cite{BG76}, \cite[Ch.~II]{HMR}}]\label{bey:fact:nil}
Let $Y$ be a connected nilpotent finite complex with minimal model
$(\Lambda V,\partial)$.
\begin{enumerate}
\item[(a)] $\partial|_{V^1}=0$ if and only if the Malcev completion of $G$ is
abelian, if and only if $[G,G]$ is finite.
\item[(b)] Suppose $\partial|_{V^1}=0$ and $n\ge2$. For $\eta\in V^n$, the
component of $\partial\eta$ outside $\Lambda V^{<n}$ lies in $V^1\cdot V^n$,
and it vanishes for all $\eta\in V^n$ if and only if $G$ acts trivially on
$\pi_n(Y)\otimes\Q$.
\item[(c)] Suppose $\partial=0$ on $V^{<D}$ for some $D\ge2$. Put
$\Pi_1=G^{ab}\otimes\Q$ and $\Pi_j=\pi_j(Y)\otimes\Q$. Then there is a map
$\rho\colon Y\to\prod_{j=1}^{D-1}K(\Pi_j,j)$ inducing on $\pi_j$, $1\le j\le D-1$,
the canonical maps $G\to\Pi_1$ and $\pi_j(Y)\to\Pi_j$.
\end{enumerate}
\end{fact}

Part (b) holds because a decomposable element of degree $n+1$ that involves a
generator of degree $n$ is a product of that generator with one of degree
$1$, and the $V^1\cdot V^n$ part of $\partial$ is dual to the linearised action
of the Malcev completion of $G$ on $\pi_n(Y)\otimes\Q$. Part (c) is the
rational Postnikov section $(Y_\Q)_{D-1}$, whose minimal model is
$(\Lambda V^{<D},0)$; it is a product of rational Eilenberg--MacLane spaces, and
$Y\to Y_\Q$ induces the Malcev completion on $\pi_1$ and $-\otimes\Q$ on higher
homotopy \cite{HMR,BG76}.

For a finite connected nilpotent $Y$ with $d_0(Y)\ge2$, the group $G$ is
virtually abelian; if moreover $d_0(Y)\ge3$ then $G$ acts trivially on
$\pi_2(Y)\otimes\Q$, and in general $G$ acts trivially on $\pi_n(Y)\otimes\Q$
for $2\le n<d_0(Y)$ (Fact~\ref{bey:fact:nil}(b)).

\begin{theorem}[Theorem~F]\label{bey:thm:F}
Let $Y$ be a connected finite simplicial complex.
\begin{enumerate}
\item \emph{(Nilpotent targets.)} Let $Y$ be nilpotent and $d_0=d_0(Y)$.
\begin{enumerate}
\item[(a)] If $2\le d_0<\infty$, then $\EXT(Y)$ restricted to instances with
$\cd(X,A)\le d_0$, in particular with $\dim X\le d_0$, is decidable.
If $d_0=1$, every instance with $\cd(X,A)\le1$ is a yes-instance.
\item[(b)] If $d_0<\infty$, there are a finite wedge $A_Y$ of spheres and
circles and a simplicial map $f_Y\colon A_Y\to Y$ such that
$\EXT(Y;A_Y,f_Y)$, restricted to $\dim X=\cd(X,A_Y)=d_0+1$, is
$\Sigma^0_1$-complete.
\item[(c)] If $d_0=\infty$, then $\EXT(Y)$ is decidable.
\end{enumerate}
\item \emph{(Finite fundamental group.)} Let $\pi_1(Y)$ be finite, with
universal cover $\tilde Y$, and $\tilde d_0=d_0(\tilde Y)$. If
$\tilde d_0<\infty$, then $\EXT(Y)$ restricted to
$\cd_{\mathrm{loc}}(X,A)\le\tilde d_0$ is decidable, and there is a fixed pair
$(A_Y,f_Y)$, with $A_Y$ a wedge of spheres, such that $\EXT(Y;A_Y,f_Y)$
restricted to simply connected $X$ with $\dim X=\cd(X,A_Y)=\tilde d_0+1$ is
$\Sigma^0_1$-complete. If $\tilde d_0=\infty$, then $\EXT(Y)$ is decidable.
\item \emph{(Free actions.)} Let a finite group $G$ act freely and simplicially
on a simply connected finite simplicial complex $\tilde Y$, and put
$\tilde d_0=d_0(\tilde Y)$. Then $G$-equivariant extension into $\tilde Y$,
from finite free $G$-pairs $(X,A)$, is decidable for
$\cd_{\mathrm{loc}}(X/G,A/G)\le\tilde d_0$ (on all such pairs if
$\tilde d_0=\infty$), and if
$\tilde d_0<\infty$ it is $\Sigma^0_1$-complete on pairs with
$\dim X=\cd(X,A)=\tilde d_0+1$, with a fixed equivariant pair.
\end{enumerate}
\end{theorem}

In each case the threshold is sharp: decidable at $\dim\le d_0$ and
$\Sigma^0_1$-complete at $\dim=\cd=d_0+1$ (with $\tilde d_0$ in (2) and (3)).
For nilpotent $Y$ with $2\le d_0<\infty$, $d_0+1$ is also the degree of the
first relation in $H^*(Y;\Q)$ among cohomology indecomposables. To see this,
choose the first generator with nonzero differential in a Sullivan basis
ordered by degree and then by the minimal-model filtration. Its differential
is a nonzero polynomial in closed generators. In lower degrees there are no
boundaries, and all classes are generated freely in that range by the
closed generators. In (3), free $G$-complexes are given so
that $X/G$ and $\tilde Y/G$ are simplicial complexes and the quotient maps are
simplicial (two barycentric subdivisions achieve this).

\begin{remark}[Scope]\label{bey:rem:scope}
For simply connected $Y$, Theorem~\ref{top:thm:E}(1) gives one algorithm on
all inputs when $d_0=\infty$. The finite tables of
Theorem~\ref{bey:thm:fcm} depend on the dimension bound. In the unbounded
cases of Theorem~F we instead use the finite no-instance witnesses of
Theorem~\ref{top:thm:finitewitness}, together with enumeration of positive
instances.
Restrictions by $\cd_{\mathrm{loc}}$ are promise problems: the algorithm is
correct on every instance satisfying the bound. We do not claim that
$\cd_{\mathrm{loc}}(X,A)$ is computable; the restriction to $\dim X\le D$ is a
decidable set of instances.
\end{remark}

\subsection{The finite congruence model}\label{bey:ssec:fcm}

\subsubsection*{Setting}
Fix a finite group $G$, an integer $D\ge2$ and finitely generated free abelian
groups $L_1,\dots,L_{D-1}$ with $G$-actions by automorphisms (some $L_j$ may
be $0$). For an abelian group $\Lambda$ let $K(\Lambda,j)$ be the simplicial
abelian group whose $n$-simplices are the normalised $j$-cocycles
$Z^j(\Delta^n;\Lambda)$; it is a minimal Kan complex of type $(\Lambda,j)$
\cite[\S V.23]{May-SO}. Put
\[
\begin{aligned}
 K &= \prod_{j=1}^{D-1}K(L_j,j), & K_m &= \prod_{j=1}^{D-1}K(L_j/mL_j,j),\\
 B &= EG\times_GK, & B_m &= EG\times_GK_m,
\end{aligned}
\]
where $EG$ is the simplicial set with $n$-simplices $G^{n+1}$, $G$ acts
diagonally (freely on $EG$), and $r_m\colon B\to B_m$ is induced by reduction
modulo $m$. For $m\mid m'$ let $r_{m',m}\colon B_{m'}\to B_m$ be the reduction,
so $r_m=r_{m',m}r_{m'}$.

\begin{lemma}\label{bey:lem:Bm}
\textup{(a)} $B$ and $B_m$ are Kan complexes, $B_m$ has finitely many
simplices in each degree, and the projections $EG\times K\to B$,
$EG\times K_m\to B_m$ are $G$-coverings forming a pull-back square over $r_m$.
\textup{(b)} $r_m$ is a Kan fibration. Its fibre over the base vertex is
$K(mL):=\prod_jK(mL_j,j)$, which we identify with $K$ by division by $m$;
under these identifications, for $m\mid m'$, the map of fibres induced by
$r_{m',m}$ is multiplication by $m'/m$ on $K$.
\textup{(c)} $\pi_1(B)$ is an extension of $G$ by $L_1$ (the latter normal,
with $G$ acting by the given action), $\pi_j(B)=L_j$ for $2\le j\le D-1$, and
$\pi_j(B)=0$ for $j\ge D$. Each $B_m$ is connected with finite homotopy
groups vanishing in degrees $\ge D$, and $\pi_1(B)\to\pi_1(B_m)$ is onto with
kernel $mL_1$.
\end{lemma}

\begin{proof}
(a) $EG$ is a Kan complex (the nerve of a contractible groupoid), $K$ and $K_m$
are simplicial groups, hence Kan, and so are the products. A quotient of a
Kan complex by a free simplicial action of a discrete group is a Kan complex,
and the quotient map is a covering, because horns and simplices lift uniquely
through coverings once one vertex is lifted. Finiteness is clear. The square
is a pull-back because $EG\times K\to EG\times K_m$ is $G$-equivariant
between free $G$-simplicial sets.
(b) Reduction $Z^j(\Delta^n;L)\to Z^j(\Delta^n;L/m)$ is onto: a lift $c$ of a
cocycle modulo $m$ has $\delta c\in mC^{j+1}(\Delta^n;L)$, and
$\delta c/m$ is a cocycle of positive degree on a simplex, hence $\delta e$ for
some $e$, so that $c-me$ is a cocycle lifting the given one. Thus
$K\to K_m$ is a surjective homomorphism of simplicial groups, hence a Kan
fibration \cite[Lemma~I.3.4]{GJ}, with kernel $K(mL)$; so is
$EG\times K\to EG\times K_m$, and Kan fibrations descend along the pull-back
square of (a), since a lifting problem for $r_m$ lifts to the coverings. The
fibre and the effect of $r_{m',m}$ follow from $K(m'L)\subseteq K(mL)$ and
$x\mapsto m'x=(m'/m)\cdot mx$.
(c) Use the coverings of (a), the homotopy groups of $K$ and $K_m$, and the
exact sequence of the fibration $r_m$: $\pi_1(K(mL))=mL_1\to\pi_1(B)$ is
injective with image $mL_1\subseteq L_1$, so $\pi_2(B_m)\to\pi_1(K(mL))$ is
zero and $\pi_1(B)\to\pi_1(B_m)$ is onto with kernel $mL_1$.
\end{proof}

\begin{lemma}[Rescaling]\label{bey:lem:rescale}
Let $M$ be a finite abelian group and $b\ge1$. There is $s\ge1$ such that
multiplication $[s]\colon K\to K$ induces zero on $\tilde H^t(K;M)$ for
$1\le t\le b$.
\end{lemma}

\begin{proof}
For $\Lambda$ finitely generated, $H^*(K(\Lambda,j);\F_p)$ is finite-dimensional
in each degree \cite{Ser51}, so $H=H^*(K;\F_p)$ is a connected graded
commutative Hopf algebra of finite type, with coproduct induced by the group
law $\mu$ of $K$. For simplicial maps $f,g\colon K\to K$, the pointwise sum
$f+g=\mu\circ(f\times g)\circ\Delta$ satisfies $(f+g)^*=f^*\ast g^*$ for the
convolution product $\ast$ on $\End(H)$. Write the identity as $u+\bar\iota$,
where $u$ is the projection onto $H^0$ (the unit for $\ast$) and $\bar\iota$
vanishes on $H^0$. Then $[N]^*=(u+\bar\iota)^{\ast N}=\sum_k\binom Nk\bar\iota^{\ast k}$,
and for $N=p^e$ this is $u+\bar\iota^{\ast N}$ modulo $p$. Now
$\bar\iota^{\ast N}(x)$ is obtained from the iterated coproduct of $x$ by
applying $\bar\iota$ to each of the $N$ tensor factors and multiplying; every
summand of the iterated coproduct of $x$ with $\deg x<N$ has a factor of degree
$0$, which $\bar\iota$ kills. So $[p^e]^*=0$ on $\tilde H^t(K;\F_p)$ for
$t<p^e$. For general $M$ induct on $|M|$ using an exact sequence
$0\to M'\to M\to\Z/p\to0$: if $[s'']$ kills $\tilde H^t(K;\Z/p)$ and $[s']$ kills
$\tilde H^t(K;M')$ for $t\le b$, then for $x\in\tilde H^t(K;M)$ the class
$[s'']^*x$ comes from $\tilde H^t(K;M')$, so $[s's'']^*x=[s']^*[s'']^*x=0$.
\end{proof}

\begin{lemma}[Colimit]\label{bey:lem:colim}
Let $m_0\ge1$ and let $M$ be a local system of finite abelian groups on
$B_{m_0}$; pull it back to $B_m$ ($m_0\mid m$) and to $B$. Then for every
$k$ the maps $r_m^*$ induce an isomorphism
\[
\colim_{m_0\mid m}H^k(B_m;M)\xrightarrow{\ \cong\ }H^k(B;M),
\]
the colimit being over the multiples of $m_0$ ordered by divisibility.
\end{lemma}

\begin{proof}
For $m_0\mid m$ consider the Serre spectral sequence with local coefficients of
the fibration $r_m$ \cite[Ch.~XIII]{Whi78},
$E_2^{s,t}(m)=H^s(B_m;\mathcal H^t(m))\Rightarrow H^{s+t}(B;M)$, where
$\mathcal H^t(m)$ is the local system of the cohomology of the fibres. The
fibres of $r_m$ map to points of $B_{m_0}$, so $M$ is constant on them and
$\mathcal H^t(m)_x=H^t(K;M_x)$. For $m\mid m'$ the commutative triangle
$r_m=r_{m',m}r_{m'}$ is a map of fibrations over $r_{m',m}$ which is the identity
on total spaces; it induces a morphism of spectral sequences
$E_r(m)\to E_r(m')$ which on abutments is the identity of $H^*(B;M)$, on
$E_2^{s,0}$ is $r_{m',m}^*$, and on the coefficients $\mathcal H^t$ is induced
by the map of fibres, which is $[m'/m]$ (Lemma~\ref{bey:lem:Bm}(b)). Fix $k$.
By Lemma~\ref{bey:lem:rescale} there is $s$ with $[s]^*=0$ on $H^t(K;M_x)$ for
$1\le t\le k$; if $s\mid m'/m$ then $[m'/m]^*=0$ there, so the morphism
$E_2^{*,t}(m)\to E_2^{*,t}(m')$ vanishes for $1\le t\le k$. Filtered colimits
are exact, so in the colimit spectral sequence $E_r^{s,t}=0$ for $1\le t\le k$
and all $r\ge2$. Hence in total degree $k$ the colimit $E_\infty$ is concentrated
in $E_\infty^{k,0}$, and no differential enters or leaves $E_r^{k,0}$ (sources
of incoming differentials lie in rows $1\le t\le k-1$). Since the fibres are
connected, $E_2^{k,0}(m)=H^k(B_m;M)$, and the edge map is $r_m^*$. As the
filtration of $H^k(B;M)$ is finite and the abutment is constant, the edge maps
induce $\colim_mH^k(B_m;M)\cong\colim_mE_\infty^{k,0}(m)\cong H^k(B;M)$.
\end{proof}

A space is \emph{$\pi$-finite} if it has finitely many path components and, at
every base point, finitely many nonzero homotopy groups, all finite.

\begin{lemma}\label{bey:lem:pifinite}
Let $F$ be $\pi$-finite with $\pi_j(F)=0$ for $j\ge D$. Then
$C=B\hAut(F)$ is a connected $\pi$-finite space with $\pi_j(C)=0$ for $j>D$.
\end{lemma}

\begin{proof}
$\pi_1(C)=\pi_0\hAut(F)$ and $\pi_j(C)=\pi_{j-1}(\hAut(F),\mathrm{id})$ for
$j\ge2$, and $\hAut(F)$ is a union of components of the mapping space
$\mathrm{Map}(F,F)$. Let $Z,W$ be connected $\pi$-finite spaces. A connected
$\pi$-finite space has finite cohomology in each degree with every local system
of finite abelian groups: its universal cover has finitely many nonzero
homotopy groups, all finite, hence finite homology in positive degrees
\cite{Ser53}, and the Cartan--Leray spectral sequence of the finite group
$\pi_1$ finishes the argument. Maps to the first Postnikov stage of $W$
have components indexed by conjugacy classes of homomorphisms of finite
fundamental groups. The components are aspherical with fundamental groups
the centralisers of the images. Induction over the higher stages, whose
fibres $K(\pi_n(W),n)$ are classified by $k$-invariants
in cohomology with local coefficients \cite[Ch.~IX]{Whi78}, shows that $[Z,W]$
is finite and that every component of $\mathrm{Map}(Z,W)$ has finite homotopy
groups, vanishing above the top degree of $W$: at each stage the set of lifts
of a map up to vertical homotopy is a quotient of a finite cohomology group
$H^n(Z;\pi_n(W))$, and the fibres of
$\mathrm{Map}(Z,W_n)\to\mathrm{Map}(Z,W_{n-1})$ are spaces of sections with
homotopy groups $H^{n-i}(Z;\pi_n(W))$. Applying this to the finitely many pairs
of components of $F$ gives the claim, with $\pi_{j-1}(\hAut(F))=0$ for
$j-1\ge D$.
\end{proof}

\begin{lemma}[Descent]\label{bey:lem:descent}
Let $C$ be a connected $\pi$-finite space. Every map $\varphi\colon B\to C$ is
homotopic to $\psi\circ r_m$ for some $m\ge1$ and some map $\psi\colon B_m\to C$.
\end{lemma}

\begin{proof}
Let $C\to\dots\to C_n\to C_{n-1}\to\dots\to C_1=K(\pi_1(C),1)$ be the Postnikov
tower of $C$; $C\to C_N$ is an equivalence for $N$ large, and
$C_n\to C_{n-1}$ is a fibration with fibre $K(\pi_n(C),n)$ classified by a
$k$-invariant $k_n\in H^{n+1}(C_{n-1};\pi_n(C))$ with local coefficients
\cite[Ch.~IX]{Whi78}, \cite[\S VI.5]{GJ}. Let $\varphi_n$ be the composite
$B\to C\to C_n$. We show by induction on $n$ that $\varphi_n\simeq\psi_n r_m$
for some $m$ and $\psi_n\colon B_m\to C_n$.

\emph{$n=1$.} $\varphi_1$ is determined up to homotopy by a homomorphism
$h\colon\pi_1(B)\to\pi_1(C)$ (up to conjugation). Since $\pi_1(C)$ is finite,
$h|_{L_1}$ has kernel of finite index, which contains $mL_1$ for some $m$; by
Lemma~\ref{bey:lem:Bm}(c), $h$ factors through $\pi_1(B_m)=\pi_1(B)/mL_1$, and
the factorisation is realised by a map $\psi_1\colon B_m\to K(\pi_1(C),1)$.

\emph{Inductive step.} Suppose $\varphi_{n-1}\simeq\psi_{n-1}r_m$. The obstruction
to lifting $\psi_{n-1}$ to $C_n$ is $o=\psi_{n-1}^*k_n\in H^{n+1}(B_m;M)$ with
$M=\psi_{n-1}^*\pi_n(C)$, a local system of finite groups on $B_m$. Since
$r_m^*o=\varphi_{n-1}^*k_n=0$ ($\varphi_{n-1}$ lifts to $\varphi_n$),
Lemma~\ref{bey:lem:colim} (with $m_0=m$) gives $m'$, a multiple of $m$, with
$r_{m',m}^*o=0$; so $\psi_{n-1}r_{m',m}$ lifts to $\psi'\colon B_{m'}\to C_n$. By the
homotopy lifting property, $\varphi_n$ is homotopic to a map $\varphi'_n$ over
$\psi_{n-1}r_m$. Then $\varphi'_n$ and $\psi'r_{m'}$ are two lifts of the same map
$B\to C_{n-1}$, so they differ, up to vertical homotopy, by the action of a
class $\delta\in H^n(B;r_m^*M)$ \cite[Ch.~VI]{Whi78}; this action is
natural in the source. By Lemma~\ref{bey:lem:colim}, $\delta=r_{m''}^*\delta''$ for
a multiple $m''$ of $m'$ and some $\delta''\in H^n(B_{m''};M)$. Put
$\psi_n=\delta''\cdot(\psi'r_{m'',m'})$. By naturality,
$\psi_nr_{m''}\simeq\delta\cdot(\psi'r_{m'})\simeq\varphi'_n\simeq\varphi_n$.
\end{proof}

\begin{theorem}[Finite congruence model]\label{bey:thm:fcm}
Let $Y$ be a connected finite simplicial complex, regarded as a simplicial set
by an ordering of its vertices, and let $q\colon Y\to B$ be a simplicial map
whose homotopy fibre $F_0$ is such that $\pi_0(F_0)$ is finite and
$\pi_j(F_0,x)$ is finite for $1\le j\le D-1$ and every $x$. Then there are an
integer $m\ge1$, a Kan complex $E$ with finitely many simplices in each degree
that is $(D+1)$-coskeletal, a simplicial map $p\colon E\to B_m$, and a
simplicial map $e=(e_B,e_E)\colon Y\to P':=B\times_{B_m}E$, such that for every
finite simplicial pair $(X,A)$ with $\cd_{\mathrm{loc}}(X,A)\le D$ and every
simplicial $f\colon A\to Y$ the following are equivalent:
\begin{enumerate}
\item[(i)] $f$ extends to a continuous map $X\to Y$;
\item[(ii)] there are a simplicial map $a\colon X\to E$ with $a|_A=e_Ef$ and a
simplicial map $\beta\colon X\to B$ with $\beta|_A=e_Bf$ and $r_m\beta=pa$.
\end{enumerate}
Consequently $\EXT(Y)$ restricted to $\cd_{\mathrm{loc}}(X,A)\le D$ is
decidable. If $Y$ is nilpotent, the equivalence and algorithm also hold for
$\cd(X,A)\le D$.
\end{theorem}

\begin{proof}
\emph{Step 1: truncation.} Let $e_0\colon Y\to P_{D-1}Y$ be the Postnikov
section. Since $B$ is $(D-1)$-truncated, $q$ factors up to homotopy through
$P_{D-1}Y$. Replace the resulting map to $B$ by a fibration $P\to B$, with
fibre $F$ \cite[Theorem~4.71]{Hatcher}. The homotopy sequences identify
$\pi_0(F)$ with the cosets of $\im(\pi_1(Y)\to\pi_1(B))$ and, at each
corresponding base point, $\pi_j(F)$ with $\pi_j(F_0)$ for $1\le j<D$.
Both $P$ and $B$ are $(D-1)$-truncated, so $\pi_j(F)=0$ for $j\ge D$.
Thus $F$ is $\pi$-finite, including the case of a disconnected fibre.

\emph{Step 2: descent.} Fibrations over the connected space $B$ with fibre
homotopy equivalent to $F$ are classified, up to fibre homotopy equivalence,
by homotopy classes of maps $B\to B\hAut(F)$ \cite{Sta63b,May75}. By
Lemma~\ref{bey:lem:pifinite} and Lemma~\ref{bey:lem:descent}, the classifying map
of $\varpi$ is homotopic to $c\circ r_m$ for some $m$ and $c\colon B_m\to
B\hAut(F)$. Let $E_0\to B_m$ be the fibration classified by $c$. Then $P$ is
fibre homotopy equivalent over $B$ to the homotopy pull-back of $E_0$ along
$r_m$. The space $E_0$ is $\pi$-finite with $\pi_j(E_0)=0$ for $j\ge D$, by the
exact sequence and Lemma~\ref{bey:lem:Bm}(c).

\emph{Step 3: finite models.} A $\pi$-finite space has a minimal Kan model with
finitely many simplices in each degree
\cite[Lemma~7.2.4 and Corollary~7.2.6]{BH-pro}. Let $E'$ be such a model of $E_0$ and
$E=\cosk_{D+1}E'$. Since $E'$ is Kan with $\pi_j=0$ for $j\ge D$, the map
$E'\to E$ is a weak equivalence of Kan complexes \cite[\S VI.3]{GJ}, and $E$ has
finitely many simplices in each degree, since an $n$-simplex of $E$ is a map
$\sk_{D+1}\Delta^n\to E'$. Since $B_m$ is Kan, the projection is represented by
a simplicial map $p\colon E\to B_m$. Put $P'=B\times_{B_m}E$. Because $r_m$ is a
Kan fibration (Lemma~\ref{bey:lem:Bm}(b)), $P'$ is a homotopy pull-back, so
$P'\simeq P$ over $B$; and $P'$ is a Kan complex, as $P'\to E$ is a Kan
fibration and $E$ is Kan. Finally the composite $Y\to P\simeq P'$ is represented
by a simplicial map $e=(e_B,e_E)\colon Y\to P'$; it induces isomorphisms on
$\pi_j$ for $j<D$ and a surjection on $\pi_D$, and $\pi_j(P')=0$ for $j\ge D$.

\emph{Step 4: (i)$\Leftrightarrow$(ii).} Simplicial maps $X\to P'$ are exactly the
pairs $(\beta,a)$ in (ii). If $F\colon X\to Y$ extends $f$, then $e\circ F$ extends
$ef$ continuously; since $P'$ is Kan and $A\subseteq X$ is a cofibration, $ef$
then extends to a simplicial map $X\to P'$ \cite[\S I.11]{GJ}. Conversely let
$\Phi\colon X\to P'$ be a simplicial map extending $ef$. Let $\Psi$ be the
homotopy fibre of $e$. From the exact sequence and the properties of $e$,
$\Psi$ is $(D-1)$-connected and $\pi_j(\Psi)\cong\pi_j(Y)$ for $j\ge D$. Lifting
$|\Phi|$ through the mapping-path fibration of $e$ rel $A$ is a problem in the
Moore--Postnikov tower of $e$,
whose stages have fibres $K(\pi_j(Y),j)$, $j\ge D\ge2$, and twisted
$k$-invariants; the obstructions lie in $H^{j+1}(X,A;\mathcal M_j)$ for local
systems $\mathcal M_j$ on $X$, $j\ge D$ \cite[Chs.~VI, IX]{Whi78}. They vanish
when $\cd_{\mathrm{loc}}(X,A)\le D$. For nilpotent $Y$ with $\cd(X,A)\le D$,
the same conclusion holds: $e$ induces an isomorphism on $\pi_1$, so the
fibre identification $\pi_j(\Psi)\cong\pi_j(Y)$ transports the usual
nilpotent action of $\pi_1(Y)$. On each source component the local system
therefore has a finite filtration by augmentation powers with constant
successive quotients. The long exact sequences for this filtration give
$H^t(X,A;\mathcal M_j)=0$ for $t>D$. Since $X$ is finite-dimensional,
finitely many lifting stages suffice. The relative lift through the
mapping-path fibration extends the canonical lift on $A$ given by $f$ and
constant paths. Its projection to $Y$ is an extension of $f$.

\emph{Step 5: the finite test.} All of $m$, $E$ up to degree $D+1$, $p$ on
those simplices, and the values of $e$ on the nondegenerate simplices of
the fixed finite complex $Y$ are finite data. Since $E$ is
$(D+1)$-coskeletal, a simplicial map $X\to E$ is the same as a simplicial map
$\sk_{D+1}X\to E$, and there are finitely many with prescribed restriction to
$\sk_{D+1}A$; enumerate them, keeping those $a$ that agree with $e_Ef$ on $A$.
For each $a$, put $\psi=pa\colon X\to B_m$, and let $\hat X\to X$ be the pull-back
of the $G$-covering $EG\times K_m\to B_m$ along $\psi$; it is a finite free
$G$-simplicial set, computable from $\psi$, with an equivariant map
$\hat\psi=(\hat\psi_{EG},\hat\psi_K)\colon\hat X\to EG\times K_m$. By the
pull-back square of Lemma~\ref{bey:lem:Bm}(a), simplicial maps $\beta\colon X\to B$
with $r_m\beta=\psi$ correspond to $G$-equivariant maps $\hat X\to K$ lifting
$\hat\psi_K$, that is, to tuples of $G$-equivariant normalised cocycles
$z_j\in Z^j(\hat X;L_j)$ with $z_j\equiv\hat\psi_{K,j}\pmod m$. Only the
covering and labels through dimension $D$ are needed for those cocycles
and their coboundaries. The condition
$\beta|_A=e_Bf$ prescribes the $z_j$ on the preimage $\hat A$ of $A$. Writing
$z_j=u_j+mw_j$ with $u_j$ any integral lift of $\hat\psi_{K,j}$ that agrees with
the prescribed values on $\hat A$ (they are congruent to $\hat\psi_{K,j}$ there),
the conditions on $w_j$ (cocycle, equivariance, vanishing on $\hat A$) form a
finite system of linear equations over $\Z$, whose solvability is decided by
the Smith normal form \cite{KB79}. Answer yes if and only if some $a$ passes.
Step~4 proves correctness under the stated dimension promises.
\end{proof}

\begin{proposition}\label{bey:prop:covers}
Let $Y$ be a connected finite simplicial complex with a finite regular
covering $\hat Y\to Y$ with deck group $G$, such that $\hat Y$ is nilpotent
and its minimal model satisfies $\partial=0$ on $V^{<D}$, $D\ge2$. Then there are
$G$-lattices $L_1,\dots,L_{D-1}$ and a simplicial map $q\colon Y\to B$ satisfying
the hypotheses of Theorem~\ref{bey:thm:fcm}. In particular $\EXT(Y)$
restricted to $\cd_{\mathrm{loc}}(X,A)\le D$ is decidable.
\end{proposition}

\begin{proof}
Let $N=\pi_1(\hat Y)$, a normal subgroup of $\Gamma=\pi_1(Y)$ with
$\Gamma/N=G$. Since $\partial|_{V^1}=0$, $[N,N]$ is finite
(Fact~\ref{bey:fact:nil}(a)); hence the torsion elements of $N$ form a finite
normal subgroup $T_N$ and $N/T_N$ is free abelian of finite rank (the preimage
of the torsion of $N^{ab}$ is finite and consists of the torsion elements).
Put $L_1=N^{ab}/\tors=N/T_N$ and $L_j=\pi_j(\hat Y)/\tors$ for $2\le j\le D-1$.
By Fact~\ref{bey:fact:nil}(b), $N$ acts trivially on $\pi_j(\hat Y)\otimes\Q$ for
$j<D$, hence trivially on $L_j$; so the action of $\Gamma$ on
$\pi_j(Y)=\pi_j(\hat Y)$ and, by conjugation, on $L_1$, induces actions of $G$ on
the $L_j$.

By Fact~\ref{bey:fact:nil}(c) applied to $\hat Y$ there are classes
$\xi_j\in H^j(\hat Y;L_j\otimes\Q)$ ($1\le j\le D-1$) such that
$\langle\xi_j,h(w)\rangle=\bar w$ for $w\in\pi_j(\hat Y)$ (resp.\ $w\in N$), where
$h$ is the Hurewicz map and $\bar w$ the image in $L_j\otimes\Q$. As $\hat Y$
is finite, there are $N_0\ge1$ and classes $x_j\in H^j(\hat Y;L_j)$ with
$x_j\otimes1=N_0\xi_j$; since $L_j$ is torsion-free,
$\langle x_j,h(w)\rangle=N_0\bar w\in L_j$. Order the vertices of $Y$ and lift the
order to $\hat Y$; choose normalised cocycles $c_j$ representing $x_j$ and put
$\tilde c_j(\sigma)=\sum_{g\in G}g\cdot c_j(g^{-1}\sigma)$. These are
$G$-equivariant cocycles and define a $G$-equivariant simplicial map
$\tilde q\colon\hat Y\to K$. Since the Hurewicz image of a free homotopy class is
well defined and the $G$-action on $L_j$ is induced by the deck
transformations, $\tilde q$ induces on $\pi_j$ the map
$w\mapsto\sum_gg\cdot N_0\overline{g^{-1}w}=|G|N_0\,\bar w$. The map
$\mathrm{id}\times\tilde q$ induces $EG\times_G\hat Y\to B$, and
$EG\times_G\hat Y\to\hat Y/G=Y$ is a weak equivalence; as $B$ is Kan, the
composite of a homotopy inverse with this map is represented by a simplicial
map $q\colon Y\to B$.

On homotopy groups, $q$ is compatible with the extensions
$1\to N\to\Gamma\to G\to1$ and $1\to L_1\to\pi_1(B)\to G\to1$, inducing the
identity on $G$ and $|G|N_0$ times the projection $N\to L_1$; and for
$2\le j\le D-1$ it induces $|G|N_0$ times the projection
$\pi_j(Y)\to L_j$. These maps have finite kernels (the torsion subgroups,
which are finite since $T_N$ is finite and the $\pi_j(\hat Y)$ are finitely
generated) and images of finite index. From the exact sequence of the
homotopy fibre $F_0$ of $q$: $\pi_0(F_0)\cong\pi_1(B)/\im\pi_1(Y)$ is finite, and
for $1\le j\le D-1$ the group $\pi_j(F_0,x)$ is an extension of
$\ker(\pi_j(Y)\to\pi_j(B))$ by a quotient of $\coker(\pi_{j+1}(Y)\to\pi_{j+1}(B))$,
both finite (for $j=D-1$ use $\pi_D(B)=0$). The same holds at every base point,
since all components of $F_0$ give the same exact sequence up to change of
base points in $Y$ and $B$. Theorem~\ref{bey:thm:fcm} applies.
\end{proof}

\subsection{The hard side for nilpotent targets}\label{bey:ssec:nilhard}

Let $Y$ be a connected finite nilpotent complex with $d=d_0(Y)<\infty$ and
$G=\pi_1(Y)$. There are three cases.
\begin{enumerate}
\item[(N1)] $d=1$: $G$ is not virtually abelian (Fact~\ref{bey:fact:nil}(a)).
\item[(N2)] $d\ge2$ and $G$ acts nontrivially on $\pi_d(Y)\otimes\Q$.
\item[(N3)] $d\ge2$, $G$ acts trivially on $\pi_n(Y)\otimes\Q$ for all $2\le n\le d$,
and $\partial V^d\subseteq\Lambda V^{<d}$ is nonzero.
\end{enumerate}
They are exhaustive: if $d\ge2$, then $G$ is virtually abelian and acts
trivially on $\pi_n(Y)\otimes\Q$ for $2\le n<d$, and by
Fact~\ref{bey:fact:nil}(b) either the $V^1\cdot V^d$ part of $\partial V^d$ is
nonzero, which is (N2), or $\partial V^d\subseteq\Lambda V^{<d}$, which is (N3).
Only the rational action through degree $d$ enters; the action on higher
homotopy groups is irrelevant.

\begin{proposition}[Case N1]\label{bey:prop:N1}
In case \textup{(N1)} there is a fixed wedge of circles $A_Y$ with a map
$f_Y\colon A_Y\to Y$ such that $\EXT(Y;A_Y,f_Y)$ restricted to
$\dim X=\cd(X,A_Y)=2$ is $\Sigma^0_1$-complete.
\end{proposition}

\begin{proof}
Let $A_Y$ be a wedge of circles mapping to generators of $G$. A finite system
of equations over $G$ with constants, written as words in unknowns and the
generators, becomes the complex $X$ obtained from $A_Y\vee\bigvee_iS^1_{x_i}$
by attaching one $2$-cell along each word, plus one $2$-cell along a constant
loop; $f_Y$ extends over $X$ if and only if the system is solvable, and
$H_2(X,A_Y)\neq0$, so $\cd(X,A_Y)=2$. By \cite[Theorem~4.6]{GMO-solv} some ring
of algebraic integers $\cO$ is existentially interpretable in $G$, so that
$\HTP(\cO)$ many-one reduces to equations over $G$; $\Z$ is Diophantine in $\cO$
(Theorem~\ref{bil:thm:KP}(2)), so $\HTP(\Z)$ reduces to $\HTP(\cO)$; and
$\HTP(\Z)$ is $\Sigma^0_1$-complete \cite{Mat70,Dav73}. Membership in
$\Sigma^0_1$ is Lemma~\ref{top:lem:ce}.
\end{proof}

\begin{proposition}[Case N2]\label{bey:prop:N2}
In case \textup{(N2)} there are a fixed wedge $A_Y$ of circles and
$d$-spheres and a map $f_Y\colon A_Y\to Y$ such that $\EXT(Y;A_Y,f_Y)$
restricted to $\dim X=\cd(X,A_Y)=d+1$ is $\Sigma^0_1$-complete.
\end{proposition}

\begin{proof}
Let $\pi=\pi_d(Y)$, $t=E(\pi)$ the exponent of its torsion subgroup, and
$L=t\pi$, a free abelian $\Z[G]$-submodule of finite rank. Since $G$ acts
nontrivially on $\pi\otimes\Q=L\otimes\Q$, $IL\neq0$; since $Y$ is nilpotent,
$I^kL=0$ for some $k$. Let $s\ge1$ be maximal with $I^sL\neq0$ and put
$U=\{u\in L:I^2u=0\}$. Then $I^{s-1}L\subseteq U$ and $IU\supseteq I^sL\neq0$. For
$u\in U$ the map $\gamma\mapsto(\gamma-1)u$ is a homomorphism $G\to L$, since
$(\gamma\delta-1)u=(\gamma-1)u+(\delta-1)u+(\gamma-1)(\delta-1)u$; as $L$ is
torsion-free it factors through $\bar G=G^{ab}/\tors\cong\Z^{m}$. Hence
\[
B\colon\bar G\times U\to L,\qquad B([\gamma],u)=(\gamma-1)u,
\]
is a bilinear map of free abelian groups of finite rank, and it is nonzero
because $IU\neq0$ and $I$ is generated as a left ideal by the elements
$\gamma-1$. By Theorem~\ref{bil:thm:A}, $\QBLIN(B)$ is $\Sigma^0_1$-complete.

Let $g_1,\dots,g_\ell$ generate $G$ and let $e_1,\dots,e_p$ be a basis of $L$.
Take $A_Y$ to be a wedge of circles $C_1,\dots,C_\ell$ mapping to loops
representing the $g_l$ and of $d$-spheres $T_1,\dots,T_p$ mapping to
representatives of the $e_k$, with wedge point $x_0\mapsto y_0$. Note that
$I^2u=0$ if and only if $(g_l-1)(g_{l'}-1)u=0$ for all $l,l'$.
Indeed, the latter condition makes each $(g_{l'}-1)u$ invariant under the
generators, hence under $G$. These elements then generate $Iu$ over
$\Z[G]$, so $I$ annihilates $Iu$. Given an instance
$\sum_{i,j}a^{(q)}_{ij}B(x_i,u_j)=c_q$ of $\QBLIN(B)$, let
$W=A_Y\vee\bigvee_iS^1_{x_i}\vee\bigvee_jS^d_{y_j}$ and attach to $W$ the
following $(d+1)$-cells along based maps representing elements of the
$\Z[\pi_1(W)]$-module $\pi_d(W)$:
for each $q$, a cell along
$\sum_kc_{kq}[T_k]-\sum_{i,j}a^{(q)}_{ij}\bigl(x_i\cdot t[S_{y_j}]-t[S_{y_j}]\bigr)$;
and for each $j,l,l'$, a cell along $(C_l-1)(C_{l'}-1)\cdot t[S_{y_j}]$, where
$x_i$ and $C_l$ act through $\pi_1(W)$. Also attach one $(d+1)$-cell along
a constant map. Call the result $X$. A based map
$F\colon W\to Y$ extending $f_Y$ is given by arbitrary $\gamma_i=[F|_{S^1_{x_i}}]\in G$
and $w_j=[F|_{S^d_{y_j}}]\in\pi$, and $F_*$ is semilinear over
$\pi_1(W)\to G$. So $F$ extends over $X$ if and only if $u_j=tw_j$ satisfies
$(g_l-1)(g_{l'}-1)u_j=0$, that is $u_j\in U$, and
$\sum_{i,j}a^{(q)}_{ij}(\gamma_i-1)u_j=c_q$, that is,
$\sum a^{(q)}_{ij}B([\gamma_i],u_j)=c_q$. As $\gamma_i$ ranges over $G$, $[\gamma_i]$
ranges over $\bar G$, and as $w_j$ ranges over $\pi$, $u_j$ ranges over $L\supseteq U$;
so $f_Y$ extends if and only if the instance is solvable. The cells have
dimensions $0,1,d,d+1$, so $\dim X=d+1$. The Hurewicz images of the attaching
classes lie in $C_d(A_Y)$, because $h(x\cdot z-z)=0$ in $H_d(W)$; hence
$H_{d+1}(X,A_Y)$ is free of rank equal to the number of cells, which is
positive, and $\cd(X,A_Y)=d+1$. Use simplicial mapping cylinders and cones
for the attaching maps, as in Proposition~\ref{top:prop:reduction}; this
preserves the dimension bound and the homotopy type relative to $A_Y$.
Membership in $\Sigma^0_1$ is
Lemma~\ref{top:lem:ce}.
\end{proof}

\subsubsection*{Case N3: fat wedges with circle factors}
For the rest of this subsection assume (N3). All homotopy groups are based at
$y_0\in Y$ or at a fixed base point of the domain, and all maps of based spaces
are based. For $r\ge1$ and an element $x$ of a group put
$N_r(x)=1+x+\dots+x^{r-1}\in\Z[\langle x\rangle]$.

\begin{lemma}\label{bey:lem:group}
\textup{(1)} The torsion elements of $G$ form a finite normal subgroup
$\tors G\supseteq[G,G]$, and $G/\tors G\cong\Z^b$.
\textup{(2)} The centre $Z(G)$ has finite index $m_0$, and $g^{m_0}\in Z(G)$
for all $g\in G$.
\textup{(3)} For $2\le n\le d$, $\pi_n(Y)$ is finitely generated, its torsion
subgroup $T_n$ is finite and $G$-stable, $(g-1)\pi_n(Y)\subseteq T_n$ for all
$g$, and the image of $G\to\Aut(\pi_n(Y))$ is finite.
\end{lemma}

\begin{proof}
(1) $[G,G]$ is finite (Fact~\ref{bey:fact:nil}(a)); the preimage of the torsion
of $G^{ab}$ is a finite subgroup consisting of torsion elements and containing
all of them. (2) Conjugates of $g$ lie in $g[G,G]$, so centralisers have finite
index, and $Z(G)$ is the intersection of the centralisers of finitely many
generators. (3) Finite generation is \cite[Ch.~II]{HMR}. Since $g$ acts
trivially on $\pi_n\otimes\Q$, $(g-1)w\in T_n$; so $g$ acts as $1+h_g$ with
$h_g\in\Hom(\pi_n(Y),T_n)$, a finite group that determines the action.
\end{proof}

Put $M=m_0\cdot\operatorname{lcm}_{2\le k\le d}\bigl|\im(G\to\Aut\pi_k(Y))\bigr|$.
Then for $g\in G$ and $r\ge1$, $x=g^{Mr}$ is central and acts trivially on
$\pi_k(Y)$, $k\le d$, so $N_s(x)$ acts on $\pi_k(Y)$ as multiplication by $s$.

Put $\Pi_1=(G/\tors G)\otimes\Q$, $\Pi_k=\pi_k(Y)\otimes\Q$, $U_1=G/\tors G$,
$U_k=\pi_k(Y)/\tors$ for $k\ge2$, so that $V^k=\Hom(\Pi_k,\Q)$ for $k\le d$
(Fact~\ref{bey:fact:nil}(a)). The Postnikov section $Y_d$ is nilpotent with
$\pi_1(Y_{d,\Q})=\Pi_1$ abelian, acting trivially on $\Pi_k$, $k\le d$; so the
rational Postnikov stages $Y_{k(0)}$, $k\le d$, are simple, and as in
Fact~\ref{top:fact:k} \cite[\S\S2, 8, 10]{Sul77}, \cite{BG76}:
\begin{enumerate}
\item[(R1)] the canonical maps $\rho_k\colon Y\to Y_{k(0)}$ induce $G\to\Pi_1$ and
$\pi_j(Y)\to\Pi_j$, $w\mapsto w\otimes1$, for $j\le k$; $\pi_j(Y_{k(0)})=0$ for $j>k$;
\item[(R2)] for $k<d$, $Y_{k(0)}\simeq\prod_{j\le k}K(\Pi_j,j)$, and
$H^*(Y_{d-1(0)};\Q)=\Lambda V^{<d}$ with, for every based $g\colon S^j\to Y$,
$j<d$, and $x\in V^j$, $(\rho_{d-1}g)^*x=\langle x,[g]\rangle s_j$, where
$\langle x,w\rangle=x(\bar w\otimes1)$;
\item[(R3)] $Y_{d(0)}\to Y_{d-1(0)}$ is the homotopy fibre of a map
$k_d\colon Y_{d-1(0)}\to K(\Pi_d,d+1)$, and $\eta_*k_d=\pm\partial\eta$ for
$\eta\in V^d$.
\end{enumerate}
Fix bases of the $V^k$, $k<d$, dual to $\Z$-bases of the $U_k$.

\begin{lemma}\label{bey:lem:mono}
For $\eta\in V^d$, every monomial of $\partial\eta$ has length at least $2$,
contains no generator of degree $1$ twice, and, if it has length $2$, contains
no generator of degree $1$.
\end{lemma}

\begin{proof}
$\partial\eta\in\Lambda V^{<d}$ is decomposable; degree-one generators are odd;
a length-two monomial of degree $d+1$ with a factor of degree $1$ would have
its other factor in $V^d$.
\end{proof}

Let $\kappa\ge2$ be the least length of a monomial in $\partial\eta$,
$\eta\in V^d$, and define $\Ev$ exactly as in Section~\ref{top:ssec:R0}, now for
$n_a\ge1$ and with $\beta_a\in G$ when $n_a=1$ (paired through $U_1$); it is
$\kappa$-linear in the images in the $U_{n_a}$ (written additively).

\emph{Products with circles.} Let $n_1,\dots,n_\kappa\ge1$ with
$\sum_an_a=d+1$, and $P=\prod_aS^{n_a}$, with $P_S$, $\FW_S$, $\chi_S$, $\tau_S$,
$\FW$, $\tau$ as in Section~\ref{top:ssec:fw}. Let $c(S)$ be the number of
$a\in S$ with $n_a=1$, so $\pi_1(P_S)=\Z^{c(S)}$ with generators $t_a$. Let
$\psi_{a,r}$ be the identity on the factors other than $a$, and on the factor
$a$ the map $z\mapsto z^r$ if $n_a=1$, a based cellular map of degree $r$ if
$n_a\ge2$.

\begin{lemma}\label{bey:lem:P}
\textup{(a)} All cellular boundary maps of every $P_S$ vanish.
\textup{(b)} Every cell of $\FW$ has dimension at most $d$; for every abelian
group $\pi$, $H^k(P;\pi)\to H^k(\FW;\pi)$ is an isomorphism for $k\le d$ and
$j^*\colon H^{d+1}(P,\FW;\pi)\to H^{d+1}(P;\pi)$ is an isomorphism; similarly for
$(P_S,\FW_S)$ with $n_S$ in place of $d+1$.
\textup{(c)} The Hurewicz image of $[\tau]$ in $H_d(\FW;\Z)$ is $0$.
\textup{(d)} If $n_S\ge3$ and $\pi=\pi_1(P_S)$, then $\pi_1(\FW_S)\cong\pi$, and
$\pi_{n_S}(P_S,\FW_S)$ is the free $\Z[\pi]$-module on $[\chi_S]$, with
$\partial[\chi_S]=[\tau_S]$.
\textup{(e)} In the situation of \textup{(d)}, for $a\in S$,
$[\psi_{a,r}\circ\tau_S]=\lambda[\tau_S]$ in $\pi_{n_S-1}(\FW_S)$, with $\lambda=r$
if $n_a\ge2$ and $\lambda=N_r(t_a)$ if $n_a=1$.
\end{lemma}

\begin{proof}
(a) and (b) are proved as Lemma~\ref{top:lem:fw}(a),(b), using that $S^1=e^0\cup
e^1$ also has zero cellular boundary; a proper cell omits some $a$ and has
dimension at most $d+1-n_a\le d$. (c) $H_d(\FW)\subseteq C_d(\FW)=C_d(P)$, and the
Hurewicz image of $[\tau]$ is the cellular boundary of the top cell, which is
$0$ by (a). (d) $\FW_S$ contains the $2$-skeleton of $P_S$, so
$\pi_1(\FW_S)\cong\pi$. Let $\tilde P_S$ be the universal cover and
$\widetilde{\FW}_S$ the preimage of $\FW_S$, which is its universal cover. The pair
$(\tilde P_S,\widetilde{\FW}_S)$ has cells only in dimension $n_S$, hence is
$(n_S-1)$-connected with $n_S-1\ge2$, and by the relative Hurewicz theorem
\cite[Theorem~4.32]{Hatcher},
$\pi_{n_S}(P_S,\FW_S)\cong\pi_{n_S}(\tilde P_S,\widetilde{\FW}_S)\cong
H_{n_S}(\tilde P_S,\widetilde{\FW}_S)=\Z[\pi]\tilde e_S$, $\pi$-equivariantly, with
$[\chi_S]\mapsto\tilde e_S$. (e) The based lift $\tilde\psi$ of $\psi=\psi_{a,r}$ is
the product of identities and, on the factor $a$, of $x\mapsto rx$ on
$\tilde S^1=\mathbb R$ (if $n_a=1$) or the degree-$r$ map (if $n_a\ge2$). Its
cellular chain map is the tensor product of those of the factors, which on the
factor $a$ sends the top cell to $r$ times itself, respectively
$[0,1]\mapsto[0,r]=\sum_{k<r}t_a^k[0,1]$. So $\tilde\psi_\sharp\tilde e_S=\lambda\tilde e_S$,
and applying $\partial$ gives the claim.
\end{proof}

\begin{proposition}[Top-cell formula with circle slots]\label{bey:prop:pairing}
Let $n_a\ge1$ with $\sum_an_a=d+1$, let $F\colon\FW\to Y$ be based and
$\beta_a=[F|_{S^{n_a}}]$. Then for every $\eta\in V^d$,
$\langle\eta,[F\circ\tau]\rangle=\pm\Ev(\partial_\kappa\eta)(\beta_1,\dots,\beta_\kappa)$,
with a sign depending only on conventions and on $(n_a)$. In particular the
image of $[F\circ\tau]$ in $\Pi_d$ depends only on the images of the $\beta_a$ in
the $U_{n_a}$, and is $\kappa$-linear in them.
\end{proposition}

\begin{proof}
As for Proposition~\ref{top:prop:R0}, with $B=Y_{d-1(0)}$, (R1)--(R3) in place of
Fact~\ref{top:fact:k}, and Lemma~\ref{top:lem:obs} applied to the based maps
$G'\colon P\to B$ (an extension of $p\circ L$, which exists since $\pi_j(B)=0$ for
$j\ge d$) and $L\colon\FW\to E$. The isomorphism $j^*$ is
Lemma~\ref{bey:lem:P}(b); here the vanishing of all cellular boundaries replaces
the absence of $d$-cells. In $H^*(P;\Q)$ the classes $s_a$ of circle factors
have degree $1$ and anticommute, and the coefficient of $s_{\{1,\dots,\kappa\}}$
in $G'^*(y_1\cdots y_j)$ is again a signed sum over ordered partitions into $j$
nonempty blocks, so only $j=\kappa$ and singletons contribute, with
$c_{x,\{a\}}=\langle x,\beta_a\rangle$ by (R2), including $\deg x=1$.
\end{proof}

\begin{corollary}\label{bey:cor:nonvanishing}
Let $\eta_0\in V^d$ and let $\mu=x_1^{e_1}\cdots x_t^{e_t}$ be a monomial of
length $\kappa$ in $\partial\eta_0$ with coefficient $c\neq0$, with factors
$(y_1,\dots,y_\kappa)$ of degrees $(d_1,\dots,d_\kappa)$, and let $\alpha_a$ map to
the basis element of $U_{d_a}$ dual to $y_a$. Then
$\Ev(\partial_\kappa\eta_0)(\alpha_1,\dots,\alpha_\kappa)=\pm c\prod_le_l!\neq0$.
\end{corollary}

\begin{proof}
As Corollary~\ref{top:cor:nonvanishing}; repeated generators have even degree
by Lemma~\ref{bey:lem:mono}.
\end{proof}

\emph{Uniform realisability with circle slots.} Let $n_1,\dots,n_\kappa\ge1$ with
$\sum n_a=d+1$. For every $S\subsetneq\{1,\dots,\kappa\}$ with $|S|\ge2$ define a
slot $i_S\in S$ and an integer $c_S\ge1$:
($\alpha$) if $n_a\ge2$ for some $a\in S$: $i_S$ is the least such $a$ and
$c_S=E(\pi_{n_S-1}(Y))$;
($\beta$) if $S=\{a<a'\}$ with $n_a=n_{a'}=1$: $i_S=a$, $c_S=1$;
($\gamma$) if $|S|\ge3$ and $n_a=1$ for every $a\in S$: $i_S=\min S$ and
$c_S=E(\pi_{|S|-1}(Y))$.
Put $M_a=M$ if $n_a=1$, $M_a=1$ otherwise, and
$r_a=M_a\prod\{c_S:i_S=a\}$. For $\beta\in\pi_n(Y)$ (resp.\ $\beta\in G$) write
$r\beta$ for the multiple (resp.\ the power $\beta^r$).

\begin{lemma}\label{bey:lem:uniform}
For all $\beta_a\in\pi_{n_a}(Y)$ ($\beta_a\in G$ if $n_a=1$) and all based maps
$b_a$ representing $r_a\beta_a$, the map $\bigvee_ab_a$ extends over
$\FW(S^{n_1},\dots,S^{n_\kappa})$.
\end{lemma}

\begin{proof}
For $|S|\ge2$ and based $H\colon\FW_S\to Y$, $H$ extends over $e_S$ iff
$o_S(H)=[H\circ\tau_S]$ is trivial in $\pi_{n_S-1}(Y)$.
(i) If $S$ is proper and $n_S\ge3$, then $o_S(H)$ is torsion: $m=n_S-1\le d-1$,
$Y_{m(0)}\simeq\prod_{j\le m}K(\Pi_j,j)$ by (R2), each component of
$\rho_mH$ is a class of degree $j<n_S$ (for $j=1$ because $\Pi_1$ is abelian),
hence by Lemma~\ref{bey:lem:P}(b) restricted from $P_S$; so $\rho_mH$ extends over
$P_S$ and $o_S(H)\in\ker(\pi_m(Y)\to\Pi_m)=\tors$ by (R1).
(ii) If $S=\{a<a'\}$ with $n_a=n_{a'}=1$, then $\FW_S=S^1\vee S^1$ and
$o_S(H)=[x,x']$, the commutator of the two loop classes.
(iii) If $n_S\ge3$ and $a\in S$, then by Lemma~\ref{bey:lem:P}(e) and
semilinearity of $H_*$, $o_S(H\circ\psi_{a,r})=r\,o_S(H)$ if $n_a\ge2$ and
$=N_r(x_a)\,o_S(H)$ if $n_a=1$, where $x_a=[H|_{S^1_a}]$.
(iv) List the proper $S$ with $|S|\ge2$ as $S_1,\dots,S_N$ by non-decreasing
$|S|$; put $D_0=\bigvee S^{n_a}$ and $D_t=D_{t-1}\cup P_{S_t}$. Fix based
representatives $b'_a$ of $\beta_a$ and put $H_0=\bigvee_ab'_a\circ\psi_{a,M_a}$.
Inductively $H_t\colon D_t\to Y$ restricts on $S^{n_a}$ to $b'_a\circ\theta_{a,t}$,
of degree $R_{a,t}=M_a\prod\{c_{S_s}:s\le t,\ i_{S_s}=a\}$. As $M\mid R_{a,t}$ for
circle slots, the class $x_a=\beta_a^{R_{a,t}}$ of every circle slot is central
and acts trivially on $\pi_k(Y)$, $k\le d$, at every stage. Given $H_{t-1}$, let
$S=S_t$, $i=i_S$, $c=c_S$ and $H'=H_{t-1}\circ\psi_{i,c}|_{D_{t-1}}$.
This is defined because a based factor map preserves each coordinate
subproduct, hence $D_{t-1}$ and $\FW_S$. In case
($\alpha$), $o_S(H'|_{\FW_S})=c\,o_S(H_{t-1}|_{\FW_S})=0$ by (iii) and (i). In case
($\beta$), it is $[x_a,x_{a'}]=1$ by (ii). In case ($\gamma$), it is $N_c(x_i)o$
with $o$ torsion in $\pi_{|S|-1}(Y)$, and $N_c(x_i)$ acts as $c=E(\pi_{|S|-1}(Y))$,
which kills $o$. So $H'$ extends to $H_t$. Finally $H_N|_{S^{n_a}}$ represents
$r_a\beta_a$, and a based homotopy to $b_a$ extends over $\FW$.
\end{proof}

Choose $\eta_0$, $\mu$, $\alpha_a$ as in Corollary~\ref{bey:cor:nonvanishing}, let
$r_a$ be as above for $(d_1,\dots,d_\kappa)$, $\alpha'_a=r_a\alpha_a$ for $a\ge3$,
identify $U_{d_1}\cong\Z^m$, $U_{d_2}\cong\Z^{m'}$, and fix a basis
$g_1,\dots,g_p$ of $U_d$ with dual basis $\eta_k$. For $\beta\in\Z^m$,
$\gamma\in\Z^{m'}$ choose lifts $\hat\beta,\hat\gamma$ and put
$B_Y(\beta,\gamma)_k=\langle\eta_k,w\rangle$ for any
$w\in[r_1\hat\beta,r_2\hat\gamma,\alpha'_3,\dots,\alpha'_\kappa]$. As in
Lemma~\ref{top:lem:BY}, using Lemma~\ref{bey:lem:uniform},
Proposition~\ref{bey:prop:pairing} and Corollary~\ref{bey:cor:nonvanishing},
$B_Y\colon\Z^m\times\Z^{m'}\to\Z^p$ is well defined, bilinear and nonzero.

\begin{proposition}[Case N3]\label{bey:prop:N3}
In case \textup{(N3)} there are a finite wedge $A_Y$ of simplicial spheres and
circles of dimension at most $d$ and a based simplicial map $f_Y$ such that
$\EXT(Y;A_Y,f_Y)$ restricted to $\dim X=\cd(X,A_Y)=d+1$ is
$\Sigma^0_1$-complete.
\end{proposition}

\begin{proof}
The construction is that of Proposition~\ref{top:prop:reduction}. Glue
the source wedge of each fat wedge and the source ends of the mapping
cylinders at the marked wedge point $x_0$. In a circle slot use the based
power map $z\mapsto z^{r_a}$ for $\psi_a\colon S^{d_a}\to S'^{d_a}$.
The fixed spheres $S^{d_a}_\ast$, $a\ge3$, are circles in degree one, and
$\rho=E(\pi_d(Y))$. For an extension, transport the homotopy class on the
target end of each cylinder back to $y_0$ along the image of its basepoint
arc. The cylinder homotopy then identifies the class on the source end
with the required multiple, or the required power for a circle.
The fat-wedge maps and final attaching maps are based at $x_0$ itself.
The dimension count is as before, using Lemma~\ref{bey:lem:P}(b) for the
$\Phi_{ij}$ (cells of dimension at most $d$) and Lemma~\ref{bey:lem:P}(c) for
$h[\varphi_{ij}]=0$; hence $\partial e_q\in C_d(A_Y)$, $H_{d+1}(X,A_Y)\cong\Z^s$,
and $\cd(X,A_Y)=d+1$. In ($\Rightarrow$), $F|_{\Phi_{ij}}$ is a based fat-wedge
map with classes $r_1\hat\beta_i,r_2\hat\gamma_j,\alpha'_3,\dots$, so
$\langle\eta_k,F_*[\varphi_{ij}]\rangle=B_Y(u_i,v_j)_k$ by
Proposition~\ref{bey:prop:pairing}, and $F_*[h_q]=0$ gives the equations. In
($\Leftarrow$), choose based lifts on the target spheres, extend over the
cylinders by retraction, and apply Lemma~\ref{bey:lem:uniform} on each
$\Phi_{ij}$ rel the wedge. This gives $F_*[h_q]=\rho w_q$ with $w_q$ torsion.
Then $B_Y\neq0$,
Theorem~\ref{bil:thm:A} and Lemma~\ref{top:lem:ce} give
$\Sigma^0_1$-completeness.
\end{proof}

The complexes $X(I)$ of case (N3) are simply connected when no slot is a
circle (in particular when $\kappa=2$).

\begin{example}\label{bey:ex:E7}
Let $E^7\to T^4$ be the pull-back of the Hopf bundle $S^7\to S^4$ along a
smooth degree-one map $T^4\to S^4$. This principal $S^3$-bundle is a closed
orientable $7$-manifold. Its universal cover is a trivial bundle over
$\mathbb R^4$, so inclusion of any fibre is a homotopy equivalence.
In a trivialisation over $\mathbb R^4$, a deck transformation induces
translation on the base and a multiplication by a point of $S^3$ between
fibres. These fibre maps are homotopic to the identity, so $\pi_1(E^7)=\Z^4$
acts trivially on higher homotopy groups and $E^7$ is nilpotent.
The Euler class is the degree-one pullback of the Hopf generator, giving
the minimal model $\Lambda(v_1,v_2,v_3,v_4,w)$, $|v_i|=1$,
$|w|=3$, $\partial w=v_1v_2v_3v_4$. So $d_0=3$, case (N3) holds with $\kappa=4$
and four circle slots, and $\EXT(E^7)$ is decidable for
$\cd(X,A)\le3$ and $\Sigma^0_1$-complete at $\dim=\cd=4$. Its
universal cover is homotopy equivalent to $S^3$, into which extension is
decidable in all dimensions \cite{Vok-odd}; the threshold is created by the
fundamental group.
\end{example}

\subsection{Finite fundamental groups and free actions}\label{bey:ssec:finite}

\begin{proposition}\label{bey:prop:finitehard}
Let $\pi_1(Y)$ be finite, with universal covering $\pi\colon\tilde Y\to Y$, and
$\tilde d_0=d_0(\tilde Y)<\infty$. Let $(A_{\tilde Y},f_{\tilde Y})$ be the pair of
Theorem~\ref{top:thm:E}(2b) for $\tilde Y$. Then $X\mapsto X$ is a many-one
reduction from $\EXT(\tilde Y;A_{\tilde Y},f_{\tilde Y})$ on simply connected $X$
to $\EXT(Y;A_{\tilde Y},\pi f_{\tilde Y})$.
\end{proposition}

\begin{proof}
If $F$ extends $f_{\tilde Y}$, then $\pi F$ extends $\pi f_{\tilde Y}$. Conversely an
extension $F$ of $\pi f_{\tilde Y}$ lifts, as $X$ is simply connected, to $\tilde F$
with $\tilde F(x_0)=f_{\tilde Y}(x_0)$; then $\tilde F|_{A_{\tilde Y}}$ and $f_{\tilde Y}$
are lifts of the same map agreeing at a point of the connected $A_{\tilde Y}$,
hence equal.
\end{proof}

For the decidable side of free actions we reduce equivariant problems to
ordinary ones. Let $G$ act freely and simplicially on a simply connected
finite complex $\tilde Y$ with $Y=\tilde Y/G$ a simplicial complex, and let
$(X,A)$ be a finite free $G$-pair with $\bar X=X/G$, $\bar A=A/G$ simplicial
complexes; let $\tilde f\colon A\to\tilde Y$ be equivariant and simplicial, and
$\bar f\colon\bar A\to Y$ the induced map. Fix a vertex $y_0\in Y$ and a lift
$\tilde y_0$, and for each $g\in G$ a simplicial loop $\ell_g$ at $y_0$ whose lift
from $\tilde y_0$ ends at $g\tilde y_0$. For each vertex $v$ of $\bar X$ choose a lift
$\tilde v\in X$; for each edge $e=[u,v]$ of $\bar X$ let $g_e\in G$ be such that the
lift of $e$ from $\tilde u$ ends at $g_e\tilde v$; and for $v\in\bar A$ fix a
simplicial path $\sigma_v$ in $Y$ from $y_0$ to $\bar f(v)$ whose lift from
$\tilde y_0$ ends at $\tilde f(\tilde v)$.

\begin{lemma}[Pinning the cover]\label{bey:lem:pin}
Let $X'$ be obtained from $\bar X$ by adding a vertex $w$, circles $C_g$ at $w$
($g\in G$), for each vertex $v$ of $\bar X$ an arc $s_v$ from $w$ to $v$, and for
each edge $e=[u,v]$ of $\bar X$ a $2$-cell $D_e$ attached along the loop
$s_u\cdot e\cdot s_v^{-1}\cdot C_{g_e}^{-1}$, everything triangulated; let
$A'=\bar A\cup\{w\}\cup\bigcup_gC_g\cup\bigcup_{v\in\bar A}s_v$, and $f'\colon A'\to Y$
equal to $\bar f$ on $\bar A$, to $\ell_g$ on $C_g$ and to $\sigma_v$ on $s_v$. Then
$\tilde f$ extends to an equivariant map $X\to\tilde Y$ if and only if $f'$ extends
over $X'$. Moreover $\dim X'\le\max(\dim X,2)$, and for any local system $M$ on
$X'$ and $k\ge3$ there is an isomorphism
\[
H^k(X',A';M)\cong H^k(\bar X,\bar A;M|_{\bar X}).
\]
\end{lemma}

\begin{proof}
For a path $\lambda$ in $Y$ and a point $z$ over its origin write
$\lambda^z$ for its lift from $z$; deck transformations commute with lifting.
($\Rightarrow$) Let $\tilde F$ be an equivariant extension and $F$ the induced
map $\bar X\to Y$. For $v\notin\bar A$ map $s_v$ to the projection of a path in
$\tilde Y$ from $\tilde y_0$ to $\tilde F(\tilde v)$. Then for every vertex $v$ the lift
of $F'(s_v)$ from $\tilde y_0$ ends at $\tilde F(\tilde v)$. For $e=[u,v]$, the lift
from $\tilde y_0$ of $F'(s_u)F(e)F'(s_v)^{-1}\ell_{g_e}^{-1}$ runs to $\tilde F(\tilde u)$,
then along $\tilde F$ of the lift of $e$ to $\tilde F(g_e\tilde v)=g_e\tilde F(\tilde v)$,
then along $g_e$ applied to the reversed lift of $F'(s_v)$ to $g_e\tilde y_0$, and
finally back to $\tilde y_0$. It is a closed loop in the simply connected $\tilde Y$,
so the loop is null-homotopic in $Y$ and $F'$ extends over $D_e$.
($\Leftarrow$) Let $F'$ extend $f'$ and $F=F'|_{\bar X}$. For each vertex $v$ let
$y_v$ be the end of the lift of $F'(s_v)$ from $\tilde y_0$; for $v\in\bar A$,
$y_v=\tilde f(\tilde v)$. For $e=[u,v]$ the lift of $F(e)$ from $y_u$ ends at $hy_v$
for a unique $h\in G$, and the lift from $\tilde y_0$ of the boundary loop of $D_e$
ends at $hg_e^{-1}\tilde y_0$; since the loop is null-homotopic, $h=g_e$. Define
$\Phi$ on vertices of $X$ by $\Phi(g\tilde v)=gy_v$. For every edge of $X$, lying
over $e=[u,v]$ and starting at $g\tilde u$, its other end is $gg_e\tilde v$, and the
lift of $F(e)$ from $\Phi(g\tilde u)=gy_u$ ends at $gg_ey_v=\Phi(gg_e\tilde v)$. So the
lifts of $F$ along edges, starting at the prescribed points, are consistent,
and since simplices are simply connected they define a continuous equivariant
map $\tilde F\colon X\to\tilde Y$ covering $F$ with $\tilde F(g\tilde v)=gy_v$. On $A$,
$\tilde F$ and $\tilde f$ are lifts of $\bar f$ that agree on vertices, hence
equal. The added cells have dimension at most two, and
$\bar X\cap A'=\bar A$. Thus the cohomology of $(X',\bar X\cup A')$ with
these local coefficients vanishes in degrees at least three. Apply the
exact sequence of the triple and identify the relative cellular cochains
of $(\bar X\cup A',A')$ with those of $(\bar X,\bar A)$.
\end{proof}

\begin{proposition}\label{bey:prop:free}
In the situation of Theorem~\ref{bey:thm:F}(3), equivariant extension into
$\tilde Y$ is decidable for $\cd_{\mathrm{loc}}(X/G,A/G)\le\tilde d_0$,
and it is decidable on all finite free pairs if $\tilde d_0=\infty$.
If $\tilde d_0<\infty$, let $(A_{\tilde Y},f_{\tilde Y})$ be as in
Theorem~\ref{top:thm:E}(2b); then $(G\times A_{\tilde Y},(g,a)\mapsto gf_{\tilde Y}(a))$
is a fixed equivariant pair for which equivariant extension over
$G\times X$, with $X$ simply connected and $\dim X=\cd(X,A_{\tilde Y})=\tilde d_0+1$,
is $\Sigma^0_1$-complete.
\end{proposition}

\begin{proof}
Lemma~\ref{bey:lem:pin} reduces the equivariant problem to $\EXT(Y)$ and
preserves the local cohomological dimension bound $\tilde d_0\ge3$.
The regular covering $\tilde Y\to Y$ has simply connected, hence nilpotent,
total space. Proposition~\ref{bey:prop:covers} with $D=\tilde d_0$ decides
the finite-threshold case, and Theorem~\ref{top:thm:finitewitness} gives
the unbounded case. For the second statement,
equivariant maps $G\times X\to\tilde Y$ correspond to maps $X\to\tilde Y$ by
restriction to $\{1\}\times X$, compatibly with the boundary data, and
$H^*(G\times X,G\times A_{\tilde Y})=\bigoplus_GH^*(X,A_{\tilde Y})$. Membership in
$\Sigma^0_1$ follows as in Lemma~\ref{top:lem:ce}, enumerating equivariant
simplicial maps into $\Ex^r\tilde Y$.
\end{proof}

\subsection{Proof of Theorem F}\label{bey:ssec:proofF}

(1a) If $2\le d_0<\infty$, construct $q$ by Proposition~\ref{bey:prop:covers}
with $\hat Y=Y$, trivial deck group and $D=d_0$. The nilpotent clause of
Theorem~\ref{bey:thm:fcm} applies with ordinary $\cd(X,A)$.
If $d_0=1$ and $\cd(X,A)\le1$, start with the composite $A\to BG$.
Use successive central extensions from the lower central series of $G$
to build an extension $X\to BG$. At each stage the prescribed lift on
$A$ has obstruction in $H^2(X,A;C)$ for the central kernel $C$ with
constant coefficients, so the lift exists. Next lift through $Y\to BG$
rel $A$. The homotopy fibre is simply connected, and its higher homotopy
groups carry the nilpotent $G$-actions of $Y$. Filter their pullbacks by
augmentation powers exactly as in the proof of Theorem~\ref{bey:thm:fcm}.
All relative obstructions vanish. Part (1b) is
Propositions~\ref{bey:prop:N1}, \ref{bey:prop:N2} and~\ref{bey:prop:N3}, which
cover the three exhaustive cases. For (1c) use
Proposition~\ref{bey:prop:covers} at every $D\ge2$ and
Theorem~\ref{top:thm:finitewitness}. (2) The universal cover $\tilde Y$ is a finite simply
connected complex and $\tilde Y\to Y$ a finite regular covering, so
Proposition~\ref{bey:prop:covers} with $D=\tilde d_0$ gives the finite
decidable side, and Theorem~\ref{top:thm:finitewitness} gives the decidable
side for $\tilde d_0=\infty$. The hard side is Proposition~\ref{bey:prop:finitehard} with
Theorem~\ref{top:thm:E}(2b), $\Sigma^0_1$-membership being
Lemma~\ref{top:lem:ce}. (3) is Proposition~\ref{bey:prop:free}. \qed

When $Y$ is nilpotent with finite fundamental group, $\tilde Y\to Y$ is a
rational equivalence, so $d_0(\tilde Y)=d_0(Y)$. Part (1) then gives the
ordinary cohomological-dimension bound for the decidable side.

\subsection{Remarks}\label{bey:ssec:remarks}

\subsubsection*{The virtually abelian residual case}
For general targets with virtually abelian fundamental group, already the
three-dimensional problem contains open questions of combinatorial group
theory. For a connected space $Z$ write
$H(Z)=\pi_2(Z)\rtimes\pi_1(Z)$, with $\pi_1$ acting on $\pi_2$ in the usual
way, and for a group $H$ let $\mathcal D(H)$ be the Diophantine problem of $H$:
solvability of finite systems of equations with constants in $H$.

\begin{lemma}\label{bey:lem:D}
Let $Z$ be a connected finite simplicial complex. Then $\mathcal D(H(Z))$ is
many-one reducible to $\EXT(Z)$ restricted to $3$-dimensional pairs, with
constants supplied by based simplicial representatives of their loop and
sphere components. If $H(Z)$ is finitely generated, one may use words in
any fixed finite generating set with fixed representatives instead.
\end{lemma}

\begin{proof}
Write $\Gamma=\pi_1(Z)$, $\mathcal M=\pi_2(Z)$. A based map of $S^1\vee S^2$ to $Z$
is, up to based homotopy, a pair $(g,a)\in\Gamma\times\mathcal M$, that is, an
element of $H(Z)$. For a system of equations $w_q(X_1,\dots,X_n)=1$ with
constants $h_1,\dots,h_c\in H(Z)$, let $A$ be a wedge of copies of $S^1\vee S^2$,
one for each constant, mapped to representatives of the $h_k$, and
$W=A\vee\bigvee_{i=1}^n(S^1_i\vee S^2_i)$. Let $\Phi$ be the free group on the
circles of $W$. A based map $\varphi\colon W\to Z$ restricting to $f$ on $A$ is given
by arbitrary elements $x_i=(a_i,g_i)\in H(Z)$, and $\varphi_*$ is semilinear over
$\Phi\to\Gamma$ on $\pi_2(W)$, the free $\Z[\Phi]$-module on the $2$-spheres. For
each $q$ let $\omega_q\in\Phi$ be the image of $w_q$ under
$H\to\Gamma$ applied letterwise (the $\Gamma$-word), and
$\mu_q=\sum_v(\partial w_q/\partial v)\cdot[S^2_v]\in\pi_2(W)$, where $v$ runs over
the variables and constants and $\partial/\partial v$ is the Fox derivative in
$\Z[\Phi]$. In the semidirect product, the $\mathcal M$-component of $w_q(x)$ equals
$\varphi_*(\mu_q)$, by the defining property of Fox derivatives for the
derivation $\Phi\to\mathcal M$, $v\mapsto a_v$. Attach to $W$, for each $q$, a
$2$-cell along $\omega_q$ and a $3$-cell along $\mu_q$, and add one $3$-cell along
a constant map. Then $\varphi$ extends over the $2$-cell if and only if the
$\Gamma$-component of $w_q(x)$ is $1$, and over the $3$-cell if and only if its
$\mathcal M$-component is $0$; the two conditions are independent because $\mu_q$
lies in $\pi_2(W)$. Pinch maps and loop transport realise finite
$\Z[\Phi]$-linear combinations of sphere classes effectively. The same
operations and concatenation convert generator words to representatives
for the constants, without a word-problem test. Use simplicial mapping
cylinders and cones for the attachments. Thus the system is solvable if
and only if $f$ extends.
\end{proof}

\begin{proposition}\label{bey:prop:P}
Let $\cO$ be the ring of integers of a real quadratic field, $\cO^\times$ its
unit group and $H_\cO=\cO^+\rtimes\cO^\times$, with $\cO^\times$ acting by
multiplication. There is a finite connected simplicial complex $Y_\cO$ with
$\pi_1(Y_\cO)\cong\cO^\times$ as groups and $\pi_2(Y_\cO)\cong\cO^+$ as
$\Z[\cO^\times]$-modules, so that $H(Y_\cO)\cong H_\cO$ and
$\mathcal D(H_\cO)$ many-one reduces to $\EXT(Y_\cO)$ on $3$-dimensional pairs.
The group $\pi_1(Y_\cO)$ is abelian, it acts on $\pi_2(Y_\cO)\otimes\Q$ with
infinite image, and no nontrivial element acts unipotently.
\end{proposition}

\begin{proof}
By Dirichlet, $\cO^\times=\{\pm1\}\times\varepsilon^{\Z}$ for a fundamental unit
$\varepsilon$, so $\cO^\times\cong\pi_1(S^1\times\RP^4)$. The $\Z[\cO^\times]$-module
$\cO^+$ has a finite presentation $\Z[\cO^\times]^s\to\Z[\cO^\times]^2\to\cO^+\to0$:
take generators $\omega_1,\omega_2$ (a $\Z$-basis) and the relations expressing
$\varepsilon\omega_i$ and $-\omega_i$ in the basis; the quotient is spanned over $\Z$
by $\omega_1,\omega_2$ (multiplication by $\varepsilon$ is invertible over $\Z$) and
surjects onto $\cO^+\cong\Z^2$, so it is $\cO^+$. Obtain $Y_\cO$ by taking
a finite simplicial model of $(S^1\times\RP^4)\vee S^2_1\vee S^2_2$ with
one $3$-cell attached
along each relation, viewed as an element of the free
$\Z[\cO^\times]$-module on $[S^2_1],[S^2_2]$ inside $\pi_2$ of the $2$-skeleton.
The universal cover is $\mathbb R\times S^4$ with copies of the spheres and
$3$-cells attached; $\mathbb R\times S^4$ has $H_2=H_3=0$, and the boundaries of the
new $3$-cells lie in the span of the sphere cells, so
$\pi_2(Y_\cO)=H_2(\tilde Y_\cO)=\coker(\Z[\cO^\times]^s\to\Z[\cO^\times]^2)=\cO^+$. Then
apply Lemma~\ref{bey:lem:D}. The element $\pm\varepsilon^k$, $k\neq0$, acts with the
eigenvalues $\pm\varepsilon^k,\pm\varepsilon'^k$ of absolute value $\neq1$, and $-1$ acts
as $-1$.
\end{proof}

Garreta, Miasnikov and Ovchinnikov ask whether $\mathcal D(\cO^+\rtimes\cO^\times)$
is decidable for the ring of integers $\cO$ of a real quadratic field
\cite[Problem~1.11]{GMO-solv}. By Proposition~\ref{bey:prop:P}, an algorithm
deciding extension into $Y_\cO$ on $3$-dimensional pairs would answer this
question affirmatively for $\cO$. The converse also holds.

\begin{lemma}\label{bey:lem:Pconv}
$\EXT(Y_\cO)$ restricted to pairs with $\dim X\le3$ many-one reduces to
$\mathcal D(H_\cO)$. Hence the three-dimensional extension problem for
$Y_\cO$ and $\mathcal D(H_\cO)$ are many-one equivalent.
\end{lemma}

\begin{proof}
Write $\Gamma=\cO^\times$, $M=\cO^+$, and multiply in $H_\cO$ by
$(a,g)(b,h)=(a+gb,gh)$. Let $\mathcal W=E\Gamma\times_\Gamma K(M,2)$, with
$E\Gamma$ and $K(M,2)$ as in the Setting of \S\ref{bey:ssec:fcm}. As in
Lemma~\ref{bey:lem:Bm}(a),(c), $\mathcal W$ is a Kan complex with
$\pi_1=\Gamma$, $\pi_2=M$ (with the given action) and $\pi_j=0$ for
$j\ge3$, and $z=0$ gives a section of $\mathcal W\to E\Gamma/\Gamma$.

\emph{A $3$-connected map $g\colon Y_\cO\to\mathcal W$.} Map
$S^1\times\RP^4$ to $E\Gamma/\Gamma$ by a map inducing the identification
$\pi_1(S^1\times\RP^4)=\Gamma$ and follow it by the section; map $S^2_i$ to a
representative of $\omega_i\in\pi_2(\mathcal W)$. The attaching class of each
$3$-cell is a relation of the presentation of $\cO^+$, so its image in
$\pi_2(\mathcal W)=M$ is $0$, and the map extends over the $3$-cells. It
induces isomorphisms on $\pi_1$ and $\pi_2$ (on $\pi_2$ it sends the
generators $\omega_i$ of $\pi_2(Y_\cO)\cong\cO^+$ to $\omega_i$), and is onto on
$\pi_3$ since $\pi_3(\mathcal W)=0$. As $\mathcal W$ is Kan, it is homotopic to
(the realisation of) a simplicial map $g$, a fixed finite datum.

\emph{Reduction to simplicial maps.} Let $(X,A)$ be a finite simplicial pair
with $\dim X\le3$, vertices ordered, and $f\colon A\to Y_\cO$ simplicial. Then
$f$ extends over $X$ if and only if $gf$ extends to a simplicial map
$X\to\mathcal W$. Indeed, ``only if'' holds because $\mathcal W$ is Kan
\cite[\S I.11]{GJ}; for ``if'', the homotopy fibre of $g$ is $2$-connected, so
the obstructions to lifting rel $A$ lie in $H^{k+1}(X,A;\mathcal M_k)$, $k\ge3$,
with local coefficients \cite[Chs.~VI, IX]{Whi78}, which vanish as
$\dim X\le3$; the homotopy extension property then gives an extension of $f$,
exactly as in Step~4 of the proof of Theorem~\ref{bey:thm:fcm}.

\emph{Simplicial maps $X\to\mathcal W$.} Every $n$-simplex of $\mathcal W$ has a
unique representative $(1,g_1,\dots,g_n;z)$ with $z\in Z^2(\Delta^n;M)$, and
$\mathcal W_0$ is a point. Computing faces, a simplicial map
$\Phi\colon X\to\mathcal W$ from a complex of dimension at most $3$ is the same
as a choice of $\gamma_{uv}\in\Gamma$ for each edge $u<v$ and $c_\sigma\in M$
for each $2$-simplex $\sigma$, subject to
\[
\begin{aligned}
 \gamma_{uv}\gamma_{vw}&=\gamma_{uw} &&(u<v<w),\\
 \gamma_{v_0v_1}c_{v_1v_2v_3}-c_{v_0v_2v_3}+c_{v_0v_1v_3}-c_{v_0v_1v_2}&=0
 &&(v_0<\dots<v_3),
\end{aligned}
\]
over the $2$- and $3$-simplices of $X$: the representative of
$\Phi(v_0<\dots<v_n)$ is $(1,\gamma_{v_0v_1},\dots,\gamma_{v_0v_n};z)$ with
$z(ijk)=\gamma_{v_0v_i}c_{v_iv_jv_k}$, and $z$ is a cocycle exactly when the
displayed identities hold on the $3$-faces. The values on simplices of $A$ are
read off from $gf$.

\emph{Equations.} Introduce an unknown $X_e\in H_\cO$ for each edge $e$ of $X$
not in $A$ and $Y_\sigma$ for each $2$-simplex $\sigma$ not in $A$; for
simplices of $A$ use the constants $(0,\gamma_e)$ and $(c_\sigma,1)$. Since
$\varepsilon\neq1$ and $\cO$ is a domain, the centralisers are
$C_{H_\cO}((0,\varepsilon))=\{(0,h)\}$ and $C_{H_\cO}((1,1))=\{(a,1)\}$, so the
equations $[X_e,(0,\varepsilon)]=1$ and $[Y_\sigma,(1,1)]=1$ force
$X_e=(0,\gamma_e)$ and $Y_\sigma=(c_\sigma,1)$. Add
$X_{uv}X_{vw}X_{uw}^{-1}=1$ for every $2$-simplex and
$X_{v_0v_1}Y_{v_1v_2v_3}X_{v_0v_1}^{-1}Y_{v_0v_2v_3}^{-1}Y_{v_0v_1v_3}Y_{v_0v_1v_2}^{-1}=1$
for every $3$-simplex. Since $(0,\gamma)(c,1)(0,\gamma)^{-1}=(\gamma c,1)$, the
last word equals
$(\gamma_{v_0v_1}c_{v_1v_2v_3}-c_{v_0v_2v_3}+c_{v_0v_1v_3}-c_{v_0v_1v_2},1)$.
So the system is solvable if and only if $gf$ extends, and it is computed
from $(X,A,f)$. The equivalence follows with Proposition~\ref{bey:prop:P}.
\end{proof}

Thus the three-dimensional extension problem for $Y_\cO$ is equivalent to
GMO's problem. We stress that the identification uses the full unit group and the
maximal order; for a general group $\Z^r\rtimes_T\Z$ with an infinite-order
semisimple $T$ the analogous problem is a different question.

A second open question arises in the same way with $\pi_1=\Z$. Let
$Y_C=S^1\vee S^2\cup e^3$, the $3$-cell attached along $(t^2-3t+1)\cdot[S^2]$, where
$t$ is the circle acting on $\pi_2(S^1\vee S^2)=\Z[t^{\pm1}]$. Then
$\pi_2(Y_C)=\Z[t^{\pm1}]/(t^2-3t+1)\cong\Z^2$, with $t$ acting by the hyperbolic
matrix $C=\left(\begin{smallmatrix}0&-1\\1&3\end{smallmatrix}\right)$, and
$H(Y_C)=\Z^2\rtimes_C\Z$ is the fundamental group of the torus bundle over the
circle with monodromy $C$, a closed $3$-manifold with Sol geometry. The same
construction gives a many-one equivalence in this case. The forward
reduction of $\mathcal D(H(Y_C))$ is Lemma~\ref{bey:lem:D}. For the reverse
reduction, map $Y_C$ to $E\Z\times_\Z K(\Z^2,2)$ using the section on the
circle and the first basis element on the sphere. The attaching relation
holds because $C^2-3C+1=0$, and the map induces an isomorphism on $\pi_2$
because the first basis element generates this cyclic $\Z[t^{\pm1}]$-module.
With the isomorphism on $\pi_1$, this gives the $3$-connected comparison used
in Lemma~\ref{bey:lem:Pconv}. The centraliser of $(0,1)$ in
$\Z^2\rtimes_C\Z$ is $\{0\}\rtimes\Z$ since $C$ has no fixed nonzero vector.
The centraliser of $(v,0)$ for any fixed nonzero $v$ is
$\Z^2\rtimes\{0\}$ since no nonidentity power of $C$ fixes a nonzero vector.
Use these two centraliser equations for edge and triangle variables,
respectively, in the same triangle and tetrahedron equations.
Gray and Levine leave the equation problem for Sol manifold groups open
\cite[\S6.1]{GL25}. The asserted equivalence concerns the specific lattice
with monodromy $C$.

In both examples $\pi_1$ is abelian and acts on $\pi_2\otimes\Q$ with infinite
image and without nontrivial unipotent elements. Targets whose fundamental
group is not virtually abelian, or contains an element acting unipotently and
nontrivially on $\pi_2\otimes\Q$, behave differently: equations with constants
in a non-virtually-abelian nilpotent group are undecidable
\cite{GMO-solv,KP}, and so are equations in the free nilpotent group of class
two and rank two \cite{DLS}, which is $H(Z)$ for $Z=S^1\vee S^2\cup_{(t-1)^2}e^3$.
In the latter example, the module basis $1,t-1$ makes conjugation by $t$
send the first generator to its sum with the second and fix the second.
Thus the second generator is the central commutator of the first generator
and $t$.

\subsubsection*{Other directions}
Refinements of the decidable side by complexity classes (for a fixed target
and fixed tables, Theorem~\ref{bey:thm:fcm} is a nondeterministic polynomial
test), and the lifting problem along a fibration, in which the role of the
rational H-space property is played by fibrewise conditions, are treated
elsewhere.
\section{Finite witnesses to nonextension}\label{top:sec:finitewitness}

The finite data in Theorem~\ref{bey:thm:fcm} can depend on a dimension
bound. Its decision criterion nevertheless yields one search which works
across all admissible bounds. The point is that failure of each integral
linear test has a finite certificate. We give the argument since existence
of a separate algorithm in each dimension does not by itself give a
single algorithm in all dimensions.

\begin{theorem}\label{top:thm:finitewitness}
Suppose that, for $(Y,X,A,f)$, extension is equivalent to condition
\textup{(ii)} of Theorem~\ref{bey:thm:fcm} with some comparison data.
If $f$ does not extend, there are a Kan simplicial set $T$, finite in
each degree and coskeletal in a finite degree, and a simplicial map
$v:Y\to T$ for which $vf$ does not extend to $X$. There is a uniform
algorithm on the promise that such a comparison applies; the comparison
data are not inputs.
\end{theorem}
\begin{proof}
Keep the notation $B_m,E,p,e$ of Theorem~\ref{bey:thm:fcm}. There are
only finitely many maps $a:X\to E$ with the prescribed restriction.
For each, on the finite pullback cover of $X$, choose the integral
lifts of the prescribed residue cochains on representatives of the
free $G$-orbits of nondegenerate simplices, respecting the boundary
values. Extend equivariantly. Every admissible lift now has the form
$u+mw$, where $w$ vanishes on the boundary and is specified by integer
coordinates on free orbits. The remaining cocycle equations are
an integer linear system $Mw=b$: divide the fixed coboundary by
$m$, possible because $u$ reduces to a cocycle.
If the system is insoluble, $b$ represents a nonzero element of the
finitely generated abelian group $\mathrm{coker}(M)$. For some $n_a$
its image modulo $n_a$ is nonzero, by the decomposition into cyclic
groups. A lift modulo $mn_a$ differs from the chosen $u$ by $mw$
with $w$ taken modulo $n_a$ and zero on the boundary. Thus there is no lift even modulo $mn_a$ of this particular
$a$, with the required reduction and boundary. Choose $n$ divisible
by all the $n_a$ (use $1$ if there are no candidates). A solution modulo
$n$ would reduce to a solution modulo each $n_a$.

Take $T'=B_{mn}\times_{B_m}E$. Reduction $B_{mn}\to B_m$ is a
Kan fibration: the coefficient map is onto and a cocycle on a simplex
lifts by lifting a cochain primitive of it. This gives a surjection of
simplicial abelian groups on the factors $K(-,j)$, and the argument
with the $G$-cover in Lemma~\ref{bey:lem:Bm} applies.
Thus $T'$ is Kan and finite in each degree. The map
$v'=(r_{mn}e_B,e_E):Y\to T'$ has no extension of $v'f$:
its second component would be one of the candidates, and the first
would solve the corresponding linear system modulo $n$.
For $N\ge\max(2,\dim X,\dim Y)$, set $T=\cosk_N T'$ and compose
$v'$ with the natural map. The coskeleton is Kan, agrees with $T'$
through degree $N$, and hence has precisely the same test on $(X,A)$.

For the algorithm, dovetail the positive search of
Lemma~\ref{top:lem:ce} with enumeration of finite tables of
$N$-truncated simplicial sets, for every $N\ge2$. Check the simplicial
identities and the Kan horn conditions of their coskeleta through
dimension $N+1$; all higher horns fill automatically since the horn
contains the full $N$-skeleton of the simplex. The finite test in degree
$N+1$ is computed from the tables by the coskeleton formula. Enumerate
all maps $v:Y\to T$ and test all maps $X\to T$ for the prescribed
restriction. A negative certificate is always sound: a continuous
extension would give a simplicial extension into the Kan target, by
the cofibration property. The first paragraph through the construction
of $T$ proves termination on the promised negative inputs.
\end{proof}

\begin{corollary}
For a connected finite nilpotent target with $d_0=\infty$, or a finite
target with finite fundamental group whose universal cover has
$\tilde d_0=\infty$, extension is decidable for finite pairs of arbitrary
dimension. The same holds for equivariant extension with a fixed free
finite group action as in Theorem~\ref{bey:thm:F} when
$\tilde d_0=\infty$.
\end{corollary}
\begin{proof}
For any input pair take $D\ge\max(2,\dim X)$. The comparison of
Proposition~\ref{bey:prop:covers} and Theorem~\ref{bey:thm:fcm} applies,
and the preceding algorithm does not require $D$ or its tables.
For the equivariant case first apply the pinning construction of
Lemma~\ref{bey:lem:pin} to obtain the ordinary quotient-target problem.
\end{proof}

\subsection{The same rational cutoff with different four-dimensional problems}
The cutoff detects undecidability. Below it, integral torsion can already
determine the complexity of extension. The following family illustrates this
with one attaching map. Complexity is measured in the number of simplices
of the input pair and boundary map; the target is fixed.

\begin{proposition}\label{top:prop:finiteNP}
For fixed comparison data as in Theorem~\ref{bey:thm:fcm}, and a fixed
bound on $\dim X$, the extension test in its range belongs to
$\mathrm{NP}$.
\end{proposition}
\begin{proof}
Specify the candidate map $a$ by one simplex of $E$ per nondegenerate
input simplex. All required levels of $E$ are fixed finite tables, so
this has linear length. Face compatibility and the boundary condition
are checked directly. The pullback cover has at most $|G|$ lifts per
simplex. The remaining integral linear system of that theorem has
polynomial encoding size and its solvability is decidable in polynomial
time by integer normal form algorithms \cite{KB79}.
\end{proof}

\begin{theorem}\label{top:thm:hopfcell}
Let $Y_m=S^2\cup_{m\eta}e^4$, where $m\ge1$ and $\eta:S^3\to S^2$
is a Hopf map. Every $Y_m$ has first undecidable dimension six. For
$\dim X\le4$, extension into $Y_m$ is in $\mathrm P$ for $m=1,2$ and
is $\mathrm{NP}$-complete for every $m\ge3$.
\end{theorem}
\begin{proof}
The Hopf invariant of the attaching map is $m$, so the square of the
degree-two integral class is $m$ times a generator in degree four.
Hence $H^*(Y_m;\Q)\cong\Q[x]/(x^3)$, $|x|=2$, and
Proposition~\ref{top:prop:firstrelation} and Theorem~\ref{top:thm:E}
give the cutoff. Proposition~\ref{top:prop:finiteNP} applies with $D=4$
and trivial deck group.

The inclusion of $S^2$ induces an isomorphism on $\pi_2$ and the
quotient $\Z\eta\to\Z/m$ on $\pi_3$, by relative Hurewicz and the
attaching sequence. The third Postnikov invariant of $S^2$ is
$\pm x^2\in H^4(K(\Z,2);\Z)$. By naturality the invariant for $Y_m$
is $x^2$ modulo $m$, with a choice of sign for the fibre generator.
For clarity, the integral multiple is also read directly on
$\mathbb CP^2\subset K(\Z,2)$: the attaching map of its $4$-cell is
$\eta$, representing one generator of the obstruction group.
Maps into $P_3Y_m$ can thus be taken in the cocycle model
\[
   z\in Z^2(-;\Z),\qquad b\in C^3(-;\Z/m),\qquad
                      \delta b=\bar z\smile\bar z .
\]
This is the pullback of the contractible cochain fibration over
$K(\Z/m,4)$ along the square of the universal cocycle. The map from
the fixed finite target into this model is fixed finite data. As
$Y_m\to P_3Y_m$ is $4$-connected, solvability in the model with the
prescribed boundary is equivalent to extension when $\dim X\le4$.

For $m=1$ only the integral linear cocycle test remains. For $m=2$
use integral linear algebra to find a cocycle extension $z_0$ of
the prescribed $z_A$ and a lattice basis for $Z^2(X,A;\Z)$; if $z_0$
does not exist, answer no. Extend $b_A$ arbitrarily to a cochain $b_0$.
For $v\in Z^2(X,A;\Z)$, the obstruction is
\[
       [(\bar z_0+\bar v)^2-\delta b_0]\in H^4(X,A;\mathbb F_2).
\]
As a function of $v$ it is affine with linear part $[\bar v^2]$:
the two cross products sum to a relative coboundary by graded
commutativity of the relative cup product (its cochain homotopy
restricts to zero on $A$ when one factor vanishes there). The same
identity proves additivity of $v\mapsto[\bar v^2]$. Evaluate on zero
and on the lattice basis, and test whether zero belongs to their affine span
over $\mathbb F_2$. All cochain matrices, products and normal forms
in this fixed dimension have polynomial bit complexity \cite{KB79}.

For $m\ge3$ put $q=m/\gcd(2,m)>1$. Reduce Boolean circuit satisfiability
with AND and NOT gates to extension. Start with a wedge of $2$-spheres,
one per wire and one pinned sphere whose boundary map is the generator
of $\pi_2(Y_m)$. An extension over the wedge chooses integer wire values
$x_i$, with the pinned value $1$. Write the constraints
$x_i^2=x_i$, $z=xy$, $z=1-x$, and $x_{\rm out}=1$ as quadratic
polynomials using the pinned variable to homogenize. For each such
polynomial $F$, attach a $4$-cell by replacing $x_i x_j$ with the
Whitehead product of the two sphere inclusions and adding with the
specified coefficients. Evaluation gives $2F(x)\eta\in\Z/m$, since
$[\iota_2,\iota_2]=\pm2\eta$ with one common sign. Thus the cell
extends exactly when $F(x)=0\pmod q$. A satisfying Boolean assignment
lifts using $0$ and $1$. Conversely reduction modulo any prime
dividing $q$ makes every idempotent $0$ or $1$ and preserves every gate.
For the simplicial implementation, use the mapping cylinders and cones
of Section \ref{top:sec}. Each row meets at most four spheres
and has bounded coefficients, so only finitely many attaching templates
are needed, including all patterns of repeated wire indices. Glue
copies along the triangulated wire spheres, with fresh interior vertices.
The resulting pair has dimension at most four and a number of simplices
linear in the number of wires and gates. This proves hardness.
\end{proof}
\section*{Declarations}
\subsection*{Authorship and the use of AI}
Anthropic Claude and OpenAI Codex were used to develop and revise the
arguments, check references and draft the text. The results are presented
with written proofs.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}